\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\N}{\mathbb N}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ind}{\mathbf1}
\DeclareMathOperator{\conv}{conv}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spanlin}{\operatorname{span}}
\newcommand{\one}{\mathbf 1}
\newcommand{\LL}{\mathcal L}

\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\diag}{diag}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}
\newcommand{\KL}{\mathrm D}
\newcommand{\HH}{\mathsf H}
\newcommand{\ii}{\mathrm I}

\title[Vector balancing in arbitrary norms]{Vector balancing in arbitrary norms:\newline
hereditary partial discrepancy and full rounding}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{15 December 2026}
\hypersetup{pdftitle={Vector balancing in arbitrary norms: hereditary partial discrepancy and full rounding}}
\begin{document}
\begin{abstract}
We prove the conjecture of Dadush, Nikolov, Talwar and
Tomczak-Jaegermann on hereditary partial discrepancy. For every
fixed list of vectors in every norm, the least discrepancy needed
to color half the coordinates of each sublist from the origin is
equivalent, up to universal constants, to the hereditary volume
lower bound. A weighted packing of
cubes gives the converse with constant $36+16\sqrt5$. Vershynin's coordinate volume ratio theorem gives
a second proof and identifies the same scale as
$\sup_{t>0}t f(t)$, where $f$ is the fat-shattering dimension at
margin $t$ of the dual unit ball evaluated on the list.

At this scale every starting point admits a partial coloring law
with the prescribed mean, an almost sure discrepancy bound and a
coefficient Gaussian in convex order. These conclusions extend to
arbitrarily many columns from the absolute convex hull of the list.
For full rounding on binary polytopes whose faces have
dimension at least a fixed fraction of their number of varying
coordinates, martingale type $p$ combines the scales through the $L_p(dt/t)$ norm of $t f(t)$.
The exponent is sharp. Two lists with identical absolute convex hull,
section-volume profile and fat-shattering dimension at every margin
have hereditary full discrepancies differing by a factor of order
$\log n$.

We characterize full balancing between every pair of symmetric
sequence norms and for weighted boxes against every such target.
One prescribed-mean law for a weighted box attains the sharp
coordinate bounds with Gaussian and complete information inequalities,
also under matroid base constraints. Interval tails and their mixtures
with coordinate vectors admit a common law for all symmetric sequence
targets. We determine the optimal Gaussian comparisons for uniform
slices and permutation matrices and obtain near-optimal comparisons
for repeated columns with block-constant means at the original
hard radius.
\end{abstract}
\maketitle
\vspace{-.8em}
{\small\setlength{\baselineskip}{10.7pt}\tableofcontents}

{\small
\renewcommand{\arraystretch}{1.17}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.50\textwidth}>{\raggedright\arraybackslash}p{.18\textwidth}@{}}
\toprule Input or hypotheses&Conclusion&Theorem and proof\\\midrule
Every fixed list and every norm&
Hereditary partial discrepancy at the origin, section volume and
prescribed-mean Gaussian partial laws are equivalent. This proves
Conjecture~13 of \cite{DNTT}.&
\hyperref[UB-thm:partial]{Theorem A},
\hyperref[UB-lem:pack]{Lemma~\ref*{UB-lem:pack}},
\hyperref[UB-sec:partial-proof]{Section~\ref*{UB-sec:partial-proof}}\\
Dual unit functionals evaluated on the columns&
The margin times the fat-shattering dimension controls partial
coloring by its supremum and full rounding by its integral norms&
\hyperref[UB-thm:dual-cubes]{Theorem \ref*{UB-thm:dual-cubes}},
\hyperref[UB-thm:fat-profile]{Theorem \ref*{UB-thm:fat-profile}}\\
Two lists with identical hull, volume and shattering profiles&
The hereditary full discrepancy differs by order $\log n$.
The logarithmic loss under convexification is sharp.&
\hyperref[UB-cor:equal-hull]{Corollary \ref*{UB-cor:equal-hull}},
\hyperref[UB-prop:exact-fat]{Proposition \ref*{UB-prop:exact-fat}}\\
Weighted boxes; prescribed cube or matroid means&
One sharp coordinate law with a coefficient Gaussian and complete
matrix/quantum information at the prescribed marginals, without a defect&
\hyperref[UB-cor:weighted-box-complete]{Corollary \ref*{UB-cor:weighted-box-complete}},
\hyperref[UB-cor:weighted-box-integral-base]{Corollary \ref*{UB-cor:weighted-box-integral-base}}\\
Centered sign laws&
Coefficient subgaussianity implies complete coordinate information;
centered hereditary Gaussian laws suffice for every cube mean&
\hyperref[UB-lem:gaussian-complete-binary]{Lemma \ref*{UB-lem:gaussian-complete-binary}}\\
A density supported in a cube; weighted source box&
Exact Fisher cost $\pi\|a\|_2/R$ and two-sided directional-variation cost&
\hyperref[UB-thm:static-density-cost]{Theorem \ref*{UB-thm:static-density-cost}}\\
Signs dominated by $(1+\varepsilon)\sqrt{\pi/2}\,G$&
Explicit coupling to independent signs and the retained
$O(\sqrt\varepsilon)$ entropy deficit; an exact convex-potential
criterion for hard support&
\hyperref[UB-thm:endpoint-stability]{Theorem \ref*{UB-thm:endpoint-stability}},
\hyperref[UB-cor:hard-law-dual]{Corollary \ref*{UB-cor:hard-law-dual}}\\
Uniform slices and repeated columns; block-constant means&
Optimal slice Gaussian constants; multiplicity $O(1/\varepsilon)$
gives the near-endpoint comparator at the unchanged sharp hard radius&
\hyperref[UB-thm:slice-gaussian]{Theorem \ref*{UB-thm:slice-gaussian}},
\hyperref[UB-cor:replicated-weighted-box]{Corollary \ref*{UB-cor:replicated-weighted-box}}\\
Independent Gaussian conditioned on a hard harmonic-box event&
A coefficient variance tends to zero, even when a hard
near-endpoint signing law exists&
\hyperref[UB-thm:conditioning-obstruction]{Theorem \ref*{UB-thm:conditioning-obstruction}}\\
Affine-grid columns; sign mean $2/m-1$&
Exact hard balance and the optimal Gaussian assignment constant;
partial matchings transfer hard row and column errors at sparse product means&
\hyperref[UB-thm:permutation-gaussian]{Theorem \ref*{UB-thm:permutation-gaussian}},
\hyperref[UB-thm:partial-matching-transfer]{Theorem \ref*{UB-thm:partial-matching-transfer}}\\
Even repeated blocks; heterogeneous means satisfying
the stated width and boundary conditions&
Near-endpoint Gaussian comparison at the original hard radius;
an explicit covariance and an obstruction from deterministic padding&
\hyperref[UB-thm:heterogeneous-replication]{Theorem \ref*{UB-thm:heterogeneous-replication}},
\hyperref[UB-prop:deterministic-padding]{Proposition \ref*{UB-prop:deterministic-padding}}\\

Binary faces with dimension fraction $\beta$; target of martingale type $p$&
Full rounding with the fixed-cardinality $\ell_p$ scale sum&
\hyperref[UB-thm:full]{Theorem B},
\hyperref[UB-sec:full-proof]{Section \ref*{UB-sec:full-proof}}\\
One selection probability $\alpha$&
Hard support, Gaussian convex order, entropy and quantum information on one law&
\hyperref[UB-thm:tradeoff]{Theorem \ref*{UB-thm:tradeoff}}\\
Summable section-volume profile&
Constant-factor full-rounding characterization&
\hyperref[UB-cor:summable]{Corollary \ref*{UB-cor:summable}}\\
Bounded column mass and a residual section profile&
Simultaneous hard bounds, Gaussian comparison and information inequalities
on one law&
\hyperref[UB-thm:mixed-law]{Theorem C},
\hyperref[UB-sec:mixed-proof]{Section \ref*{UB-sec:mixed-proof}}\\
Coordinate vectors and scaled interval tails&
Exact full-balancing orders for all Lebesgue targets; a continuous
transition from constant to logarithmic with identical scalar profiles&
\hyperref[UB-thm:tail-family]{Theorem D},
\hyperref[UB-sec:tail-family]{Section \ref*{UB-sec:tail-family}}\\
Aligned boxes; symmetric sequence targets&
Exact full scale; one coordinatewise signing and one prescribed-mean
hard law for all target norms&
\hyperref[UB-thm:boxes]{Theorem E},
\hyperref[UB-sec:boxes]{Section \ref*{UB-sec:boxes}}\\
Isotropic outer contact points; symmetric sequence targets&
Exact full scale and common laws; includes every pair of symmetric
sequence norms and sources in L\"owner position&
\hyperref[UB-thm:permuted-boxes]{Theorem F},
\hyperref[UB-sec:boxes]{Section \ref*{UB-sec:boxes}}\\
Every decomposition of an unconditional source&
The full optimized mass-plus-profile certificate pays its Euclidean radius;
the harmonic box gives an unbounded converse gap&
\hyperref[UB-thm:full-decomposition-obstruction]{Theorem \ref*{UB-thm:full-decomposition-obstruction}}\\
Interval-tail and mixed sources; all symmetric targets&
One sharp hard law for every target, including Gaussian and complete information&
\hyperref[UB-thm:universal-symmetric-law]{Theorem \ref*{UB-thm:universal-symmetric-law}},
\hyperref[UB-cor:universal-mixed-family]{Corollary \ref*{UB-cor:universal-mixed-family}}\\
Isotropic sources, boxes, tails, and mixtures&
Full balancing is comparable to lattice covering; common lower witnesses&
\hyperref[UB-thm:lattice-classes]{Theorem \ref*{UB-thm:lattice-classes}}\\
Arbitrary body pairs; centered hereditary strong laws&
High min-entropy from the full radius; prescribed means retain Gaussian and complete coefficients&
\hyperref[UB-thm:body-entropy]{Theorem \ref*{UB-thm:body-entropy}},
\hyperref[UB-thm:center-law-extension]{Theorem \ref*{UB-thm:center-law-extension}}\\
\bottomrule
\caption{The geometric hypotheses, conclusions and proof destinations.
Each statement specifies whether the target is fixed or the conclusion is simultaneous.}
\end{longtable}}

\section{The geometric cost of partial and full rounding}
A partial coloring of a list assigns coefficients in $[-1,1]$ to
its vectors and fixes a prescribed fraction of them at $\pm1$.
How well must this be possible on every sublist? Dadush, Nikolov,
Talwar and Tomczak-Jaegermann \cite[Section 3.1]{DNTT} conjectured
that the volume lower bound for full discrepancy gives the answer
already for coloring half the coordinates from zero. We prove this
for every norm and show that the same bound accommodates prescribed
means and Gaussian comparison.

Let $A:\mathbb R^N\to Y$ be linear and let $K\subset Y$ be an
origin-symmetric convex body. For $S\subset[N]$, write $A_S$ for the
restriction to the coordinate space $\mathbb R^S$. Define
\begin{equation}\label{UB-eq:volume}
 \mathcal V(A,K)=
 \max_{\varnothing\ne S\subseteq[N]}
 \vol_{|S|}(A_S^{-1}K)^{-1/|S|}.
\end{equation}
An unbounded cylinder contributes zero. For $0<\alpha\le1$ write
\[
 \operatorname{hd}_\alpha(A,K)=
 \max_{\varnothing\ne S\subseteq[N]}
 \min_{\substack{u\in[-1,1]^S\\
 |\{i:|u_i|=1\}|\ge\alpha|S|}}\|A_S u\|_K .
\]
A partial rounding of
$x\in[-1,1]^S$ is a point $y$ in that cube with at least $|S|/2$
coordinates in $\{-1,1\}$. Put
\[
 D_{\rm part}(A,K)=\sup_{\varnothing\ne S\subseteq[N]}
 \sup_{x\in[-1,1]^S}\min_{y\ {\rm a\ partial\ rounding\ of}\ x}
                  \|A_S(y-x)\|_K .
\]
Fix a sufficiently large universal $C_G$. Define $D_{\rm law}$ by
requiring a random partial rounding $Y_x$ such that
\[
 \mathbb EY_x=x,\qquad
 Y_x-x\cx C_GG_S,\qquad
 \|A_S(Y_x-x)\|_K\le D_{\rm law}\quad\hbox{almost surely}.
\]
Here $G_S$ is standard Gaussian in $\mathbb R^S$, and convex order
compares expectations of all convex functions.

\begin{maintheorem}[Hereditary partial discrepancy in every norm]\label{UB-thm:partial}
For every $A$ and $K$,
\[
 \frac{\mathcal V(A,K)}{36+16\sqrt5}
 \le\operatorname{hd}_{1/2}(A,K)
 \le D_{\rm part}(A,K)\le D_{\rm law}(A,K)\le C\mathcal V(A,K).
\]
In addition, $\mathcal V(A,K)\le8 D_{\rm part}(A,K)$.
All constants are universal.
\end{maintheorem}

The first inequality proves Conjecture~13 of \cite{DNTT}, including
the original fixed-list quantifier. It also establishes the hereditary
optimality of Rothvoss's partial-coloring algorithm analyzed there
(Section~\ref{UB-sec:partial-algorithm}).
To see why the volume can be bounded from below starting only at
zero, restrict to a set attaining \eqref{UB-eq:volume} and scale
its inverse body to volume one. Every coordinate section now has
volume at least one, so every coordinate projection has a volume
upper bound. Adding a cube tests all these upper bounds together.
Each partial coloring puts a translated cube in the sum, and every
point of overlap reveals part of the index set of each such coloring.
Figure~\ref{UB-fig:pack} illustrates the count for
$Q=[-1,1]^n$ and $u_S$ supported on $S$ with at least $|S|/2$
entries of magnitude $L$. Here $J(z)=\{i:|z_i|>t\}$ and
$w(S)=p^{|S|/2}(1-p)^{n-|S|}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[Pale,rounded corners=3pt] (0,0) rectangle (15.8,5.1);
\node[anchor=west,text=Ink,font=\bfseries] at (.25,4.72)
 {Which translated cubes contain the same point?};
\node[anchor=west] at (.25,4.07)
 {$\{i:|(u_S)_i|\ge L\}\ \subseteq\ J(z)\ \subseteq\ S$};
\foreach \i in {1,...,8}{
  \node[text=Ink] at (2.55+.61*\i,3.42) {\i};
  \foreach \row in {0,1,2,3}{
    \draw[fill=white,draw=Ink!15]
      (2.31+.61*\i,2.59-.64*\row) rectangle +(.48,.47);
  }
}
\foreach \i in {2,4,7}{
 \fill[Teal] (2.31+.61*\i,2.59) rectangle +(.48,.47);
 \node[white] at (2.55+.61*\i,2.82) {$\bullet$};
}
\foreach \r/\name in {1/S_1,2/S_2,3/S_3}{
 \node[anchor=east] at (2.64,2.82-.64*\r) {$\name$};
 \foreach \i in {2,4,7}{
 \draw[draw=Teal,fill=Teal!14,line width=.75pt]
 (2.31+.61*\i,2.59-.64*\r) rectangle +(.48,.47);
 \node[text=Teal] at (2.55+.61*\i,2.82-.64*\r) {$\bullet$};}
}
\foreach \r/\i in {1/1,2/5,2/8,3/1,3/3,3/6}{
 \fill[Blue!85] (2.31+.61*\i,2.59-.64*\r) rectangle +(.48,.47);
 \node[white] at (2.55+.61*\i,2.82-.64*\r) {$+$};
}
\node[anchor=east,text=Teal] at (2.64,2.82) {$J(z)$};
\draw[Ink!30] (8.15,.45)--(8.15,4.32);
\node[anchor=west,text=Ink] at (8.5,3.95)
 {$z\in u_S+tQ,\quad 2t<L$};
\node[anchor=west] at (8.5,3.21)
 {$|S|/2\le |J(z)|=3$};
\node[anchor=west] at (8.5,2.39)
 {$w(S)\le p^{-3}\Pr\{\mathcal S=S\}$};
\node[anchor=west] at (8.5,1.44)
 {$\displaystyle\sum_{S:\ z\in u_S+tQ} w(S)
 \le p^{-3}\Pr\{J(z)\subseteq\mathcal S\}$};
\node[anchor=west,text=Teal] at (11.2,.66)
 {$=p^{-3}\cdot p^3=1$};
\end{tikzpicture}
\caption{The point $z$ reveals every coordinate marked by a dot.
Each possible support $S$ contains these coordinates and can add at
most three more, marked by plus signs. The rows show three candidate
supports. Under independent inclusion with probability $p$, the random
support $\mathcal S$ contains all the dots with probability $p^3$.
Thus the total weight through $z$ is at most one.}
\label{UB-fig:pack}
\end{figure}

For arbitrary starting points our proof of the stronger constant uses mixed
volumes along a nested sequence of coordinate spaces
(Section~\ref{UB-sec:converse}). For the upper bound, the
Gaussian-section theorem of \cite[Theorem 10]{DNTT} gives a space
in which we construct a constrained martingale. A single adjustment
of its terminal law enforces the hard bound at the prescribed mean.

For full rounding, let $P\subset[0,1]^n$ have binary vertices. For a
face $F'$ put $H_{F'}=\spanlin(F'-F')$ and let $J(F')$ be its varying
coordinates. Assume
\begin{equation}\label{UB-eq:face}
 \dim H_{F'}\ge\beta |J(F')|\qquad(F'\ {\rm a\ face}),\qquad 0<\beta\le1.
\end{equation}
An edge Hamming bound $L$ implies this condition with $\beta=1/L$:
a basis of edge directions covers every varying coordinate and uses at
most $L\dim F'$ coordinates. Matroid base polytopes have $\beta=1/2$.

Fix $x\in P$, its minimal face $F$, $H=H_F$, $m=|J(F)|$, and a linear
map $T:H\to Y$ of rank $q>0$. The normed space $Y$ has martingale type
$p\in[1,2]$ with constant $M_p(Y)$ if
\[
 \left(\mathbb E\left\|\sum_jD_j\right\|_Y^p\right)^{1/p}
 \le M_p(Y)\left(\sum_j\mathbb E\|D_j\|_Y^p\right)^{1/p}
\]
for every finite martingale difference sequence. In particular,
$M_1(Y)=1$ and Hilbert spaces have $M_2(Y)=1$.
Choose any extension $A:\mathbb R^{J(F)}\to Y$ of $T$ and define
\[
 d_k(A)=\max_{|S|=k}\vol_k\{u:\|A_Su\|_Y\le1\}^{-1/k}.
\]
Put $\delta=\beta/8192$, $s_0=\lceil2/\delta\rceil$ and
\[
 a_A(s)=
 \begin{cases}d_1(A),&s<s_0,\\
 d_{\lceil\delta s\rceil}(A),&s\ge s_0.\end{cases}
\]
Let $m_*=\min\{m,\lceil2q/\beta\rceil\}$ and
$s_j=\lfloor2^{-j}m_*\rfloor$ while this integer is positive;
then append a final threshold zero.
Define
\begin{equation}\label{UB-eq:profile}
 \omega_j(A)=\max_{s_{j+1}<s\le s_j}a_A(s),\qquad
 W_p(A;m_*)=\left(\sum_j\omega_j(A)^p\right)^{1/p}.
\end{equation}

\begin{maintheorem}[Full rounding through the section profile]\label{UB-thm:full}
There is one vertex law $X\in F$ with $\mathbb EX=x$ such that
\[
 \|T(X-x)\|_Y\le Ce^{C/\beta}M_p(Y)W_p(A;m_*)
 \quad\hbox{at every outcome},\qquad
 X-x\cx C\beta^{-1/2}G_H.
\]
Writing $h(u)=-u\log u-(1-u)\log(1-u)$, this law also satisfies
\[
 \HH(X)\ge\frac{\beta}{8}\sum_i h(x_i)-\log(4/3),\qquad
 \frac{\beta}{8}\sum_i I(X_i:Q)
       \le I(X:Q)+\log(4/3)
\]
for every finite-dimensional quantum encoding $Q$ of the terminal
vertex. The source-relative matrix-function comparison in
Theorem~\ref{UB-thm:repair} holds for the same law.
At $q=0$ the physical error and the two additive information losses vanish.
\end{maintheorem}

Theorem~\ref{UB-thm:fat-profile} expresses the sum of section
costs over all dyadic scales in terms of the fat-shattering dimension
$f(t)$ of the dual ball evaluated on the columns of $A$. In particular
the same law satisfies
\[
 \|T(X-x)\|_Y\le Ce^{C/\beta} M_p(Y)
    \left(\int_0^\infty[t f(t)]^p\,\frac{dt}{t}\right)^{1/p}.
\]
For partial colorings, Theorem~\ref{UB-thm:dual-cubes} gives the
corresponding supremum $\sup_t t f(t)$ up to universal factors.

All initially tight constraints remain tight because $X\in F$.
The coefficient Gaussian refers to that same law. The target norm,
its exponent $p$, and any joint product target are fixed before
rounding. An infimum over $p$ and coefficient extensions is attained
at the level of laws by compactness. The theorem applies in every nearest integer cell of an integral
submodular base polyhedron, after translation. Here is the reduction.
For an integer-valued submodular $f$ with $f(\varnothing)=0$, put
$a=\lfloor x\rfloor$, $g(S)=f(S)-a(S)$,
$J=\{i:x_i\notin\mathbb Z\}$ and
\[
 g_0(S)=\min_{U\supset S}g(U),\qquad
 r(S)=\min_{U\subset S}\{g_0(U)+|(S\setminus U)\cap J|\}.
\]
Feasibility of the cell gives $g\ge0$. Union and intersection show
that $g_0,r$ are normalized integer monotone submodular functions,
and $r(\{i\})\le1$. Thus $r$ is a matroid rank function. The
nonnegative inequalities $z(S)\le g(S)$ and the caps $z_i\le\mathbf1_J(i)$
are equivalent to $z(S)\le r(S)$. Feasibility at full total forces
$r([n])=g([n])$, so the translated cell is $B(r)$.
Each output coordinate is therefore a floor or ceiling of $x_i$,
and all constraints tight at $x$ remain tight.

\subsection{Simultaneous bounds and exact full-balancing families}
The scalar section profile can be supplemented by a decomposition of
the coefficient map. Write $W_p^{(\beta)}(A;m_*)$ for
\eqref{UB-eq:profile} with dimension fraction $\beta$ and the indicated
starting count $m_*$. Thus the superscript specifies only the section
indices $\delta=\beta/8192$ and the small-count cutoff; it introduces
no additional geometric parameter.

\begin{maintheorem}[Bounded column mass and a residual volume profile]
\label{UB-thm:mixed-law}
% Programme register: REIS-VEC-11.
Let $P:\R^N\to\R^m$ and $Q:\R^N\to Y$ be linear, with
$\max_j\|Pe_j\|_1\le a$, and put
$r=\rank(P,Q)$ and $m_*=\min\{N,2r\}$.
If $Y$ has martingale type $p\in[1,2]$, then every
$x\in[0,1]^N$ admits one binary law $X$ such that
\begin{equation}\label{UB-eq:mixed-main}
 \begin{gathered}
 \mathbb EX=x,\qquad X-x\cx C G_{J(x)},\\
 \|P(X-x)\|_\infty\le8a,\qquad
 \|Q(X-x)\|_Y\le C M_p(Y)W_p^{(1/2)}(Q;m_*).
 \end{gathered}
\end{equation}
Here $J(x)=\{i:0<x_i<1\}$, and $G_{J(x)}$ is standard Gaussian
on that coordinate subspace. With the convention $W_p^{(1/2)}(Q;0)=0$,
the statement includes $r=0$. The same law satisfies
\begin{equation}\label{UB-eq:mixed-information}
 \HH(X)\ge\frac1{16}\sum_i h(x_i)-\log(4/3),\qquad
 \frac1{16}\sum_i I(X_i:\mathsf E)
       \le I(X:\mathsf E)+\log(4/3)
\end{equation}
for every finite-dimensional quantum encoding $\mathsf E$ of $X$.
It satisfies the source-relative matrix comparison
\eqref{UB-eq:mixed-matrix} on this same law. All constants are universal.
\end{maintheorem}

The bounded-mass component is preserved exactly until each row's
remaining mass is at most $4a$. Its error is then charged only once.
The residual component uses the martingale scale sum. In particular,
if $d_k(Q,Y)\le b$ for all $k$, the second bound is
$CM_p(Y)b(1+\log(2r))^{1/p}$ for $r>0$.
For a prescribed sign mean $y\in[-1,1]^N$, use
$x=(\one+y)/2$ and $\sigma=2X-\one$. The first physical bound becomes
$16a$, and the other constants change by universal factors.

For bodies, define the fixed-cardinality profile by
\[
 d_k(C,K)=\sup_{v_1,\ldots,v_k\in C}
 \vol_k\left\{z:\sum_{i=1}^kz_iv_i\in K\right\}^{-1/k},
\]
and write $\operatorname{vb}(C,K)$ for the supremum, over all finite
sequences from $C$, of their minimum signing discrepancy in the norm
with unit ball $K$. Dependent tuples contribute zero to $d_k$.

\begin{maintheorem}[A continuous family with identical scalar profiles]
\label{UB-thm:tail-family}
% Programme register: REIS-VEC-10.
Let $n=2^L\ge2$, $u_i=\mathbf1_{\{i,\ldots,n\}}$, and
\[
 C_n=\operatorname{absconv}\{u_1,\ldots,u_n\},\qquad
 D_{n,t}=\operatorname{absconv}\{e_1,\ldots,e_n,tu_1,\ldots,tu_n\},
 \quad 0\le t\le1.
\]
If $R_L$ is the sum of $L$ independent uniform signs, put
$m_q(L)=(\mathbb E|R_L|^q)^{1/q}$ for $q<\infty$ and
$m_\infty(L)=L$. Uniformly in $n,t$ and $1\le q\le\infty$,
\begin{equation}\label{UB-eq:tail-family-main}
 \operatorname{vb}(C_n,B_q^n)\asymp n^{1/q}m_q(L),\qquad
 \operatorname{vb}(D_{n,t},B_q^n)
       \asymp n^{1/q}\bigl(1+t m_q(L)\bigr).
\end{equation}
For each fixed $q$, both upper bounds hold with arbitrary prescribed
means and the common-law conclusions of Theorem C, up to universal
constants. Meanwhile, for every $t\in[0,1]$,
\begin{equation}\label{UB-eq:constant-profile-main}
 d_k(D_{n,t},B_\infty^n)=
 \begin{cases}1/2,&1\le k\le n,\\0,&k>n,\end{cases}
 \qquad
 \operatorname{vb}(D_{n,t},B_\infty^n)\asymp1+t\log n.
\end{equation}
The constants are independent of $q$ as well as $n,t$.
\end{maintheorem}

The target and all its martingale-type constants remain fixed along
the family $D_{n,t}$. Therefore the entire scalar profile, even together
with any constants depending only on the target, cannot characterize
full balancing within a universal factor. Theorem C supplies a positive
decomposition certificate that distinguishes the transition in
\eqref{UB-eq:constant-profile-main}; its body-level form is
Corollary~\ref{UB-cor:decomposition}. The exact formulas for finite-$q$
profiles appear in \eqref{UB-eq:mixed-tail-volume}.

A norm $Y$ on $\R^n$ is \emph{$1$-symmetric} if it is invariant
under coordinate permutations and independent coordinate sign
changes. Put $\varphi_Y(n)=\|\one\|_Y$. For
$a_1\ge\cdots\ge a_n\ge0$, define
\[
 C_a=\prod_{i=1}^n[-a_i,a_i],\qquad
 b(a)=(\sqrt i\,a_i)_{i=1}^n.
\]
Zero side lengths are handled by restriction to their nonzero
coordinate subspace.

\begin{maintheorem}[Weighted boxes and every symmetric sequence norm]
\label{UB-thm:boxes}
% Programme register: REIS-VEC-12.
Uniformly over all $1$-symmetric target norms $Y$,
\begin{equation}\label{UB-eq:boxes-main}
 \operatorname{vb}(C_a,B_Y)\asymp\|b(a)\|_Y.
\end{equation}
Every finite matrix $A$ with columns in $C_a$ and every
$x\in[-1,1]^N$ admit a signing with
\[
 |(A(\varepsilon-x))_i|\le C\sqrt i\,a_i
 \quad(1\le i\le n).
\]
One signing gives all the target-norm bounds simultaneously. It
can be found in randomized expected polynomial time in the
Lovett--Meka setting. For every $a$ there is one input with at
most $n$ columns, independent of $Y$, for which every signing
has norm at least $c\|b(a)\|_Y$ for every such $Y$ simultaneously.
There is also one prescribed-mean sign law with hard coordinate
bounds $2C\sqrt i\,a_i$; for dyadic means it has an expected
polynomial-time sampler in the input size and binary precision.
In particular, uniformly for $1\le q\le\infty$,
\[
 \operatorname{vb}(C_a,B_q^n)
       \asymp\|(\sqrt i\,a_i)_{i=1}^n\|_q.
\]
\end{maintheorem}

This last law assertion concerns prescribed means and hard support.
The proof uses exact preservation of early rows and then the
standard dyadic conversion from hereditary discrepancy to a mean.

\begin{maintheorem}[Bodies with isotropic outer contact points]
\label{UB-thm:permuted-boxes}
% Programme register: REIS-VEC-12, symmetric-target and isotropic-source extension.
Let $C\subset\R^n$ be symmetric, put
$R=\max_{v\in C}\|v\|_2$, and suppose a probability measure
$\mu$ on $C\cap RS^{n-1}$ satisfies
\[
 \int vv^T\,d\mu(v)=\frac{R^2}{n}I.
\]
Uniformly over every $1$-symmetric target norm $Y$,
\[
 \operatorname{vb}(C,B_Y)\asymp R\varphi_Y(n).
\]
One prescribed-mean hard law gives every upper bound together
with the coefficient Gaussian and the entropy, matrix and quantum
comparisons of the cube hard-rounding theorem in
\cite{BinaryRounding}, with weight $5/16$ and no additive defect.
There is one lower input of at most $n$ vectors from $C$ such that
every signing satisfies all the lower target-norm bounds
simultaneously. Every $1$-symmetric source body, and every body
whose minimum-volume enclosing ellipsoid is $RB_2^n$, satisfies
the hypothesis.
\end{maintheorem}

Consequently full balancing between arbitrary symmetric sequence
norms is characterized by
\[
 \operatorname{vb}(C,B_Y)\asymp
       \left(\max_{v\in C}\|v\|_2\right)\|\one\|_Y.
\]
For the permutation hull
$C_a^{\rm sym}=\conv\{\pi C_a:\pi\in\mathfrak S_n\}$ this becomes
\begin{equation}\label{UB-eq:permuted-boxes-main}
 \operatorname{vb}(C_a^{\rm sym},B_Y)
       \asymp\|a\|_2\varphi_Y(n),\qquad
 \operatorname{vb}(C_a^{\rm sym},B_q^n)
       \asymp n^{1/q}\|a\|_2.
\end{equation}
At $a_i=i^{-1/2}$, allowing coordinate permutations changes
full balancing by order $\sqrt{\log(n+1)}$ for every symmetric
sequence target. Propositions~\ref{UB-prop:box-factorization}
and \ref{UB-prop:auxiliary-profile-obstruction} show that the
optimal Hilbert-factorization cost and every auxiliary-norm
martingale-type profile sum are at least
$c\sqrt{\log(n+1)}$ for the aligned box itself, whose cube
balancing is constant. Section~\ref{UB-sec:boxes} gives the proofs.

\section{The volume converse}\label{UB-sec:converse}
For a symmetric convex body \(C\subset\mathbb R^n\), set
\(C_S=C\cap\mathbb R^S\).

\subsection{Partial colorings at the origin}
We first prove the converse using only the hypothesis at the origin.
The key is to use the restriction that attains the largest inverse
volume. In its normalization every smaller coordinate section has
volume at least one. This bounds the coordinate projections and hence
the increase in volume upon adding a cube.

\begin{lemma}[A weighted packing of cubes]\label{UB-lem:pack}
Let $B\subset\R^n$ be a convex body of volume one, with
$\vol_{|S|}(B\cap\R^S)\ge1$ for every $S\subseteq[n]$, and $0\in B$.
Suppose that for every nonempty $S$ there is $u_S\in B\cap\R^S$ with
at least $\alpha |S|$ coordinates of magnitude at least $L$, where
$0<\alpha\le1$ and $L>0$. Then for every $0<p<1$,
\[
 1-p+p^{1-\alpha}\le (1+L^{-1/2})^2.
\]
In particular, $\alpha=1/2$ and $p=1/4$ give $L\le36+16\sqrt5$.
\end{lemma}
\begin{proof}
Let $Q=[-1,1]^n$ and let $P_J$ project onto $\R^J$. We give volume one
to the origin in dimension zero. For $j=|J|$, the Rogers--Shephard
projection-section inequality gives
\[
 \vol_j(P_JB)\,\vol_{n-j}(B\cap\R^{J^c})\le\binom nj\vol_n(B).
\]
Indeed, over the set $sP_JB$, $0\le s\le1$, each fiber contains a
translate of $(1-s)(B\cap\R^{J^c})$. Integrating this estimate in the
radial coordinate of $P_JB$ gives the factor
$j\int_0^1s^{j-1}(1-s)^{n-j}\,ds=1/\binom nj$ for $j\ge1$.
Thus $\vol_j(P_JB)\le\binom nj$.
Adding a coordinate segment of length $2t$ increases volume by $2t$
times the volume of the perpendicular projection, by integration along
the fibers. Iterating over the coordinates gives
\begin{equation}\label{UB-eq:pack-upper}
 \frac{\vol_n(B+tQ)}{(2t)^n}
 =\sum_{J\subseteq[n]}\frac{\vol_{|J|}(P_JB)}{(2t)^{|J|}}
 \le\sum_{j=0}^n\frac{\binom{n}{j}^{\!2}}{(2t)^j}
 \le (1+(2t)^{-1/2})^{2n}.
\end{equation}

For the reverse estimate set $u_\varnothing=0$ and take $0<2t<L$.
Give the cube $u_S+tQ$ weight
\[
 w(S)=p^{(1-\alpha)|S|}(1-p)^{n-|S|}.
\]
A point $z$ in this cube determines a set
$J(z)=\{i:|z_i|>t\}$ satisfying
\[
 \{i:|(u_S)_i|\ge L\}\subseteq J(z)\subseteq S.
\]
The first inclusion uses $L-t>t$ and the second uses the support of
$u_S$. In particular $|J(z)|\ge\alpha|S|$. The total weight at $z$
is at most
\[
 \sum_{S:\,z\in u_S+tQ}w(S)
 \le p^{-|J(z)|}\sum_{S\supseteq J(z)}p^{|S|}(1-p)^{n-|S|}
 =1.
\]
All cubes lie in $B+tQ$, so integration yields
\[
 (1-p+p^{1-\alpha})^n=\sum_S w(S)
 \le\frac{\vol_n(B+tQ)}{(2t)^n}.
\]
Apply \eqref{UB-eq:pack-upper}, take $n$th roots and let $2t$ increase to $L$.
\end{proof}

\begin{proof}[The center-start converse in Theorem~\ref{UB-thm:partial}]
Suppose $A\ne0$ and write $V=\mathcal V(A,K)$,
$D=\operatorname{hd}_{1/2}(A,K)$. Both are positive by testing a
nonzero column. Choose a restriction $I$ attaining $V$ and relabel it
as $[n]$. The map $A_I$ is injective. Then
\[
 B=V A_I^{-1}K,\qquad
 \vol_n(B)=1,\qquad
 \vol_{|S|}(B\cap\R^S)=V^{|S|}\vol_{|S|}(A_S^{-1}K)\ge1
 \quad(\varnothing\ne S\subseteq I).
\]
Multiplying any witnessing partial coloring on $S$ by $V/D$ gives a
point in $B\cap\R^S$ with at least half of its coordinates in $S$
of magnitude $V/D$. Lemma~\ref{UB-lem:pack} gives
$V\le(36+16\sqrt5)D$. The zero map is immediate.
\end{proof}

\subsection{The dual description and the sharp dependence on the fraction}
For $F=A^*K^\circ\subseteq\R^N$, let $f(t)$ be its fat-shattering
dimension at margin $t>0$. Thus $f(t)$ is the largest cardinality of
a set $S$ for which there are thresholds $b_i$ such that every sign
pattern $\epsilon$ on $S$ has a witness $v\in F$ with
$\epsilon_i(v_i-b_i)\ge t$ for all $i\in S$.
The class $F$ is the set of evaluations of dual unit functionals on
the given columns. We use the convention that $B_1^n$ denotes the
ordinary unit ball of $\ell_1^n$.

\begin{theorem}[Dual cubes and hereditary partial discrepancy]\label{UB-thm:dual-cubes}
Put $r_k=\sup(\{t>0:f(t)\ge k\}\cup\{0\})$ and $R=\max_{1\le k\le N} k r_k$.
Then
\begin{align}
 r_k&=\max_{|S|=k}\ \inf_{x\in\R^S\setminus\{0\}}
                \frac{\|A_Sx\|_K}{\|x\|_1},\label{UB-eq:dual-radii}\\
 R&=\sup_{t>0}t f(t)\asymp\mathcal V(A,K).\label{UB-eq:dual-maximum}
\end{align}
For $0<\alpha\le1$, let $\widetilde D_\alpha$ be the maximum over nonempty $S$ of the infimum of $\|A_Sx\|_K$ when at least $\alpha|S|$ coordinates have
magnitude at least one and the others are unrestricted. Then
\[
 c\alpha\mathcal V(A,K)\le\alpha R
 \le\widetilde D_\alpha\le\operatorname{hd}_\alpha(A,K).
\]
The linear dependence of the lower bound on $\alpha$ is sharp.
\end{theorem}

\begin{proof}
Since $F$ is symmetric and convex, the threshold condition is equivalent
to $t[-1,1]^S\subseteq P_S F$. Indeed, for $x\in\R^S$ test the
sign patterns of $x$ and $-x$, subtract the witnesses and divide by
two. The resulting point of $P_S F$ pairs with $x$ to at least
$t\|x\|_1$. Separation gives the cube inclusion, which in turn allows
zero thresholds. The support function of $P_SF$ is $\|A_Sx\|_K$.
This proves \eqref{UB-eq:dual-radii} and the equality in
\eqref{UB-eq:dual-maximum}. On a set attaining $R$, every admissible
$x$ has $\|x\|_1\ge\alpha|S|$, proving the last two inequalities.

Here is the relevant form of Vershynin's coordinate volume ratio
theorem \cite[Theorem 3.1]{VershyninCells}. For an origin-symmetric
convex body $B\subset\R^n$ and $1\le m<n$ there exists $S$ of size $m$
such that
\begin{equation}\label{UB-eq:coordinate-volume-ratio}
 B\cap\R^S\subseteq n\Lambda_m(B) B_1^S,
 \qquad
 \Lambda_m(B)=\max_{|J|\le m}
 \left(\frac{C_0^n\vol_n(B)}
 {\vol_{|J|}(B\cap\R^J)}\right)^{1/(n-|J|)}.
\end{equation}
Here $C_0\ge1$ is universal. The factor $n$ converts the normalized
$L_1$ ball in that theorem to our convention.
When $A=0$ both quantities in \eqref{UB-eq:dual-maximum} vanish.
Otherwise apply this to the normalized maximizing restriction $B$
in the preceding proof, with $V=\mathcal V(A,K)$. For $n\ge2$, take $m=\lfloor n/2\rfloor$.
Every denominator is at least one, so $\Lambda_m(B)\le C_0^2$.
Consequently $r_m\ge V/(n C_0^2)$ and $R\ge V/(3C_0^2)$.
For $n=1$, $r_1=2V$. Conversely, a set $S$ attaining $r_k>0$
satisfies $A_S^{-1}K\subseteq r_k^{-1} B_1^S$, whence
\begin{equation}\label{UB-eq:dual-to-volume}
 d_k(A)\ge\tfrac12(k!)^{1/k}r_k\ge k r_k/(2e).
\end{equation}
This proves \eqref{UB-eq:dual-maximum}.

For $A=I_n$ and $K=B_1^n$, one has
$\operatorname{hd}_\alpha=\lceil\alpha n\rceil$ and
$\mathcal V=(n!)^{1/n}/2$. Take $n\ge 1/\alpha$.
\end{proof}

Thus Vershynin's theorem already gives a second proof of the
half-coloring converse. The weighted packing proof gives an explicit
constant and uses only volumes and coordinate projections.
Mendelson \cite{MendelsonDisc} studies the relation of discrepancy to
combinatorial dimension for random coordinate projections.
Here the equivalence is deterministic and holds for every fixed list.

\begin{remark}[The Euclidean section conjecture]\label{UB-rem:euclidean-section}
Conjecture~3 of \cite{DNTT} asks whether every symmetric body of
volume at most one has a nonempty coordinate section $S$ of Euclidean
radius at most $C\sqrt{|S|}$. The octahedral obstruction discussed
in \cite[Section 3]{VershyninCells} disproves this formulation.
Indeed, $B=(n!)^{1/n}B_1^n/2$ has volume one and
\[
 \max_{x\in B\cap\R^S}\|x\|_2=(n!)^{1/n}/2\ge n/(2e)
 \qquad(\varnothing\ne S\subseteq[n]).
\]
The $\ell_1$ bound in \eqref{UB-eq:coordinate-volume-ratio} is
precisely what partial coloring needs, since the saturated coordinates
contribute their full number to that norm.
\end{remark}

\subsection{A stronger constant for arbitrary starting points}

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\node[anchor=west,font=\bfseries,text=Ink] at (0,4.55)
 {Nested coordinate spaces bound the mixed-volume expansion};
\foreach \i in {0,...,7}{
 \draw[fill=Teal!20,draw=Teal] (.45*\i,3.35) rectangle +(.36,.5);}
\foreach \i in {0,...,3}{
 \draw[fill=Blue!25,draw=Blue] (.45*\i,2.35) rectangle +(.36,.5);}
\foreach \i in {0,1}{
 \draw[fill=Purple!25,draw=Purple] (.45*\i,1.35) rectangle +(.36,.5);}
\draw[fill=Amber!30,draw=Amber] (0,.35) rectangle +(.36,.5);
\node[anchor=west] at (3.9,3.6) {$S_0,\quad |S_0|=8$};
\node[anchor=west] at (3.9,2.6) {$S_1,\quad |S_1|\le4$};
\node[anchor=west] at (3.9,1.6) {$S_2,\quad |S_2|\le2$};
\node[anchor=west] at (3.9,.6) {$S_3,\quad |S_3|\le1$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt},thick]
 (0,0)--(3.5,0);
\node[anchor=north,align=center] at (1.75,-.35)
 {$\displaystyle\sum_i d_i=\sum_{j\ge1}|S_j|<N$\\
 coordinate survival depths};
\node[anchor=north west,draw=Ink,rounded corners,fill=Pale,
 align=left,inner sep=8pt,text width=5.2cm] at (6.8,3.95)
 {A surviving mixed-volume term has\\[3pt]
 $\displaystyle\sum_{j\ge h}a_j\le |S_h|$.\\[6pt]
 Hence $\displaystyle\sum_j ja_j<N$.\\[8pt]
 Coefficient words and coordinate flags\\
 each have total depth below $N$.\\[6pt]
 Each count is at most\\[3pt]
 $\displaystyle\binom{2N}{N}\le4^N$.};
\end{tikzpicture}
\caption{The same dimension budget counts the surviving mixed-volume
terms and the possible coordinate flags. The diagram displays one
eight-coordinate flag. The proof applies to every flag and every
symmetric convex body; it uses no independence among the increments.}
\label{UB-fig:flag}
\end{figure}

\begin{lemma}\label{UB-lem:volume}

Suppose that for every nonempty $S\subseteq[n]$ and every $x\in[-1,1]^S$ there is $y\in[-1,1]^S$ such that
\begin{equation}
\#\{i\in S:|y_i|=1\}\ge |S|/2,
\qquad y-x\in D C_S.                                  \label{UB-mv-8.1}
\end{equation}
Then
\begin{equation}
\boxed{\operatorname{vol}_n(C)^{1/n}\ge\frac1{8D}.}     \label{UB-mv-8.2}
\end{equation}
The same bound holds in every coordinate section.

\end{lemma}

\begin{proof}
The proof accounts for the volumes of the possible sums of increments. Counting their norm radii separately would retain the number of rounding stages.

\smallskip\noindent\textbf{The volume of one nested sum.}

Let
\[
[n]=S_0\supset S_1\supset\cdots\supset S_\ell\ne\varnothing,
\qquad |S_j|\le 2^{-j}n,
\]
and define
\[
M_{\mathcal S}=C_{S_0}+C_{S_1}+\cdots+C_{S_\ell}.
\]
We claim that
\begin{equation}
\operatorname{vol}_n(M_{\mathcal S})
 \le \binom{2n}{n}\operatorname{vol}_n(C)
 \le4^n\operatorname{vol}_n(C).                         \label{UB-mv-8.3}
\end{equation}

Use the Minkowski mixed-volume polynomial \cite{MixedVolume}:
\begin{equation}
\operatorname{vol}_n\Bigl(\sum_{j=0}^{\ell}t_jC_{S_j}\Bigr)
 =
\sum_{\substack{a_0+\cdots+a_\ell=n\\a_j\ge0}}
 \frac{n!}{a_0!\cdots a_\ell!}
 V(C_{S_0}[a_0],\ldots,C_{S_\ell}[a_\ell])
 \prod_jt_j^{a_j}.                                    \label{UB-mv-8.4}
\end{equation}
Its coefficients are nonnegative. Monotonicity and $C_{S_j}\subseteq C$ give
\begin{equation}
V(C_{S_0}[a_0],\ldots,C_{S_\ell}[a_\ell])
\le\operatorname{vol}_n(C).                            \label{UB-mv-8.5}
\end{equation}
A nonzero term must also satisfy
\begin{equation}
\sum_{j\ge h}a_j\le |S_h|\qquad(1\le h\le\ell).         \label{UB-mv-8.6}
\end{equation}
To justify this vanishing criterion, scale all the bodies with index at least $h$ by one variable $t$, keeping the other variables fixed and positive. Their sum lies in the space $\mathbb R^{S_h}$, so the resulting volume grows at most as $t^{|S_h|}$ as $t\to\infty$. Nonnegativity of the coefficients in \eqref{UB-mv-8.4} forces every higher-degree term to vanish.

For a surviving term,
\begin{equation}
\sum_{j=0}^{\ell}j a_j
 =\sum_{h=1}^{\ell}\sum_{j\ge h}a_j
 \le\sum_{h=1}^{\ell}|S_h|<n.                          \label{UB-mv-8.7}
\end{equation}
The multinomial coefficient counts words of length $n$ in which the symbol $j$ occurs $a_j$ times. Thus the sum of all surviving multinomial coefficients is at most the number of vectors
\[
(d_1,\ldots,d_n)\in\mathbb Z_{\ge0}^n,
\qquad \sum_i d_i\le n.
\]
Stars and bars gives $\binom{2n}{n}$. Substituting $t_j=1$ in \eqref{UB-mv-8.4} proves \eqref{UB-mv-8.3}.

\smallskip\noindent\textbf{Counting the possible flags.}

A nested flag is determined by the survival depths of its coordinates:
\[
d_i=\max\{j:i\in S_j\},\qquad
S_j=\{i:d_i\ge j\}.
\]
They satisfy
\[
\sum_i d_i=\sum_{j\ge1}|S_j|<n.
\]
Consequently there are at most $\binom{2n}{n}\le4^n$ flags. Let
\[
M=\bigcup_{\mathcal S}M_{\mathcal S}
\]
be the union over every such flag, including the flag consisting only of $[n]$. Equation \eqref{UB-mv-8.3} gives
\begin{equation}
\operatorname{vol}_n(M)\le16^n\operatorname{vol}_n(C).  \label{UB-mv-8.8}
\end{equation}

\smallskip\noindent\textbf{The rounding sequence covers a fundamental domain.}

Start at any $x\in[-1,1]^n$ and apply \eqref{UB-mv-8.1}. Freeze all newly integral coordinates and apply \eqref{UB-mv-8.1} to the remaining coordinate set. After finitely many steps a cube vertex $v$ has been reached. The successive displacements lie in $D C_{S_j}$ for a halving flag. Therefore
\begin{equation}
[-1,1]^n\subseteq\{-1,1\}^n+D M.                       \label{UB-mv-8.9}
\end{equation}

Every vertex of the cube belongs to the same coset of $2\mathbb Z^n$. Periodize $D M$ over that coset and integrate on the fundamental domain $[-1,1)^n$. The cover \eqref{UB-mv-8.9} implies
\begin{equation}
\operatorname{vol}_n(D M)
 =
\int_{[-1,1)^n}
 \sum_{v\in\mathbf1+2\mathbb Z^n}\mathbf1_{D M}(x-v)\,dx
\ge2^n.                                               \label{UB-mv-8.10}
\end{equation}
Equations \eqref{UB-mv-8.8} and \eqref{UB-mv-8.10} yield
\[
2^n\le D^n16^n\operatorname{vol}_n(C),
\]
which is \eqref{UB-mv-8.2}. Restricting the hypothesis to any coordinate set gives the last statement.\end{proof}

The geometric argument also admits other dimension schedules. If all
allowed flags satisfy \(\sum_{j\ge1}|S_j|\le L\), both combinatorial
factors above are at most \(\binom{n+\lfloor L\rfloor}{n}\). The
half-rounding bound is the case \(L<n\).

\section{Covariance, Gaussian comparison and one mean repair}\label{UB-sec:repair}
We use the following form of the Bansal--Garg covariance theorem
\cite[Theorem 2.5]{Bansal}. If $L\subset\mathbb R^s$ has
$\dim L\ge(1/\kappa+\zeta)s$, there is $U_0\succeq0$ with
\begin{equation}\label{UB-eq:BG}
 \operatorname{range}U_0\subset L,\quad
 (U_0)_{ii}\le1,\quad U_0\preceq\kappa\diag U_0,\quad
 \tr U_0\ge\zeta s.
\end{equation}
Dividing by $\kappa$ bounds its operator norm by one. This is the
only covariance existence theorem used below.

\begin{lemma}[Tests controlled by one covariance]\label{UB-lem:tests}
Let $Z$ be a bounded continuous martingale in $[0,1]^n$, started at
$z$, whose terminal point $V$ is binary. Suppose its covariance density
satisfies $U\preceq c^{-1}\diag U$ for a fixed $c\in(0,1]$.
For every Hermitian $J$ and positive definite matrices $F_i(0),F_i(1)$
of a common size,
\begin{equation}\label{UB-eq:matrix}
 \mathbb E\tr e^{J+c\sum_i\log F_i(V_i)}
 \le\tr\exp\left(J+c\sum_i
       \log[(1-z_i)F_i(0)+z_iF_i(1)]\right).
\end{equation}
In particular $\Pr(V=v)\le
[\prod_i z_i^{v_i}(1-z_i)^{1-v_i}]^c$.
If the path lies in $z+H$, then
$V-z\cx Cc^{-1/2}G_H$.
\end{lemma}
\begin{proof}
Set $A_i(t)=(1-t)F_i(0)+tF_i(1)$,
$K(w)=J+c\sum_i\log A_i(w_i)$ and $\Phi(w)=\tr e^{K(w)}$.
Let $G$ be the positive semidefinite Gram matrix of the first
derivatives of $K$, in the Kubo--Mori form
\[
 \langle B,C\rangle_K
 =\int_0^1\tr(e^{(1-s)K}Be^{sK}C)\,ds.
\]
Write $L_i=D\log(A_i)[F_i(1)-F_i(0)]$ and
$M_i=D^2\log(A_i)[F_i(1)-F_i(0),F_i(1)-F_i(0)]$.
The diagonal second derivative is
$G_{ii}+c\tr(e^KM_i)$.
Lieb's concavity of $\tr e^{H+\log A}$ \cite{Lieb} gives
$G_{ii}/c+c\tr(e^KM_i)\le0$.
Hence the Itô drift is
\[
 \tfrac12\{\tr(UG)+c\sum_i U_{ii}\tr(e^KM_i)\}
 \le\tfrac12\sum_iU_{ii}
          \{G_{ii}/c+c\tr(e^KM_i)\}\le0.
\]
All functions are bounded on the cube. Stopping and bounded convergence
prove \eqref{UB-eq:matrix}. Scalar coordinate indicators, obtained by
positive approximation, give the atom bound.

For the Gaussian assertion, put $\kappa=1/c$. For
$\|\theta\|_\infty\le1/(2\kappa)$, the potential
\[
 \exp\{\langle\theta,Z-z\rangle+
                 2\kappa\sum_i\theta_i^2Z_i(1-Z_i)\}
\]
has nonpositive drift: its logarithmic gradient $b$ has
$|b_i|\le2|\theta_i|$, and its drift divided by the potential is
at most $-2\kappa\sum_i\theta_i^2U_{ii}+\frac12b^TUb\le0$.
For the remaining coordinates,
$|\theta_i|\le2\kappa\theta_i^2$.
Splitting off those coordinates gives
\[
 \mathbb Ee^{\langle\theta,V-z\rangle}
       \le e^{2\kappa\|\theta\|_2^2}.
\]
Replace $\theta$ by $P_H\theta$ and apply
the subgaussian convex-order theorem of Liu and van Handel, using
the proof of Song and Talagrand \cite[Theorem 0.1]{SongTalagrand}. The exponential argument also applies
at a compact nonbinary terminal set, by dropping the nonnegative
remaining-coordinate term.
\end{proof}

\begin{theorem}[One repair retains all tests]\label{UB-thm:repair}
Let $P$ be a compact polytope and $R\subset P$ compact. From every
$z\in P$, suppose there is a mean-$z$ law $\mu_z$ on $R$ with a fixed
Gaussian comparison $V-z\cx G_\Sigma$ and
$\mu_z\{A(V-z)\in K\}\ge\alpha>0$, where $K$ is closed, symmetric and
convex. Then each $x\in P$ has a mean-$x$ law $\nu$ on $R$ and
a mean-$z^*$ law $\mu^*$ such that
\[
 \nu\le\alpha^{-1}\mu^*,\qquad
 A(V-z^*)\in K\quad(\nu\hbox{-a.s.}),\qquad
 V-x\cx C\sqrt{\log(2/\alpha)}G_\Sigma.
\]
Put $\tau(\alpha)=\varphi(\Phi^{-1}(\alpha))/\alpha$ for
$0<\alpha<1$ and $\tau(1)=0$. Then
\[
 x-z^*\in\tau(\alpha)\Sigma^{1/2}B_2.
\]
The centered physical support belongs to
\[
 K+\bigl(K\cap\tau(\alpha)(A\Sigma A^*)^{1/2}B_2\bigr).
\]
If $R$ is binary and every $\mu_z$ satisfies
\eqref{UB-eq:matrix}, the same $\nu$ satisfies that inequality with
right side multiplied by $\alpha^{-1}$ and $z$ replaced by $z^*$.
It has
\[
 \HH(\nu)\ge c\sum_i h(x_i)-\log(1/\alpha),\qquad
 c\sum_i I(V_i:Q)\le I(V:Q)+\log(1/\alpha)
\]
for every quantum encoding of $V\sim\nu$.
\end{theorem}
\begin{proof}
Triangulate $P$ with mesh tending to zero, respecting all faces.
At each simplex vertex $z_i$, condition $\mu_{z_i}$ on its good event
and let $t_i$ be the resulting mean. A supporting slack tight at
$z_i$ has nonnegative values and mean zero, so both laws and $t_i$
stay in its minimal face. Affine interpolation of $z_i\mapsto t_i$
is a continuous face-preserving map $T:P\to P$.

Such a map is onto. Apply Brouwer to
$z\mapsto\operatorname{proj}_P(z+x-Tz)$. At a fixed point set
$n=x-Tz$. The projection inequality gives
$\langle n,w-z\rangle\le0$ for every $w\in P$.
Since $Tz$ lies in the minimal face at $z$,
$\langle n,Tz-z\rangle=0$. Taking $w=x$ gives $|n|^2\le0$.
Thus $Tz=x$.

Mix the conditioned and unconditioned laws with the barycentric
coefficients of this $z$ in one simplex. Their limits along a common
subsequence are $\nu,\mu^*$, and the shrinking source simplex tends to
$z^*$. Compactness of $R$ gives the limits. Their means, domination,
closed hard support and every fixed convex or matrix test pass to
the same subsequence. In particular $A(x-z^*)\in K$.

For $W=V-z^*$, a linear test of Gaussian variance
$\sigma^2$ satisfies under $\nu$
\[
 \Pr(|\langle u,W\rangle|>s)
 \le\min\{1,2\alpha^{-1}e^{-s^2/(2\sigma^2)}\}.
\]
Writing $L=\log(2/\alpha)$, integration gives
$\mathbb E_\nu e^{\langle u,W\rangle^2/(10L\sigma^2)}<2$.
For an independent copy $Z'$ of $Z=\langle u,W\rangle$,
symmetrization and expansion of even moments give
$\mathbb E e^{t(Z-\mathbb EZ)}\le e^{80Lt^2\sigma^2}$.
Apply \cite[Theorem 0.1]{SongTalagrand}, on the range of $\Sigma$.
For the mean displacement, domination and convex order give
\[
 \langle u,\mathbb E_\nu W\rangle
 \le\inf_t\{t+\alpha^{-1}\mathbb E(\sigma G-t)_+\}
 =\sigma\tau(\alpha).
\]
Testing $u$ and $-u$ proves the ellipsoid bound. Subtracting
$A(x-z^*)$ from the hard support and using symmetry proves the
displayed refined support.

The atom bound of Lemma~\ref{UB-lem:tests} gives
$\nu(v)\le\alpha^{-1}[\prod_i(z_i^*)^{v_i}(1-z_i^*)^{1-v_i}]^c$.
Taking $-\mathbb E_\nu\log$ yields
\[
 \HH(\nu)\ge c\sum_i\{h(x_i)+
 D(\operatorname{Bern}(x_i)\Vert\operatorname{Bern}(z_i^*))\}
                   -\log(1/\alpha).
\]
Coordinates with $z_i^*\in\{0,1\}$ are fixed by domination.

For completeness, write a classical--quantum state as
$\rho_{VQ}=\sum_v|v\rangle\langle v|\otimes\rho_v$,
$\rho_Q=\sum_v\rho_v$, and
$\rho_{i,s}=\sum_{v:v_i=s}\rho_v$.
In the repaired matrix inequality take
$F_i(s)=\rho_{i,s}/\operatorname{Bern}(z_i^*)(s)$ and
$J=(1-nc)\log\rho_Q$.
Its right side is $\alpha^{-1}\tr\rho_Q=\alpha^{-1}$.
The Gibbs variational principle gives
\[
 D(\rho_{VQ}\Vert\nu\otimes\rho_Q)
 \ge c\sum_iD(\rho_{V_iQ}\Vert
       \operatorname{Bern}(z_i^*)\otimes\rho_Q)-\log(1/\alpha).
\]
Positive regularization handles singular states. If the classical
marginal is $\nu$, the left side is $I(V:Q)$ and each summand is
$I(V_i:Q)+D(\operatorname{Bern}(x_i)\Vert
\operatorname{Bern}(z_i^*))$. Dropping the latter terms proves the
claim. Here $D(\rho\Vert\sigma)=\tr\rho(\log\rho-\log\sigma)$;
the definition includes classical relative entropy on diagonal states.
\end{proof}

\section{Gaussian sections and feasible posterior motion}\label{UB-sec:posterior}
All coordinates below are restricted to the active set at the start of
one attempt. The Gaussian reference may live on a proper linear
subspace. Its missing directions are charged to the same dimension
budget as the current face.
\begin{proposition}\label{UB-prop:attempt}

At the start of an attempt, suppose there are $s$ active coordinates. Before half of them become integral, suppose the current feasible tangent $H_t$ satisfies
\begin{equation}
\dim H_t\ge\beta s_t,\qquad s_t>s/2.                    \label{UB-post-2.1}
\end{equation}
Let $D\subseteq\mathbb R^s$ be closed, symmetric and convex. Suppose a linear space $W\subseteq\mathbb R^s$ satisfies
\begin{equation}
\operatorname{codim}W\le\beta s/2048,
\qquad \gamma_W(D\cap W)\ge e^{-\alpha s}.              \label{UB-post-2.2}
\end{equation}
There is a bounded continuous martingale, started at the prescribed point and stopped in its initial face, with these properties:

\begin{enumerate}
\item Every stopped displacement lies in $C_{\beta,\alpha}D$, where
   \begin{equation}
   C_{\beta,\alpha}=
   \frac{256}{\beta}\exp(2048\alpha/\beta).              \label{UB-post-2.3}
   \end{equation}
\item At least half the active coordinates become integral with probability at least $31/32$.
\item Its instantaneous coefficient covariance $V_t$ satisfies
   \begin{equation}
   V_t\preceq\frac8\beta\operatorname{diag}V_t.          \label{UB-post-2.4}
   \end{equation}

\end{enumerate}
The statement is valid for every starting point in every subsequent face with the same constants. It also admits additional linear constraints whenever \eqref{UB-post-2.1} remains valid.

\end{proposition}

\begin{proof}

Write $d=\dim W$, and identify $W$ with a Euclidean space. Set
\[
\varepsilon=\beta/256,\qquad D_*=\beta s/16.
\]
The Gaussian dilation identity on $W$ is
\begin{equation}
\frac{d}{d\log r}\log\gamma_W(rD\cap W)
 =d-\operatorname{tr}_W\operatorname{Cov}(G_W\mid G_W\in rD).
                                                               \label{UB-post-2.5}
\end{equation}
Integrating \eqref{UB-post-2.5}, using \eqref{UB-post-2.2}, yields a scale
\[
1\le r\le\exp(2048\alpha/\beta)
\]
for which the centered conditional Gaussian $\nu_0$ on $W$ has covariance $\Sigma_0$ satisfying
\[
0\prec_W\Sigma_0\preceq P_W,\qquad
d-\operatorname{tr}_W\Sigma_0\le\beta s/2048.
\]
The covariance is extended by zero on $W^\perp$. The ambient deficit is therefore
\begin{equation}
D_0=s-\operatorname{tr}\Sigma_0
 \le\beta s/1024.                                      \label{UB-post-2.6}
\end{equation}

All posterior parameters now live on $W$:
\[
\nu_{B,c}(dy)\propto
 \exp\{\langle c,y\rangle-\tfrac12\langle By,y\rangle\}\nu_0(dy),
\quad c\in W,\quad B\succeq_W0.
\]
Its mean $a$ lies in $W$, and
\[
0\prec_W\Sigma\preceq_W(I_W+B)^{-1}\preceq P_W.
\]
Require $x+a/\varepsilon$ to remain in its current face. Stop when half the coordinates have become integral, when $D_t=s-\operatorname{tr}\Sigma_t$ reaches $D_*$, or at posterior time one.

At a state before stopping, let $E$ be the span of the covariance eigenvectors with eigenvalues at least $1/2$, considered as a subspace of $\mathbb R^s$. The zero eigenvalues on $W^\perp$ are included in the ambient deficit. Hence
\begin{equation}
\operatorname{codim}E\le2D_t<\beta s/8,
\qquad
\dim(H_t\cap E)\ge3\beta s/8.                          \label{UB-post-2.7}
\end{equation}
The covariance theorem \eqref{UB-eq:BG}, with $\kappa=8/\beta$, gives a matrix $U\succeq0$ satisfying
\begin{equation}
\begin{aligned}
\operatorname{range}U&\subseteq H_t\cap E\subseteq W,\\
U&\preceq\kappa\operatorname{diag}U,\\
\|U\|_{\rm op}&\le\tfrac12,\\
\operatorname{tr}U&\ge\beta^2s/128,\\
U&\preceq2\Sigma^2.
\end{aligned}                                          \label{UB-post-2.8}
\end{equation}
In particular $4\Sigma^2-U$ is positive definite on $W$. The strict inequality permits a locally smooth selection: choose locally constant admissible matrices $U_j$, take a smooth square partition of unity $\sum_j\eta_j^2=1$, and put
\[
U(\Sigma)=\sum_j\eta_j(\Sigma)^2U_j.
\]
The selected field retains its range in the fixed space $H_t\cap W$, the sub-isotropic inequality, the operator-norm cap and the trace lower bound in \eqref{UB-post-2.8}. Its comparison with the moving covariance is $U(\Sigma)\prec_W4\Sigma^2$. No claim that its range stays in the moving spectral space $E$ is needed. If $R_jR_j^{\mathsf T}=U_j$, use
\begin{equation}
M_j=\eta_j\Sigma_W^{-1}R_j,
\qquad Q=\sum_jM_jM_j^{\mathsf T}
       =\Sigma_W^{-1}U\Sigma_W^{-1}\prec4P_W,            \label{UB-post-2.9}
\end{equation}
where $\Sigma_W^{-1}$ is the inverse on $W$, extended by zero. The controlled posterior equations are
\begin{equation}
dc_t=\sum_jM_j\,dW_t^{(j)}+Q_ta_t\,dt,
\qquad dB_t=Q_t\,dt,
\qquad da_t=\sum_j\Sigma_tM_j\,dW_t^{(j)}.              \label{UB-post-2.10}
\end{equation}
The barycenter covariance is $U_tdt$. Its range lies in the current tangent, while its coefficient rescaling has covariance $V_t=U_t/\varepsilon^2$. This proves \eqref{UB-post-2.4}.

For completeness, singularity outside $W$ creates no existence issue in \eqref{UB-post-2.10}. On $W$, the posterior covariance is positive definite on every compact parameter set, the factors are locally smooth, and the partition is locally finite. Moreover $0\preceq B_t\preceq4tP_W$, the barycenter stays in the bounded set $\varepsilon(P-x)$, and the drift and diffusion covariance of $c_t$ are bounded. The solution therefore continues until a stopping event. A strict change of face reduces its dimension, so at most $s$ such changes occur during an attempt.

The likelihood calculation takes place on $W$. For a fixed $y\in W$, the stopped likelihood stochastic exponential has quadratic variation at most
\[
4\bigl(|y|+\varepsilon\sqrt s\bigr)^2.
\]
Novikov's criterion and Tonelli's theorem preserve the posterior second moment. The bounded coefficient martingale gives
\begin{equation}
\mathbb E|a_\tau|^2\le\varepsilon^2s/4,
\qquad
\mathbb ED_\tau=D_0+\mathbb E|a_\tau|^2.                \label{UB-post-2.11}
\end{equation}
Since $D_\tau\ge0$,
\begin{equation}
\Pr(D\text{ reaches }D_*)
\le\frac1{64}+\frac{\beta}{16384}.                      \label{UB-post-2.12}
\end{equation}
On the event that time one is reached before either other stopping event, the trace bound in \eqref{UB-post-2.8} holds throughout the attempt. Thus
\begin{equation}
\Pr(\text{clock failure})
\le\frac{\varepsilon^2s/4}{\beta^2s/128}
=\frac1{2048}.                                         \label{UB-post-2.13}
\end{equation}
The sum of \eqref{UB-post-2.12} and \eqref{UB-post-2.13} is below $1/32$. Finally every posterior is supported in $rD\cap W$. Its stopped barycenter belongs to that convex set, so the coefficient increment belongs to $(r/\varepsilon)D$. This proves the hard displacement bound.\end{proof}
\begin{lemma}\label{UB-lem:rank}

With the notation of Theorem B, there is a bounded continuous martingale $Z_t$ in $F$, started at $x$, which stops at a point $z$ having at most $\lceil2q/\beta\rceil$ active coordinates and satisfies
\begin{equation}
T(Z_t-x)=0,
\qquad
d\langle Z\rangle_t\preceq
 \frac8\beta\operatorname{diag}(d\langle Z\rangle_t).   \label{UB-rank-3.1}
\end{equation}
If $q=0$, it can be run to a vertex.

\end{lemma}

\begin{proof}

At a state with current tangent $H_t\subseteq H$ and $s>2q/\beta$ active coordinates,
\begin{equation}
\dim(H_t\cap\ker T)
\ge\beta s-q>\beta s/2.                                \label{UB-rank-3.2}
\end{equation}
Apply \eqref{UB-eq:BG} in the current $s$-coordinate space. It gives a nonzero positive semidefinite covariance $U_t$, with range in $H_t\cap\ker T$, satisfying the sub-isotropic bound in \eqref{UB-rank-3.1}. While the face remains fixed, use one such constant covariance and stop the Brownian motion at its first exit from the relative interior of that face.

This exit time has finite expectation. Indeed, the stopped process lies in a bounded polytope, whereas its expected squared displacement at time $t\wedge\tau$ equals $\operatorname{tr}(U_t)\mathbb E(t\wedge\tau)$. The positive trace bounds the latter uniformly in $t$. At the exit, restart on the smaller face. There are at most $\dim F$ strict face drops. Condition \eqref{UB-rank-3.2} prevents the construction from stopping before the required active count is reached. The range condition gives zero physical displacement throughout. When $q=0$, the same argument applies until no active coordinates remain. \end{proof}

The rank used here is \(\operatorname{rank}(T|H)\). Ambient coefficients
that vanish on \(H\) create no rank cost.

\subsection{The coordinate-section input}
We use \cite[Theorem 10]{DNTT} in the following normalization.
There is a decreasing $\eta(\delta)\le Ce^{C/\delta}$ such that
if every coordinate section of a symmetric body $B\subset\mathbb R^s$
of dimension $k$ has volume at least one, then some
$(s-k)$-dimensional space $W$ satisfies
\[
 \gamma_W(\eta(k/s)B\cap W)\ge e^{-k}.
\]
Fix $\delta=\beta/8192$ and $s\ge2/\delta$, and put
$k=\lceil\delta s\rceil$. For
$C_S=\{u:\|A_Su\|_Y\le1\}$ and $d_k(A)>0$, every required section
of $2d_k(A)C_S$ has volume at least $2^k$.
Consequently some $W$ has
\[
 \operatorname{codim}W=k\le\beta s/4096,\qquad
 \gamma_W(2\eta(\delta)d_k(A)C_S\cap W)\ge e^{-2\delta s}.
\]
For an unbounded inverse body, intersect with successively larger
Euclidean balls. The finitely many required section volumes eventually
exceed one. A convergent subsequence in the Grassmannian, represented
by convergent orthonormal frames, retains the measure bound by closedness
and reverse Fatou. If $\rank A_S<k$, take $W=\ker A_S$ instead; its
codimension is less than $k$ and its Gaussian mass is one.
This case has zero physical cost.

For $s<2/\delta$, singleton sections give
$\|Ae_i\|_Y\le2d_1(A)$, so
$\|A_SG_S\|_Y\le2d_1(A)\|G_S\|_1$.
Markov's inequality gives a half-mass body at radius $4s\,d_1(A)$.
Proposition~\ref{UB-prop:attempt} now gives, uniformly from every
source face, an attempt with
\begin{equation}\label{UB-eq:attempt-result}
 \|\Delta_{\rm physical}\|_Y\le B_\beta a_A(s),\qquad
 B_\beta\le Ce^{C/\beta},\qquad
 \Pr(\hbox{at least half the coordinates fixed})\ge31/32,
\end{equation}
and covariance $U\preceq(8/\beta)\diag U$.
Put $\nu_A(s)=\max_{1\le k\le s}d_k(A)$. The same conclusion
holds with $\nu_A(s)$ in place of $a_A(s)$.
\section{Partial laws and convex bodies}\label{UB-sec:partial-proof}
\subsection{Proof of Theorem A: necessity}

Fix a coordinate set \(S\) on which \(A_S\) is injective. Its inverse
body \[
C=\{z\in\mathbb R^S:A_Sz\in K\}
\] is a symmetric convex body. The definition of \(D_{\rm part}\) gives
the hypothesis of Lemma~\ref{UB-lem:volume} in \(C\) and
all of its coordinate sections. Hence \[
\operatorname{vol}_{|S|}(C)^{-1/|S|}
\le8D_{\rm part}(A,K).
\] Noninjective restrictions contribute zero to \eqref{UB-eq:volume}.
Taking the maximum gives $\mathcal V\le8D_{\rm part}$. The
converse from zero was proved in Section~\ref{UB-sec:converse}.
A zero start is admissible in $D_{\rm part}$, and choosing an
outcome of an admissible law gives $D_{\rm part}\le D_{\rm law}$.

\subsection{Sufficiency with prescribed means and a Gaussian}

If \(A=0\), the zero-displacement construction of
Lemma~\ref{UB-lem:rank} on the cube gives a full vertex
law with the required mean and Gaussian comparison. Thus all radii in
the assertion of Theorem A vanish. Suppose from now on that \(A\ne0\). A
nonzero singleton restriction then gives \(\mathcal V(A,K)>0\).

It is enough to work on the cube \([0,1]^S\); the affine transformation
to \([-1,1]^S\) only changes universal constants.

Run the singular-section posterior attempts of
Section~\ref{UB-sec:posterior}, restarting after a
failure, and stop as soon as at most \(|S|/2\) coordinates remain
active. Every successful attempt achieves this threshold. The number of
attempts is stochastically dominated by a geometric random variable of
success probability \(31/32\). Its terminal point \(Y\) therefore
belongs almost surely to the compact partial skeleton \[
R_S=\{y\in[0,1]^S:|\{i:0<y_i<1\}|\le|S|/2\}.
\] Every attempt has hard displacement at most \(B_1\mathcal V(A,K)\).
The terminal displacement consequently satisfies \begin{equation}
\mathbb E\|A_S(Y-x)\|_K
\le\frac{32}{31}B_1\mathcal V(A,K).                    \label{UB-part-9.5}
\end{equation} The concatenation is a bounded martingale. The
exponential potential in Lemma~\ref{UB-lem:tests}
applies to its partial endpoint as well: the nonnegative variance term
can be dropped when bounding the exponential moment. Thus the unselected
law retains \begin{equation}
\mathbb EY=x,\qquad
Y-x\preceq_{\rm cx}C G_S.              \label{UB-part-9.6}
\end{equation} By Markov's inequality, the hard bound at four times the
right side of \eqref{UB-part-9.5} holds on an event of probability at
least \(3/4\).

Theorem~\ref{UB-thm:repair}, with the compact terminal
set \(R_S\) and \(\alpha=3/4\), doubles the hard radius and preserves a
universal coefficient Gaussian. This proves Theorem A.
\subsection{Center-start partial colorings}
Let \(\mathscr A\) be a class of finite sequences of vectors in a fixed
normed space \((V,\|\cdot\|_K)\). Assume that it is closed under taking
subsequences and replacing each vector \(a_i\) by \(\lambda_i a_i\),
where \(0\le\lambda_i\le1\). For a sequence with coefficient map
\(A:\mathbb R^N\to V\), define its center-start half-coloring radius by
\[
D_0(A,K)=
\min_{\substack{u\in[-1,1]^N\\
                 |\{i:|u_i|=1\}|\ge N/2}}
\|Au\|_K.
\] Write \begin{equation}
\begin{aligned}
R_0(\mathscr A,K)&=\sup_{A\in\mathscr A}D_0(A,K),\\
R_{\rm part}(\mathscr A,K)&=\sup_{A\in\mathscr A}D_{\rm part}(A,K),\\
R_{\rm law}(\mathscr A,K)&=\sup_{A\in\mathscr A}D_{\rm law}(A,K),\\
\mathcal V(\mathscr A,K)&=\sup_{A\in\mathscr A}\mathcal V(A,K).
\end{aligned}                                                     \label{UB-contract-11.1}
\end{equation} The quantities \(D_{\rm part}\) and \(D_{\rm law}\) were
defined in the introduction. All suprema may be interpreted as extended
nonnegative real numbers.

\begin{theorem}\label{UB-thm:pair}

There are universal constants $C,C_{\rm G}$ such that
\begin{equation}
\begin{gathered}
R_0(\mathscr A,K)
\le R_{\rm part}(\mathscr A,K)
\le3R_0(\mathscr A,K),\\[2mm]
\frac18\mathcal V(\mathscr A,K)
\le R_{\rm part}(\mathscr A,K)
\le R_{\rm law}(\mathscr A,K)
\le C\mathcal V(\mathscr A,K).
\end{gathered}                                                     \label{UB-contract-11.2}
\end{equation}
Consequently, the center-start radius, the arbitrary-start radius, the radius for prescribed-mean Gaussian partial laws, and the hereditary section-volume parameter are equivalent within universal factors on every such input class.

\end{theorem}

\begin{proof}

Fix a sequence $a_1,\ldots,a_N$ in the class and a starting point $x\in[-1,1]^N$. Keep every coordinate already at an endpoint fixed. For an active coordinate put
\[
\delta_i=1-|x_i|>0,\qquad b_i=\delta_i a_i.
\]
The contracted active sequence belongs to $\mathscr A$. A center-start half-coloring of this sequence gives $u_i\in[-1,1]$ with at least half its coordinates saturated and
\begin{equation}
\left\|\sum_{i\ {\rm active}}\delta_i u_i a_i\right\|_K
\le R_0(\mathscr A,K).                                      \label{UB-contract-11.3}
\end{equation}
Both points
\begin{equation}
x^+=x+\operatorname{diag}(\delta)u,\qquad
x^-=x-\operatorname{diag}(\delta)u                         \label{UB-contract-11.4}
\end{equation}
lie in the original cube and keep the previously fixed coordinates unchanged. If $|u_i|=1$, at least one of $x_i^+,x_i^-$ is an endpoint: for $x_i\ne0$ one branch reaches the nearest endpoint, and for $x_i=0$ both do. Choose the branch that fixes more coordinates. At least one quarter of the active coordinates become fixed, while \eqref{UB-contract-11.3} bounds the physical displacement.

Repeat this operation on the surviving active coordinates. After three repetitions their number is at most
\[
\left(\frac34\right)^3N=\frac{27}{64}N<\frac N2.
\]
The triangle inequality gives total displacement at most $3R_0(\mathscr A,K)$. The same argument applies to every subsequence, proving the first line of \eqref{UB-contract-11.2}. Theorem A, followed by a supremum over the class, gives the second line. \end{proof}

The construction of a partial point uses at most three calls to a
center-start half-coloring oracle for contracted sequences. Choosing the
sign in \eqref{UB-contract-11.4} requires only counting the newly fixed
coordinates. The prescribed-mean law in \eqref{UB-contract-11.2} follows
from Theorem A; the three-call construction itself makes no sampling
claim.

\subsection{Pairs of convex bodies}

Let \(C,K\subset V\) be origin-symmetric convex bodies, and let
\(\mathscr A_C\) consist of all finite sequences with every
\(a_i\in C\). Define \begin{equation}
\operatorname{pvb}_{1/2}(C,K)
=\sup_{N\ge1,\ a_i\in C}
\min_{\substack{u\in[-1,1]^N\\
                 |\{i:|u_i|=1\}|\ge N/2}}
\left\|\sum_i u_i a_i\right\|_K.                         \label{UB-contract-11.5}
\end{equation} Here \(\operatorname{pvb}_{1/2}\) denotes the partial
vector-balancing quantity in \eqref{UB-contract-11.5}. Define
\begin{equation}
\mathcal V(C,K)
=\sup_{\substack{1\le r\le\dim V\\
                  a_1,\ldots,a_r\in C\ {\rm independent}}}
\operatorname{vol}_r
\left\{z\in\mathbb R^r:\sum_{i=1}^r z_i a_i\in K\right\}^{-1/r}.
                                                               \label{UB-contract-11.6}
\end{equation} Then \begin{equation}
\boxed{
\operatorname{pvb}_{1/2}(C,K)
\asymp\mathcal V(C,K)
\asymp R_{\rm part}(\mathscr A_C,K)
\asymp R_{\rm law}(\mathscr A_C,K).
}                                                              \label{UB-contract-11.7}
\end{equation} The constants are independent of the dimension and of the
bodies. In particular, every center-start partial-balancing theorem
valid for all sequences from \(C\) implies an arbitrary-start,
prescribed-mean partial law with a universal coefficient Gaussian at the
same dimensional scale.

Indeed, \(\mathscr A_C\) is closed under coordinatewise contractions
because \(0\in C\) and \(C\) is convex. Noninjective coordinate
restrictions have infinite inverse-body volume and contribute zero, so
the supremum of \eqref{UB-eq:volume} over this class is precisely
\eqref{UB-contract-11.6}. Theorem~\ref{UB-thm:pair} applies.
\subsection{Column contractions and convex combinations}

For a fixed \(A:\mathbb R^N\to V\), define \begin{equation}
\widehat D_0(A,K)
=\sup_{\lambda\in[0,1]^N}\ 
\max_{\varnothing\ne S\subseteq[N]}
D_0\bigl(A_S\operatorname{diag}(\lambda_S),K\bigr).
                                                               \label{UB-closure-11.8}
\end{equation} 
This asks for center-start partial colorings of every coordinate
restriction and every coordinatewise contraction of the original
columns. Then \begin{equation}
\boxed{
\operatorname{hd}_{1/2}(A,K)\asymp\widehat D_0(A,K)\asymp
\mathcal V(A,K)\asymp
D_{\rm part}(A,K)\asymp D_{\rm law}(A,K).
}                                                              \label{UB-closure-11.9}
\end{equation} To see that the volume parameter is unchanged by passing
to the contracted class, consider an injective restriction with all
\(\lambda_i>0\). A diagonal change of variables gives \begin{equation}
\operatorname{vol}_{|S|}
 \left\{z:A_S\operatorname{diag}(\lambda_S)z\in K\right\}^{-1/|S|}
=
\left(\prod_{i\in S}\lambda_i\right)^{1/|S|}
\operatorname{vol}_{|S|}(A_S^{-1}K)^{-1/|S|}.
                                                               \label{UB-closure-11.10}
\end{equation} The right side is at most its value at \(\lambda_i=1\).
Restrictions with a zero multiplier or dependent original columns
contribute zero. Hence the supremum of the hereditary volume over the
contracted class equals \(\mathcal V(A,K)\), and \eqref{UB-closure-11.9}
follows from Theorem A and Theorem~\ref{UB-thm:pair}.

In particular, the hereditary partial discrepancy of the original
list controls every coordinatewise contraction with a universal
constant. The three-call construction in Theorem~\ref{UB-thm:pair}
gives a separate explicit factor of three when partial colorings of
the contracted lists are available.

\subsection{Partial rounding under convex combinations of columns}

Let \(W:\mathbb R^M\to\mathbb R^N\) have every column in the unit
\(\ell_1\) ball: \[
\sum_{i=1}^N|W_{ij}|\le1\qquad(j\in[M]).
\] Then \begin{equation}
\boxed{
D_{\rm law}(AW,K)\le C\operatorname{hd}_{1/2}(A,K).
}                                                             \label{UB-closure-11.11}
\end{equation} The new law has a universal Gaussian reference in its own
coefficient space \(\mathbb R^M\). Thus the conclusion includes
stochastic averages of the original columns and signed convex
combinations, with arbitrary numbers of new columns.

To prove \eqref{UB-closure-11.11}, every column of \(AW\) belongs to
\(C_A=\operatorname{conv}\{\pm Ae_i:i\in[N]\}\). The fixed-cardinality
convex-hull theorem \cite[Theorem 35]{DNTT}, based on
Ball's section theorem, gives \[
\mathcal V(C_A,K)=\mathcal V(A,K).
\] It follows that \[
\mathcal V(AW,K)\le\mathcal V(A,K)\le(36+16\sqrt5)\operatorname{hd}_{1/2}(A,K).
\] Apply Theorem A to \(AW\). This proves \eqref{UB-closure-11.11}.

Combining the same identity with \eqref{UB-contract-11.7} and \eqref{UB-closure-11.9}
gives \begin{equation}
\operatorname{pvb}_{1/2}(C_A,K)
\asymp\operatorname{hd}_{1/2}(A,K)\asymp \widehat D_0(A,K)
\asymp D_{\rm part}(A,K).                              \label{UB-closure-11.12}
\end{equation} Thus, for partial rounding from arbitrary starts, passing
from the original columns to their whole symmetric convex hull changes
the optimal radius by at most a universal factor. The comparison
includes the prescribed means and the coefficient Gaussian through
\eqref{UB-closure-11.11}.

The same convex-hull theorem works at each fixed cardinality:
\begin{equation}\label{UB-eq:hull-profile}
 d_k(B)\le d_k(A)
 \quad\text{if every column of }B\text{ lies in }
             \operatorname{conv}\{\pm Ae_i\}.
\end{equation}
Set $d_k=0$ beyond the rank. Theorem B may therefore use the original
profile $d_k(A)$ for any number of columns from this absolute convex
hull. The coefficient Gaussian and entropy still refer to every new
coefficient. To prove \eqref{UB-eq:hull-profile}, apply
\cite[Theorem 35]{DNTT} before taking its supremum over cardinalities;
its maximizing $k$-tuple can be chosen among the original generators.

\subsection{Constructing a partial point}\label{UB-sec:partial-algorithm}
In the real computation model with a well-guaranteed membership oracle
for $K$, the partial-point algorithm of \cite[Lemma 8]{DNTT}, iterated
a universal number of times, gives a randomized polynomial-time partial
point with radius $C\mathcal V(A,K)$. Theorem A identifies this radius
within a universal factor of the optimal hereditary half-coloring
radius from zero. Thus if the algorithm, with the stated success
guarantee, produces discrepancy at least $D$ with probability larger
than its failure probability, some sublist forces discrepancy at least
$cD$ for every half-coloring from zero. This is the hereditary
optimality assertion of \cite[Section 1.2]{DNTT}.
The scale need not be given to the algorithm. With
$M_1=\max_i\|Ae_i\|_K$, singleton sections and the cross-polytope
contained in each inverse body give
\[
 M_1/2\le\mathcal V(A,K)\le NM_1/2.
\]
Try $2^kM_1$ over $O(\log N)$ choices and check the returned coordinate
and norm bounds. A successful smaller guess improves the conclusion;
at a guess at least $\mathcal V(A,K)$ the algorithm has its guaranteed
success probability. Repetition gives any prescribed failure
probability with the usual logarithmic overhead.
For dependent columns, first take a basic feasible point of
$Az=Ax$ in the cube. It fixes coordinates at zero physical cost until
the remaining columns are independent. If needed, apply the algorithm
to their bounded inverse body. The theorem about laws is an existence
statement; the point algorithm constructs the partial point for the
requested starting point.

\section{Complete martingale phases}\label{UB-sec:full-proof}
\begin{proof}[Proof of Theorem B]
Start with Lemma~\ref{UB-lem:rank}. It leaves at most $m_*$
active coordinates at zero physical cost. Run the attempts
\eqref{UB-eq:attempt-result}, restarting after a failure.
Coordinates fixed on a face remain fixed. Group all attempts whose
active count belongs to $(s_{j+1},s_j]$ into phase $j$.
Empty phases have zero increment.

Let $\Delta_j$ be the entire physical displacement in phase $j$.
The coefficient path remains in a fixed compact polytope, so optional
stopping gives
\[
 \mathbb E[\Delta_j\mid\mathcal F_j]=0.
\]
One successful attempt leaves the current interval. Thus the number
$N_j$ of attempts is dominated conditionally by a geometric random
variable of success probability $31/32$. For $1\le p\le2$,
\[
 \mathbb E[N_j^p\mid\mathcal F_j]
 \le(\mathbb EN_j^2)^{p/2}
 \le(1056/961)^{p/2}<2^p,\qquad
 \mathbb E\|\Delta_j\|_Y^p\le(2B_\beta\omega_j)^p.
\]
The martingale-type inequality therefore gives
\begin{equation}\label{UB-eq:moment}
 \left(\mathbb E\|T(V-z)\|_Y^p\right)^{1/p}
 \le2B_\beta M_p(Y)W_p(A;m_*)=:R.
\end{equation}
This holds from every $z\in F$: use the original dyadic intervals,
with empty initial phases when its face is smaller. Its local physical
rank is at most $q$, and every relevant section is among the sections
already bounded by $d_k(A)$.

The complete unselected path has covariance
$U\preceq(8/\beta)\diag U$, including the zero-displacement stage.
Lemma~\ref{UB-lem:tests} gives its Gaussian and matrix comparisons
with $c=\beta/8$. Markov's inequality selects a hard event of
probability at least $3/4$ at radius $4R$. Apply
Theorem~\ref{UB-thm:repair} once. It gives all conclusions of
Theorem B on that same law. If $q=0$, the zero-displacement process
already ends at a vertex; no selection is needed.
\end{proof}

\begin{corollary}[Hereditary Gaussian bodies]
\label{UB-cor:hereditary}
Let $F,H,J,\beta$ be as in Theorem B, let $m=|J|$, and let
$A:\mathbb R^J\to Y$. Suppose $\rho$ is nondecreasing and
\[
 \gamma_S\{g:\|A_Sg\|_Y\le\rho(|S|)\}\ge e^{-a|S|}
       \qquad(\varnothing\ne S\subset J).
\]
Put $C_0=(256/\beta)e^{1024a/\beta}$ and
$R_\rho=\sum_{j=0}^{\lfloor\log_2m\rfloor}
                 \rho(\lfloor2^{-j}m\rfloor)$.
There is one mean-$x$ vertex law with
\[
 \|A(X-x)\|_Y\le9C_0R_\rho,\qquad
 X-x\cx\frac{16C_{\rm sg}}{\sqrt\beta}G_H.
\]
It also has the entropy, matrix-function and quantum-information
conclusions of Theorem B. If $Y$ has martingale type $p$, its hard
radius can instead be taken as
\[
 16C_0M_p(Y)
 \left(\sum_j\rho(\lfloor2^{-j}m\rfloor)^p\right)^{1/p}.
\]
The Gaussian constant is independent of the mass exponent $a$.
Here $C_{\rm sg}$ is the universal constant of
\cite[Theorem 0.1]{SongTalagrand} for unit subgaussian parameter.
\end{corollary}
\begin{proof}
In Proposition~\ref{UB-prop:attempt}, use $W=\mathbb R^S$.
There is then no initial codimension deficit. The dilation identity
at a scale $r\le e^{1024a/\beta}$ leaves covariance deficit at
most $\beta|S|/1024$. The same stopping and covariance estimates
therefore give attempts of radius $C_0\rho(|S|)$ and success
probability $31/32$. Group complete attempts by fixed dyadic active
counts. Their expected number in a phase is at most $32/31$, so
\[
 \mathbb E\|A(V-z)\|_Y\le(32/31)C_0R_\rho.
\]
For every source $z\in F$, Markov selects mass $3/4$ at radius
$(128/31)C_0R_\rho$. The common unselected covariance ratio is
$8/\beta$. Its coefficient comparator is
$2\sqrt8\,C_{\rm sg}G_H/\sqrt\beta$.

For this fixed selection probability, the elementary repair constant
$2/\alpha$ retains the stated explicit Gaussian constant. Indeed,
if a centered reference $G$ is symmetric and a conditioned variable
$Z$ has mass at least $\alpha$, then for every convex $\psi$ with
$\psi(0)=0$ and $\psi\ge0$, an independent copy $Z'$ gives
\[
 \mathbb E\psi(Z-\mathbb EZ)
 \le\mathbb E\psi(Z-Z')
 \le\alpha^{-1}\mathbb E\psi(2G)
 \le\mathbb E\psi(2G/\alpha).
\]
Subtracting a supporting affine function extends this to all convex
tests. The compact mean repair uses the same limits for these tests
and the information comparisons. Its hard radius is doubled, and
$256/31<9$, while $(8/3)2\sqrt8<16$.
For the last bound, the conditional geometric $p$th moments are at
most $2^p$. Apply martingale type to the complete phases, then
Markov at mass $3/4$ and the same repair. The hard factor is at most
$4\,4^{1/p}\le16$.
\end{proof}

\begin{remark}[Relative covariance deficit]
On the fixed $s$-dimensional coefficient space of an attempt,
the posterior also has a monotone relative deficit. Write $R=I+B$
and $D_{\rm rel}=s-\tr(R\Sigma)$. Since $\Sigma\preceq R^{-1}$,
this is nonnegative. The posterior covariance has drift
$-\Sigma Q\Sigma$ and $dR=Q\,dt$, so
\[
 d\mathbb ED_{\rm rel}
 =-\mathbb E\tr\{Q(\Sigma-\Sigma R\Sigma)\}\,dt\le0.
\]
The sign follows from
$\Sigma-\Sigma R\Sigma
 =\Sigma^{1/2}(I-\Sigma^{1/2}R\Sigma^{1/2})\Sigma^{1/2}\succeq0$.
This calculation permits noncommuting observation covariances.
\end{remark}

\begin{figure}[ht]\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
\foreach \j/\w/\col in {0/5/Teal,1/3.6/Blue,2/2.4/Purple,3/1.4/Amber}{
 \draw[draw=\col,fill=\col!12,thick] (0,-\j*.8) rectangle (\w,.52-\j*.8);
 \node[anchor=west] at (.12,.26-\j*.8) {phase $\j$};
 \node[anchor=west] at (5.4,.26-\j*.8) {$\mathbb E(\Delta_{\j}\mid\mathcal F_{\j})=0$};
}
\node[draw=Ink,fill=Pale,align=center,inner sep=9pt] at (4,-3.65)
 {$\displaystyle
 \left\|\sum_j\Delta_j\right\|_{L^p(Y)}
 \le M_p(Y)\left(\sum_j\|\Delta_j\|_{L^p(Y)}^p\right)^{1/p}$};
\draw[->,thick] (2.4,-2.6)--(2.4,-3.15);
\node[align=center,anchor=north] at (4,-4.95)
 {Retries stay inside their phase. One terminal good event\\
 preserves the mean, Gaussian reference and information bounds together.};
\end{tikzpicture}
\caption{Complete phases are martingale differences even though each
phase may restart. Their geometric retry bound controls their moments.
The target's martingale type combines those moments before any
conditioning occurs.}
\label{UB-fig:phases}
\end{figure}

\begin{theorem}[Hard radius and information loss]\label{UB-thm:tradeoff}
Let $R$ be the unselected moment bound in \eqref{UB-eq:moment}.
For each $0<\alpha<1$ there is one mean-$x$ vertex law with
\[
 \|T(X-x)\|_Y\le\frac{2R}{(1-\alpha)^{1/p}},\qquad
 X-x\cx C\sqrt{\frac{\log(2/\alpha)}{\beta}}G_H,
\]
\[
 \HH(X)\ge\frac{\beta}{8}\sum_i h(x_i)-\log(1/\alpha),\qquad
 \frac{\beta}{8}\sum_iI(X_i:Q)\le I(X:Q)+\log(1/\alpha).
\]
With $K_\alpha=R(1-\alpha)^{-1/p}B_Y$, its support satisfies
\[
 T(X-x)\in K_\alpha+
 \left(K_\alpha\cap
       \frac{C\tau(\alpha)}{\sqrt\beta}\,T(B_2^H)\right).
\]
Every fixed joint Gaussian observation possessed by the unselected
source laws survives the same repair.
\end{theorem}
\begin{proof}
Equation \eqref{UB-eq:moment} and Markov's inequality give the good
event of mass $\alpha$. Apply Theorem~\ref{UB-thm:repair}. Its
subsequence and source mean $z^*$ serve all matrix sizes and tests.
\end{proof}
In particular, choosing $\alpha=e^{-t}$ gives information loss $t$,
hard radius $O(Rt^{-1/p})$ as $t\downarrow0$, and a bounded
coefficient Gaussian. At $\alpha=3/4$, the hard region contains at least
$\frac34\exp\{\frac{\beta}{8}\sum_i h(x_i)\}$ feasible vertices.
\section{Simultaneous rounding from column mass and section volume}
\label{UB-sec:mixed-proof}

\begin{proof}[Proof of Theorem C]
Work in the minimal cube face of a starting point $z$. Apply
Lemma~\ref{UB-lem:rank} on the original cube, with dimension fraction
one and physical map $(P,Q)$. It gives a bounded continuous martingale
preserving both maps, with covariance
$U\preceq8\diag U$, until at most $m_*$ coordinates remain active.
In particular, the original coefficient coordinates retain their
Gaussian comparison through this reduction.

At the start of each subsequent attempt, let $S$ be the active set,
$s=|S|$, and define its row masses by
\[
 \rho_i(S)=\sum_{j\in S}|P_{ij}|.
\]
Preserve exactly the rows with $\rho_i(S)>4a$ throughout this attempt.
If $a>0$, the inequality
$\sum_i\rho_i(S)\le as$ shows that fewer than $s/4$ rows are imposed.
For $a=0$ there are no nonzero rows. While $s_t>s/2$ coordinates
remain active, the current tangent therefore has dimension at least
\begin{equation}\label{UB-eq:mixed-tangent}
 s_t-s/4>s_t/2.
\end{equation}
Proposition~\ref{UB-prop:attempt}, including its additional linear
constraints, applies with $\beta=1/2$. Its coordinate-section input
applied to $Q_S$ gives an attempt with hard $Q$-displacement at most
$B_{1/2}a_Q(s)$, success probability at least $31/32$, and covariance
\begin{equation}\label{UB-eq:mixed-covariance}
 U\preceq16\diag U.
\end{equation}
Here $a_Q(s)$ uses $\delta=1/16384$ and
$s_0=32768$, as specified by $W_p^{(1/2)}$. After a failed attempt,
restart and recompute the row masses. Coordinates already on the
boundary stay fixed.

For a fixed row, the remaining mass is nonincreasing. Its error stays
zero until the first attempt at whose start its remaining mass is at
most $4a$. After this release, each remaining binary coefficient can
move by at most one. If a threshold is crossed during an attempt, the
row equation continues to hold until that attempt ends. Consequently
the complete unselected terminal point $V$ satisfies, on every path,
\begin{equation}\label{UB-eq:mixed-pathwise}
 \|P(V-z)\|_\infty\le4a.
\end{equation}

Group complete attempts into the dyadic active-count intervals in
$W_p^{(1/2)}(Q;m_*)$. Their complete $Q$-increments $\Delta_j$ are
martingale differences by optional stopping of the bounded
coefficient martingale. A successful attempt leaves its interval, so
the number $N_j$ of attempts in a phase is conditionally dominated by
a geometric random variable with success probability $31/32$.
For $1\le p\le2$,
\[
 \mathbb E[N_j^p\mid\mathcal F_j]
 \le(1056/961)^{p/2}<2^p.
\]
Each attempt in phase $j$ costs at most
$B_{1/2}\omega_j(Q)$. Martingale type gives
\begin{equation}\label{UB-eq:mixed-moment}
 \left(\mathbb E\|Q(V-z)\|_Y^p\right)^{1/p}
 \le2B_{1/2}M_p(Y)W_p^{(1/2)}(Q;m_*)=:R.
\end{equation}
The same estimate holds from every point in the initial face, using
the original thresholds and empty initial phases if necessary.

The covariance inequality \eqref{UB-eq:mixed-covariance} holds for
the complete path, including its rank reduction. Thus
Lemma~\ref{UB-lem:tests} supplies the coefficient Gaussian and all
matrix tests with exponent $c=1/16$. The event
$\|Q(V-z)\|_Y\le4R$ has probability at least $3/4$.
Apply Theorem~\ref{UB-thm:repair} once to the joint map $(P,Q)$ and
the symmetric convex good set
\[
 [-4a,4a]^m\times4R B_Y.
\]
Its centered support lies in twice this set. This gives the hard
bounds in \eqref{UB-eq:mixed-main}, and the same repair gives the
Gaussian, entropy and quantum comparisons. There is one source
$z^*$ in the initial face, common to every matrix test, such that
\begin{equation}\label{UB-eq:mixed-matrix}
 \mathbb E\tr e^{J+\frac1{16}\sum_i\log F_i(X_i)}
 \le\frac43\tr\exp\left(J+\frac1{16}\sum_i
 \log\bigl[(1-z_i^*)F_i(0)+z_i^*F_i(1)\bigr]\right)
\end{equation}
for every Hermitian $J$ and positive definite $F_i(0),F_i(1)$ of a
common size. Degenerate physical components are treated on their
nonzero range. If $r=0$, the zero-displacement rank process already
finishes at a vertex, so the physical error and additive selection
losses can be taken to be zero.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
 \draw[->,Ink] (0,0)--(11.5,0) node[right]{attempts};
 \draw[->,Ink] (0,0)--(0,3.3) node[above]{$\rho_i(S)$};
 \draw[dashed,Amber] (0,1.2)--(11,1.2);
 \node[anchor=east,Amber] at (-.1,1.2){$4a$};
 \draw[very thick,Teal] (.2,2.9)--(1.6,2.9)--(1.6,2.5)
 --(3.2,2.5)--(3.2,1.8)--(4.8,1.8)--(4.8,1.0);
 \draw[very thick,Blue] (4.8,1.0)--(6.4,1.0)--(6.4,.65)
 --(8,.65)--(8,.25)--(9.6,.25)--(9.6,0);
 \draw[dotted,Ink] (4.8,0)--(4.8,3.1);
 \node[anchor=north,align=center,text=Teal] at (2.3,-.3)
 {row equation preserved\\$P_i(V-z)=0$};
 \node[anchor=north,align=center,text=Blue] at (8,-.3)
 {after release: total further error $\le4a$\\
 on the unselected binary path};
 \node[anchor=south,align=center] at (4.8,3.15)
 {first attempt started with $\rho_i(S)\le4a$};
\end{tikzpicture}
\caption{For each row, the active mass decreases. Exact preservation
continues through the attempt in which the threshold is crossed.
Once the row is released, its entire remaining error is bounded by
that remaining mass. One terminal mean repair doubles the hard bound.}
\label{UB-fig:heavy-release}
\end{figure}

\subsection{A constructive point bound for a uniform residual profile}
The full package in Theorem C is an existence statement. A simultaneous
signing under a uniform volume bound also has a direct constructive
proof.

\begin{proposition}\label{UB-prop:mixed-point}
In the notation of Theorem C, suppose $r>0$ and
$d_k(Q,Y)\le b$ for every $k$. For every $y\in[-1,1]^N$, one can
find a signing $\varepsilon$ such that
\[
 \|P(\varepsilon-y)\|_\infty\le8a,\qquad
 \|Q(\varepsilon-y)\|_Y\le Cb(1+\log(2r)).
\]
In the real computation model with the norm oracle required by
\cite{ReisRothvoss}, the construction is randomized polynomial time.
At $r=0$ both errors vanish.
\end{proposition}
\begin{proof}
First float in $\ker(P,Q)$ until at most $r$ coordinates remain
active. At each following stage with $s$ active coordinates, impose
the equations for rows whose active mass exceeds $4a$. Their kernel
$H$ has dimension greater than $3s/4$.

Here is the constrained partial-coloring input in the needed form.
For $b>0$, the symmetric set
$D=\{z:\|Q_Sz\|_Y\le2b\}$ has every nonempty coordinate section of
volume at least $2^{|J|}$. The Gaussian volume theorem
\cite[Theorem 7]{ReisRothvoss} gives
$\gamma_s(D)\ge\exp(-cs)$. If $D$ is a cylinder, first intersect
it with a sufficiently large centered box so that every coordinate
section has volume at least one, and then increase the box.
The constrained partial-coloring theorem
\cite[Theorem 6]{ReisRothvoss}, with dimension fraction $3/4$ and
loss $1/4$, returns a displacement in $CD\cap H$ fixing at least
half the coordinates. Its $Q$-cost is at most $Cb$. When $b=0$,
the map $Q$ vanishes and ordinary floating in $H$ suffices.

There are at most $1+\lceil\log_2 r\rceil$ stages. A fixed row of
$P$ has zero error until release at remaining mass at most $4a$.
Each remaining sign coordinate subsequently changes by at most two,
so its final error is at most $8a$. The sum of the $Q$-costs gives
the stated residual bound. Kernel floating and the cited
partial-coloring algorithm give the algorithmic assertion.
\end{proof}

\subsection{A geometric decomposition bound}
For an invertible $T:\R^n\to\R^n$ and a normed target $Y$ on
$\R^n$, put
\[
 R_Y(T)=\sup_{\|z\|_\infty\le1}\|Tz\|_Y.
\]
For any auxiliary normed space $Z$ on $\R^n$, define
$W_p^{(1/2)}(E,B_Z;4n)$ using the body profile $d_k(E,B_Z)$
in \eqref{UB-eq:profile}, with the indicated starting count.
The identity operator has norm
$\|\mathrm{id}:Z\to Y\|=\sup_{\|z\|_Z\le1}\|z\|_Y$.

\begin{corollary}\label{UB-cor:decomposition}
Let $C,E\subset\R^n$ be symmetric convex bodies and suppose
$C\subset aTB_1^n+E$. Let $Z$ be any normed space on $\R^n$
with martingale type $p\in[1,2]$. Then
\begin{equation}\label{UB-eq:decomposition}
 \begin{aligned}
 \operatorname{vb}(C,B_Y)
 &\le C_0\bigl[aR_Y(T)\\
 &\qquad+\|\mathrm{id}:Z\to Y\|\,
 M_p(Z)W_p^{(1/2)}(E,B_Z;4n)\bigr].
 \end{aligned}
\end{equation}
For $Z=Y$, this specializes to
$C_0[aR_Y(T)+M_p(Y)W_p^{(1/2)}(E,B_Y;4n)]$.
For every finite tuple in $C$, this upper scale admits prescribed
means and all the common-law conclusions of Theorem C.
\end{corollary}
\begin{proof}
Decompose each input vector as $v_j=Tp_j+q_j$, with
$\|p_j\|_1\le a$ and $q_j\in E$. The joint map with columns
$(p_j,q_j)$ has rank at most $2n$. Thus Theorem C starts its
volume-controlled phases with at most $4n$ active coordinates.
Apply that theorem to the second map with target $Z$. Its profile
is bounded by the body profile $d_k(E,B_Z)$.
Changing a smaller initial dyadic cutoff to $4n$ costs at most a
universal factor: each interval of one dyadic partition meets at
most a bounded number of intervals in the other partition, and
the corresponding maxima are bounded by their sum in $\ell_p$.
Convert from binary to sign coordinates, and use
$\|Tz\|_Y\le R_Y(T)\|z\|_\infty$ and
$\|q\|_Y\le\|\mathrm{id}:Z\to Y\|\,\|q\|_Z$.
Both components are bounded on the same law, so their sum has
the stated hard support and retains every coefficient and
information comparison.
\end{proof}

Taking the infimum of \eqref{UB-eq:decomposition} over certified
inclusions $C\subset aTB_1^n+E$, invertible $T$, auxiliary norms
$Z$, and available martingale-type exponents gives a geometric
upper bound with no signing optimization. Theorem D shows that
this bound has the correct order throughout $D_{n,t}$ for every
Lebesgue target. Take $T=I$, $a=1$ and $E=tC_n$.
For $Y=\ell_q^n$ with $2\le q<\infty$, choose $Z=Y$ and the
better of the available type-2 and type-1 estimates; at $q=\infty$
use type~1. For $1\le q\le2$,
choose $Z=\ell_2^n$, so
\[
 \|\mathrm{id}:Z\to\ell_q^n\|=n^{1/q-1/2},\qquad
 W_2^{(1/2)}(tC_n,B_2^n;4n)\le Ct\sqrt{nL}.
\]
The residual term is then at most $Ct n^{1/q}\sqrt L$,
while $R_{\ell_q^n}(I)=n^{1/q}$. At $t=0$ one may pass to
arbitrarily small residual bodies.

\subsection{Targets with semidefinite lifts of bounded asymmetry}
The martingale-type constant in these bounds has a direct
semidefinite certificate. The companion paper \cite{LiftType}
proves the following implication. Let $K=-K\subset\R^d$ have
nonempty interior, and suppose a size-$s$ real symmetric or complex
Hermitian spectrahedron $\mathcal L$ projects onto $K$. At a
designated $z_0\in\operatorname{relint}\mathcal L$ projecting to
zero, assume
\[
 -(\mathcal L-z_0)\subseteq\kappa(\mathcal L-z_0),
 \qquad \kappa\ge1.
\]
Auxiliary dimension is unrestricted and lineality is permitted.
After restriction to the affine hull, removal of the common kernel,
and whitening at $z_0$, the companion theorem gives
\begin{equation}\label{UB-eq:lift-type}
 M_2(K)^2\le2560(\kappa+1)\log s.
\end{equation}

\begin{corollary}\label{UB-cor:lift-mixed}
Under these lift hypotheses, take $Y=(\R^d,\|\cdot\|_K)$ in
Theorem C. Its residual hard bound becomes
\[
 \|Q(X-x)\|_K
 \le C\sqrt{2560(\kappa+1)\log s}\,
 W_2^{(1/2)}(Q;m_*).
\]
The $8a$ bound for $P$, the coefficient Gaussian, and the information
and matrix comparisons all hold on this same law. In the
$Z=Y=(\R^d,\|\cdot\|_K)$ specialization of
Corollary~\ref{UB-cor:decomposition}, the factor $M_2(K)$ may
be replaced by the square root in \eqref{UB-eq:lift-type}.
\end{corollary}
\begin{proof}
Substitute \eqref{UB-eq:lift-type} into Theorem C and
Corollary~\ref{UB-cor:decomposition}.
\end{proof}

\section{Sharp profiles and consequences}
\subsection{Full rounding from the fat-shattering dimension}

For the dual class $F=A^*B_Y^\circ$ and the radii of
Theorem~\ref{UB-thm:dual-cubes}, define
\[
 D_a=\max_{2^a\le k<2^{a+1}}d_k(A),\qquad
 R_a=\max_{2^a\le k<2^{a+1}} k r_k,\qquad a\ge0,
\]
with both sequences zero beyond the list length.
The individual $d_k$ and $k r_k$ can differ substantially. For instance, with $A=\diag(1,\varepsilon)$, $0<\varepsilon<1$,
and $K=[-1,1]^2$, one has $d_2=\sqrt\varepsilon/2$ and
$r_2=\varepsilon$. The next result compares their contributions
across all scales.

\begin{theorem}[Section volumes and fat-shattering dimension]\label{UB-thm:fat-profile}
For $1\le p<\infty$, with universal comparison constants,
\begin{equation}\label{UB-eq:fat-profile}
 \|(D_a)\|_{\ell_p}\asymp\|(R_a)\|_{\ell_p}
 \asymp\left(p\int_0^\infty [t f(t)]^p\,\frac{dt}{t}\right)^{1/p}.
\end{equation}
The corresponding statement for $p=\infty$ uses $\sup_t t f(t)$.
Under the assumptions of Theorem~B, one vertex law has all the
conclusions there and satisfies
\begin{equation}\label{UB-eq:fat-rounding}
 \|T(X-x)\|_Y\le Ce^{C/\beta}M_p(Y)
 \left(\int_0^\infty[t f(t)]^p\,\frac{dt}{t}\right)^{1/p}
 \quad\text{at every outcome}.
\end{equation}
In particular, every norm admits the bound with $p=1$ and integral
$\int_0^\infty f(t)\,dt$.
\end{theorem}

\begin{proof}
Equation~\eqref{UB-eq:dual-to-volume} gives $R_a\le2eD_a$.
For the other direction fix $k\ge8$ with $d_k>0$, take $I$ attaining
$d_k$, and use \eqref{UB-eq:coordinate-volume-ratio} on
$B=A_I^{-1}B_Y$ with $m=\lfloor k/8\rfloor$.
For some $J\subseteq I$ of size $j\le m$ attaining the maximum there,
\[
 r_m\ge \frac1{k\Lambda_m(B)},\qquad
 \Lambda_m(B)\le
 \left(C_0^k d_j^j/d_k^k\right)^{1/(k-j)}.
\]
We set $d_0^0=1$. If $j>0$, weighted arithmetic-geometric mean gives
\[
 d_k\le C_0(k r_m)^{1-j/k}d_j^{j/k}
 \le C_1 m r_m+\frac jk d_j.
\]
Here one uses $k/m\le15$ and $C_0^{k/(k-j)}\le C_0^{8/7}$,
absorbing $C_0$ into the first factor before applying the inequality.
For $j=0$ the last term is zero. Thus for $a\ge3$,
\[
 D_a\le C_1 R_{a-3}+\sum_{b=0}^{a-3}2^{b+1-a}D_b.
\]
The weights of the shifts in the sum have total at most $1/2$.
For $k<8$, $A_I^{-1}B_Y$ contains $r_1^{-1}B_1^I$ whenever
$r_1>0$, so $D_a\le4R_0$ for $a<3$. The zero map is immediate.
Taking $\ell_p$ norms and absorbing half of the left side proves the
first comparison, including the supremum norm.

For the second, integrate the integer levels of $f$ to obtain
\[
 p\int_0^\infty[t f(t)]^p\,\frac{dt}{t}
 =\sum_{k\ge1}(k^p-(k-1)^p)r_k^p.
\]
By monotonicity of $r_k$, the sum over $2^a\le k<2^{a+1}$ is at
most $2^p R_a^p$. For $a\ge1$ the sum over
$2^{a-1}<k\le2^a$ is at least
$(1-2^{-p})(2^a r_{2^a})^p\ge(1-2^{-p})2^{-p} R_a^p$.
The first term is $R_0^p$. The supremum case follows directly.

Finally, on $s\ge s_0$ the indices $\lceil\delta s\rceil$ in
\eqref{UB-eq:profile} lie between $\delta s$ and $3\delta s/2$.
For each dyadic interval of these indices the possible $s$ lie in an
interval of ratio at most three, which meets a bounded number of the
intervals $s_{j+1}<s\le s_j$. At most $C(1+\log s_0)$ intervals
meet $s<s_0$. Thus $W_p(A;m_*)\le C(1+\log s_0)^{1/p}\|(D_a)\|_{\ell_p}$.
For $1\le p\le2$ Theorem~B and \eqref{UB-eq:fat-profile} give
\eqref{UB-eq:fat-rounding} after changing the universal constants.
\end{proof}

\subsection{Sharpness of the aggregation exponent}

For every \(1\le p\le2\), the \(\ell_p\) aggregation in the
full-rounding bound is sharp, even for the coefficient cube and target
\(\ell_p\).

Take \begin{equation}
 Y=\ell_p^n,\qquad a_i=i^{-1/p}e_i,\qquad
 P=[0,1]^n,\qquad x=\tfrac12\mathbf1.
 \label{UB-examples-2.1}
\end{equation} Every vertex, under every possible prescribed-mean law,
has physical error \begin{equation}
 \left\|\sum_i (X_i-\tfrac12)a_i\right\|_p
       =\frac12\left(\sum_{i=1}^n\frac1i\right)^{1/p}
       \asymp [1+\log n]^{1/p}.                          \label{UB-examples-2.2}
\end{equation} For a coordinate set \(S\) of size \(s\), diagonal change
of variables gives \begin{equation}
 \operatorname{vol}_s(A_S^{-1}B_p^n)^{-1/s}
   =\operatorname{vol}_s(B_p^s)^{-1/s}
        \left(\prod_{i\in S}i^{-1/p}\right)^{1/s}.
 \label{UB-examples-2.3}
\end{equation} Among sets of size \(s\), the maximum occurs at
\(S=[s]\). Since \[
 \operatorname{vol}_s(B_p^s)
   =\frac{[2\Gamma(1+1/p)]^s}{\Gamma(1+s/p)},
\] Stirling's bounds show that the maximum in \eqref{UB-examples-2.3} is
bounded above and below by universal positive constants, uniformly in
\(s\ge1\) and \(1\le p\le2\). Consequently \begin{equation}
 d_s(A)\asymp\nu_A(s)\asymp1\qquad(1\le s\le n),\qquad
 W_p(A;n)\asymp[1+\log n]^{1/p}.                          \label{UB-examples-2.4}
\end{equation}

For completeness \(M_p(\ell_p^n)\le2\) uniformly in this range. The
scalar Clarkson inequality, summed over coordinates, is \[
 \frac{\|u+v\|_p^p+\|u-v\|_p^p}{2}
       \le\|u\|_p^p+\|v\|_p^p.
\] If \(D\) is conditionally centered, let \(D'\) be an independent copy
under its conditional distribution. Jensen's inequality and symmetry of
\(D-D'\) give \[
 \mathbb E[\|u+D\|_p^p\mid\mathcal F]
 \le\|u\|_p^p+\mathbb E[\|D-D'\|_p^p\mid\mathcal F]
 \le\|u\|_p^p+2^p\mathbb E[\|D\|_p^p\mid\mathcal F].
\] Iteration proves the stated martingale type bound.

The example \eqref{UB-examples-2.1} therefore attains the scale in
Theorem~B. Since $d_s(A)\asymp1$ on $1\le s\le n$,
\eqref{UB-eq:fat-profile} shows that the same example attains
\eqref{UB-eq:fat-rounding}. For any fixed $r>p$ its $L_r(dt/t)$
norm of $t f(t)$ has order $(1+\log n)^{1/r}$, too small for
\eqref{UB-examples-2.2}. In particular a uniform replacement of \(W_p\) by \(W_r\),
for any \(r>p\), is impossible in the class of targets with bounded
martingale type-\(p\) constant. At \(p=2\) the square-sum improvement is
necessary even in Euclidean space.

\subsection{Orthogonal coefficients and the complete energy}
For $Ae_i=t_ie_i$ in $\ell_p^n$, $1\le p\le2$, arrange
$|t_1|\ge\cdots\ge|t_n|$, and put
$b_i=|t_i|^p$ and $g_k=(b_1\cdots b_k)^{1/k}$.
The volume formula gives, uniformly in $p$,
\[
 d_k(A)^p\asymp k g_k,\qquad
 W_p(A;n)^p\le C_\beta\sum_i|t_i|^p,
 \qquad C_\beta\le Ce^{C/\beta}.
\]
Here is the summation behind the second inequality.
The sequence $g_k$ decreases. In a large dyadic interval of
\eqref{UB-eq:profile}, the indices $k=\lceil\delta s\rceil$
lie in $[a,b]$ with $b\le4a$. Thus
\[
 \max_{a\le k\le b}kg_k\le4ag_a
       \le8\sum_{k=\lceil a/2\rceil}^{a}g_k.
\]
These last intervals have bounded overlap. The small intervals
contribute at most $C(1+\log s_0)b_1$. Arithmetic--geometric mean gives
\[
 g_k\le\frac{1}{k(k!)^{1/k}}\sum_{i=1}^k ib_i
      \le\frac e{k^2}\sum_{i=1}^k ib_i,
 \qquad \sum_{k\ge1}g_k\le2e\sum_i b_i.
\]
Vanishing coefficients follow by decreasing positive approximation.
At mean $\frac12\one$, every vertex has error
$\frac12(\sum_i|t_i|^p)^{1/p}$. The profile therefore retains the
full coefficient-energy order, including highly uneven coefficients.

\subsection{Summability and full-rounding characterization}

For a fixed coefficient map \(A:\mathbb R^N\to Y\), define \[
 R_{\mathrm{full}}(A)=
 \sup_{\varnothing\ne S\subset[N]}\ \sup_{x\in[-1,1]^S}
 \min_{\sigma\in\{-1,1\}^S}\|A_S(\sigma-x)\|_Y.
\] Let \(R_{\mathrm{full,law}}\) impose in addition the prescribed mean,
the fixed coefficient Gaussian, and the entropy conclusion of Theorem B.
The universal constants in the additional inequalities are fixed once
and for all.

Suppose \(r=\operatorname{rank}A>0\). Theorem A and Theorem B give
\begin{equation}
 c\nu_A(N)
 \le R_{\mathrm{full}}(A)
 \le R_{\mathrm{full,law}}(A)
 \le C M_p(Y)
      \left(\sum_{j=0}^{\lfloor\log_2\min(N,2r)\rfloor}
           \nu_A(\lfloor2^{-j}\min(N,2r)\rfloor)^p
      \right)^{1/p}.
 \label{UB-examples-3.1}
\end{equation} The affine change between the two coefficient cubes only
alters universal constants. Every restriction inherits the original
upper profile, so the same radius works in the hereditary supremum.

\begin{corollary}\label{UB-cor:summable}
Put $m_*=\min(N,2r)$. If the displayed scale sum is at most \(B\nu_A(N)\) and \(M_p(Y)\le M\), then
\begin{equation}
 R_{\mathrm{full}}(A)
       \asymp_{B,M} R_{\mathrm{full,law}}(A)
       \asymp_{B,M}\nu_A(N).
 \label{UB-examples-3.2}
\end{equation}
This is a constant-factor full-rounding characterization on a geometric class defined by the summability of its section volumes. A sufficient explicit condition is
\begin{equation}
 \nu_A(s)\le B_0(s/m_*)^\eta\nu_A(N)
       \qquad(1\le s\le m_*),\qquad \eta>0.
 \label{UB-examples-3.3}
\end{equation}
Then one may take \(B=B_0(1-2^{-\eta p})^{-1/p}\).
\end{corollary}

The summability condition is a condition on the represented body and its
coordinate sections. It does not assert that every normed input
satisfies it. Theorem B handles the remaining profiles with the stated
scale sum, whose power is attained by the diagonal example above.

\subsection{A full body-pair calculation in Euclidean space}

The multiscale accumulation can occur even after passing from a fixed
list of coefficients to every vector in its absolute convex hull. The
following calculation gives a family whose full vector-balancing
constant is determined, while distinguishing this constant from the
Gaussian cost of one enclosing ellipsoid.

Let \(n=2^L\), let \begin{equation}
 u_i=\mathbf1_{\{i,\ldots,n\}},\qquad
 U=(u_1,\ldots,u_n),\qquad
 C_n=\operatorname{absconv}\{u_1,\ldots,u_n\}.
 \label{UB-tail-6.1}
\end{equation} The target norm is Euclidean. Then \begin{equation}
 \boxed{\qquad
 \operatorname{vb}(C_n,B_2^n)
       \asymp\sqrt{n(1+\log n)}.
 \qquad}                                                \label{UB-tail-6.2}
\end{equation} The upper bound holds with prescribed means and the
common-law conclusions of Theorem B for every finite sequence in
\(C_n\).

For selected indices \(i_1<\cdots<i_k\), subtracting successive tail
columns gives orthogonal interval indicators. Hence \begin{equation}
 \det(U_S^{\mathsf T}U_S)
   =\left[\prod_{j<k}(i_{j+1}-i_j)\right](n-i_k+1)
   \le(n/k)^k.
 \label{UB-tail-6.3}
\end{equation} The Euclidean volume formula and
\(\operatorname{vol}(B_2^k)^{-1/k}\asymp\sqrt{k}\) therefore give
\begin{equation}
 d_k(U,B_2^n)\le C\sqrt n,\qquad
 \nu_U(n)\asymp\sqrt n.                                \label{UB-tail-6.4}
\end{equation} The lower bound in the second assertion follows from the
single vector \(u_1\). DNTT, Theorem 35, extends \eqref{UB-tail-6.4} to
every list in \(C_n\), regardless of its length. Its physical rank is at
most \(n\), so Theorem B proves the upper bound in \eqref{UB-tail-6.2}.

For the lower bound, use all nonconstant dyadic Haar vectors. If a
dyadic interval \(I\) has consecutive halves \(I_-\) and \(I_+\), set
\begin{equation}
 h_I=\tfrac14(\mathbf1_{I_-}-\mathbf1_{I_+}).
 \label{UB-tail-6.5}
\end{equation} Writing its endpoints as \(a<b<c\), with \(u_{n+1}=0\),
gives \begin{equation}
 h_I=\tfrac14(u_a-2u_b+u_c)\in C_n.
 \label{UB-tail-6.6}
\end{equation} The vectors \(h_I\) are pairwise orthogonal. At every one
of the \(L\) dyadic levels, the sum of their squared norms is \(n/16\).
Thus every choice of signs satisfies \begin{equation}
 \left\|\sum_I\varepsilon_I h_I\right\|_2^2
       =nL/16.
 \label{UB-tail-6.7}
\end{equation} Together with the single-vector lower bound, this proves
\eqref{UB-tail-6.2}.

\section{Exact tail-body constants and a continuous fixed-profile family}
\label{UB-sec:tail-family}
We prove Theorem D, including uniform dependence on the target
exponent. Its Euclidean specialization is
\eqref{UB-tail-6.2}; the additional information comes from the
complete coordinate distribution of every signed Haar sum and from
the simultaneous theorem for mixed coordinate and tail generators.

\subsection{The exact tail-body section profile}
Let $U=(u_1,\ldots,u_n)$ as in \eqref{UB-tail-6.1}.
For selected starts $i_1<\cdots<i_k$, put
$\ell_j=i_{j+1}-i_j$ for $j<k$ and $\ell_k=n-i_k+1$.
The determinant-one change $z_j=x_1+\cdots+x_j$ gives
\[
 \|U_Sx\|_q^q=\sum_{j=1}^k\ell_j|z_j|^q,
 \qquad 1\le q<\infty.
\]
Its inverse unit ball therefore has volume
$\vol_k(B_q^k)(\prod_j\ell_j)^{-1/q}$. At fixed $k$ the product is
maximized by using all $n$ positions and making the positive integer
lengths differ by at most one. Indeed, replacing two lengths
$a\ge b+2$ by $a-1,b+1$ increases the product.
Writing $a=\lfloor n/k\rfloor$ and $b=n-ka$, we obtain
\begin{equation}\label{UB-eq:tail-exact-volume}
 d_k(C_n,B_q^n)=d_k(U,\ell_q^n)
 =\vol_k(B_q^k)^{-1/k}
       [a^{k-b}(a+1)^b]^{1/(qk)}
 \quad(1\le q<\infty,\ 1\le k\le n).
\end{equation}
Equality between the body and generator profiles uses
\eqref{UB-eq:hull-profile}, namely \cite[Theorem 35]{DNTT} at each
cardinality. For $q=\infty$, the inverse body is a
determinant-one image of the cube, so
\begin{equation}\label{UB-eq:tail-infinity-volume}
 d_k(C_n,B_\infty^n)=1/2\qquad(1\le k\le n).
\end{equation}
All these profiles vanish for $k>n$.

The inclusion $k^{-1/q}[-1,1]^k\subset B_q^k$ and
arithmetic--geometric mean show, with $n^{1/\infty}=1$, that
\begin{equation}\label{UB-eq:tail-uniform-volume}
 d_k(C_n,B_q^n)\le\tfrac12 n^{1/q},\qquad
 \sup_k d_k(C_n,B_q^n)=\tfrac12 n^{1/q}.
\end{equation}
The last equality follows from the singleton $u_1$.

\subsection{Every Haar signing has the same coordinate distribution}
Use every nonconstant dyadic Haar vector $h_I$ from
\eqref{UB-tail-6.5}; there are $n-1$ of them, and
\eqref{UB-tail-6.6} places each in $C_n$.

\begin{lemma}\label{UB-lem:haar-distribution}
For every signing $(\varepsilon_I)$ and $j=0,\ldots,L$,
\begin{equation}\label{UB-eq:haar-binomial}
 \#\left\{t:\sum_I\varepsilon_Ih_I(t)=(L-2j)/4\right\}
 =\binom Lj.
\end{equation}
Consequently, simultaneously for every $1\le q\le\infty$,
\begin{equation}\label{UB-eq:haar-all-q}
 \left\|\sum_I\varepsilon_Ih_I\right\|_q
       =\tfrac14 n^{1/q}m_q(L).
\end{equation}
\end{lemma}
\begin{proof}
At a coordinate $t$, exactly one Haar interval contributes at each
of the $L$ levels. Along the root-to-leaf path, encode a left branch
by $+1$ and a right branch by $-1$. The contribution at its current
node $I$ is $\varepsilon_I$ times this branch sign, divided by four.
For any prescribed sequence $(\eta_1,\ldots,\eta_L)$ of contribution
signs, there is exactly one path giving that sequence: at a node $I$
choose branch sign $\varepsilon_I\eta_j$. Thus the $n=2^L$ leaf
coordinates are in bijection with all sign sequences. Their sums
have multiplicities $\binom Lj$, proving
\eqref{UB-eq:haar-binomial} and \eqref{UB-eq:haar-all-q}.
\end{proof}

The Haar construction and its path argument have earlier uses in
discrepancy; see \cite[Section 3]{Kunisky} and
\cite[Section 3]{LiNikolov}. Here the entire sign-independent
coordinate distribution supplies every Lebesgue norm at once.

We record elementary moment bounds with constants uniform in $q$:
\begin{equation}\label{UB-eq:rademacher-moments}
 m_q(L)\asymp
 \begin{cases}
  \sqrt L,&1\le q\le2,\\
  \min\{\sqrt{qL},L\},&2\le q<\infty,\\
  L,&q=\infty.
 \end{cases}
\end{equation}
For $1\le q\le2$, the upper bound follows from
$\mathbb ER_L^2=L$. Since
$\mathbb ER_L^4=3L^2-2L\le3L^2$, the Paley--Zygmund inequality
gives $\Pr(|R_L|\ge\sqrt{L/2})\ge1/12$, yielding the lower bound.
For $q\ge2$, the coefficientwise inequality
$\cosh t\le_{\rm coeff}\exp(t^2/2)$ gives
$\mathbb ER_L^{2s}\le (2s)!L^s/(2^ss!)\le(CLs)^s$.
Choose $s=\lceil q/2\rceil$ and also use $|R_L|\le L$ for the upper
bound. If $2\le q\le L$, take $s=\lfloor q/2\rfloor$. The terms
in which $s$ distinct signs occur exactly twice give
\[
 \mathbb ER_L^{2s}\ge \binom Ls\frac{(2s)!}{2^s}
       \ge(cLs)^s.
\]
Monotonicity of moments proves the lower bound. If $q\ge L$, the
all-positive event has probability $2^{-L}$ and gives
$m_q(L)\ge L2^{-L/q}\ge L/2$. The case $L=1$ is immediate.

\subsection{Matching upper bounds for the tail body}
For $2\le q<\infty$, the target $\ell_q^n$ has
\begin{equation}\label{UB-eq:lp-martingale-type}
 M_2(\ell_q^n)\le\sqrt{q-1}.
\end{equation}
One direct verification uses $f(x)=\|x\|_q^2$.
Differentiation and H\"older's inequality give
$D^2f(x)[h,h]\le2(q-1)\|h\|_q^2$: the remaining Hessian term
has coefficient $2(2-q)\le0$. Taylor's inequality and conditioning
therefore yield
\[
 \mathbb E[\|x+D\|_q^2\mid\mathcal F]
 \le\|x\|_q^2+(q-1)\mathbb E[\|D\|_q^2\mid\mathcal F]
\]
when $D$ is conditionally centered. Iteration proves
\eqref{UB-eq:lp-martingale-type}; approximation at zero gives the
same inequality there.

For any tuple from $C_n$, formula
\eqref{UB-eq:tail-uniform-volume} bounds every profile term by
$n^{1/q}/2$, and its physical rank is at most $n$.
Theorem B with $p=2$ and \eqref{UB-eq:lp-martingale-type} gives
hard error $Cn^{1/q}\sqrt{qL}$. With $p=1$ it gives
$Cn^{1/q}L$, including $q=\infty$.
For $1\le q\le2$, use the $\ell_2$ law and
$\|z\|_q\le n^{1/q-1/2}\|z\|_2$ to obtain
$Cn^{1/q}\sqrt L$. These upper bounds match
\eqref{UB-eq:haar-all-q} and \eqref{UB-eq:rademacher-moments}.
They retain the prescribed means and all common-law comparisons.
The target exponent is fixed before the law is chosen.

\subsection{Represented lists with the same absolute convex hull}
For a matrix $A=(a_1,\ldots,a_N)$ and a symmetric target body $K$,
write
\[
 \operatorname{disc}(A,K)=\min_{\varepsilon\in\{-1,1\}^N}
                    \|A\varepsilon\|_K,\qquad
 \operatorname{herdisc}(A,K)=\max_{S\subseteq[N]}
                    \operatorname{disc}(A_S,K).
\]
The empty tuple has discrepancy zero. Let $H$ be the matrix of the
$n-1$ Haar columns from Lemma~\ref{UB-lem:haar-distribution}, and set
\begin{equation}\label{UB-eq:equal-hull-matrices}
 A_0=[U,0_{n-1}],\qquad A_1=[U,H].
\end{equation}

\begin{corollary}[Equal hulls and different hereditary discrepancy]
\label{UB-cor:equal-hull}
% Programme register: REIS-VEC-09.
The matrices $A_0,A_1$ have the same size $n\times(2n-1)$, rank $n$,
and absolute convex hull $C_n$. For every symmetric target body $K$
and every $k$,
\begin{equation}\label{UB-eq:equal-hull-profiles}
 d_k(A_0,K)=d_k(A_1,K)=d_k(C_n,K).
\end{equation}
For every $1\le q\le\infty$,
\begin{equation}\label{UB-eq:equal-hull-herdisc}
 \begin{gathered}
 \operatorname{herdisc}(A_0,B_q^n)
 =\operatorname{herdisc}(U,B_q^n)=n^{1/q},\\
 n^{1/q}\max\{1,m_q(L)/4\}
 \le\operatorname{herdisc}(A_1,B_q^n)
 \le n^{1/q}(1+m_q(L)/4).
 \end{gathered}
\end{equation}
In particular, both cube profiles equal $1/2$ for $k\le n$ and
zero thereafter, whereas their hereditary discrepancies differ by
order $\log n$. Also
\begin{equation}\label{UB-eq:convexification-gap}
 \frac{\operatorname{vb}(C_n,B_q^n)}
      {\operatorname{herdisc}(U,B_q^n)}\asymp m_q(L).
\end{equation}
\end{corollary}
\begin{proof}
The identity \eqref{UB-tail-6.6} places every Haar column in $C_n$,
so the two hulls agree. DNTT's fixed-cardinality convex-hull theorem
\eqref{UB-eq:hull-profile} gives \eqref{UB-eq:equal-hull-profiles}:
the retained tails supply one inequality and hull containment the
other, for every $K$.

For any selected tails with starts $i_1<\cdots<i_k$, assign signs
$(-1)^{j-1}$. At each coordinate the nonzero tails form an initial
segment, whose signed sum is zero or one. Its $q$-norm is at most
$n^{1/q}$. The singleton $u_1$ attains that norm, and zero padding
has no effect. This proves the first line of
\eqref{UB-eq:equal-hull-herdisc}.

Every fixed signed subcollection of Haar columns has $q$-norm at
most $n^{1/q}m_q(L)/4$. To see this for all $q$ at once, complete
its signs by independent uniform signs on the omitted Haar columns.
The subcollection is the expectation of this completion, and every
complete sum has the exact norm in \eqref{UB-eq:haar-all-q}.
Convexity of the norm proves the assertion. For any selected columns
of $A_1$, alternate the tail signs and use this Haar bound.
The triangle inequality gives the upper estimate. The singleton
$u_1$ and the complete Haar subtuple give its two lower estimates.
Equation~\eqref{UB-eq:convexification-gap} now follows from the
tail-body part of Theorem D already proved above.
\end{proof}

For $q=\infty$, this realizes the logarithmic order of the general
convexification bound in \cite[Section 1.2, equation (2)]{DNTT},
which is followed there by the question of whether a polylogarithmic
separation exists. For $q=2$, it gives the factor $\sqrt{\log n}$
already implied by \eqref{UB-tail-6.2}.
The two represented lists have the same body-pair balancing
constant, since that constant depends only on $C_n$ and the target.
Their hereditary discrepancies differ because they retain different
lists of available columns. Thus \eqref{UB-eq:equal-hull-profiles}
is an obstruction to characterizing represented hereditary
discrepancy from hull data, while the family $D_{n,t}$ below gives
the corresponding obstruction for the scalar profiles of body pairs.

\begin{proposition}[Identical fat-shattering dimensions at every margin]
\label{UB-prop:exact-fat}
Suppose all columns of $A$ belong to $C_n$ and include every tail
$u_i$. For the cube target, the radii in \eqref{UB-eq:dual-radii} are
\[
 r_k=1/(2k-1)\quad(1\le k\le n),\qquad r_k=0\quad(k>n).
\]
In particular, the two lists in Corollary~\ref{UB-cor:equal-hull}
have the same fat-shattering dimension at every margin, in addition
to the same section volumes at every cardinality. Their hereditary
full discrepancies still differ by a factor of order $\log n$.
\end{proposition}
\begin{proof}
Write $V(y)=|y_1|+\sum_{i=2}^n|y_i-y_{i-1}|$. The body $C_n$ is
$\{y:V(y)\le1\}$, by taking first differences of the tails.
On any $k$ distinct tails, the successive values of $y=A_Sx$ are
the partial sums of the coefficients in order of their starting
points. Therefore
$\|x\|_1\le(2k-1)\|y\|_\infty$, with equality for alternating
partial sums $1,-1,1,\ldots$. This proves the lower bound.

Every $k$-dimensional subspace $E\subseteq\R^n$ contains a vector
$y$ of supremum norm one with $k$ alternating extrema of magnitude
one. To see this for $k\ge2$, for each integer $m\ge1$ apply the
Borsuk--Ulam theorem to the odd continuous map on the supremum unit
sphere of $E$ given by
\[
 z\longmapsto\left(\sum_{i=1}^n i^j z_i^{2m+1}\right)_{j=0}^{k-2}.
\]
The sphere is antipodally homeomorphic to the Euclidean sphere of
dimension $k-1$. Choose a zero $z^{(m)}$ and pass to a subsequence on
which these vectors converge to $y$ and their coordinatewise odd powers
converge to $w$. Then $\|w\|_\infty=1$. Each nonzero $w_i$ has sign
$y_i\in\{-1,1\}$. If the nonzero entries of $w$ changed sign at
most $k-2$ times, a polynomial of degree at most $k-2$ with a root
in each sign-change gap and a suitable overall sign would satisfy
$\sum_i w_i P(i)>0$. This contradicts the vanishing moments.
For $k=1$ a supremum unit vector suffices.

Take $E$ to be the image of any independent $k$-tuple $A_S$. For
the vector just obtained, write $y=A_Sx$. Each column has variation
at most one, so $\|x\|_1\ge V(y)\ge 2k-1$. Dependent tuples have
zero infimum in \eqref{UB-eq:dual-radii}, proving the upper bound.
\end{proof}

\subsection{Exact mixed-generator volumes}
Let $W_t=[I_n,tU]$. First take $t=1$, and choose $j$ tail columns
and $k-j$ coordinate columns, which we call spikes. If $j>0$,
change tail coefficients to their partial-sum baselines $z_a$ on
the consecutive tail blocks. At a selected spike position $i$ in
block $a$, the output is $z_a+x_i$; at every other position in that
block it is $z_a$. Before the first tail, a spike has output $x_i$.

If a tail block consists entirely of selected spike positions, the
columns are dependent: increase that baseline by one, decrease each
of its spike coefficients by one, and leave other variables unchanged.
The output is zero. For an independent tuple, therefore, every tail
block has at least one position without a selected spike. Conversely,
this condition makes the map injective, since those unspiked positions
determine all baselines, after which the spike outputs determine
their coefficients.

Change variables to the baselines and the adjusted spike coordinates
$z_a+x_i$ (or $x_i$ before the first tail). This triangular change has
determinant one. In infinity norm the inverse body is exactly the
cube in these $k$ variables, of volume $2^k$. Scaling $j$ tails by
$t>0$ multiplies its volume by $t^{-j}$. Hence each independent
selected tuple has reciprocal volume radius $t^{j/k}/2\le1/2$.
The coordinate columns attain $1/2$ at every $k\le n$.
The case $t=0$ is immediate. Equation~\eqref{UB-eq:hull-profile}
passes these equalities to $D_{n,t}$, proving the profile assertion
in \eqref{UB-eq:constant-profile-main}.

The same change of variables gives an exact finite-$q$ formula.
For integers $M\ge j\ge1$, define
\[
 \Pi(M,j)=\max\left\{\prod_{a=1}^j\ell_a:
       \ell_a\in\N,\ \ell_a\ge1,\ \sum_a\ell_a=M\right\},
 \qquad \Pi(M,0)=1.
\]
The maximizing lengths differ by at most one. Then
\begin{equation}\label{UB-eq:mixed-tail-volume}
 d_k(D_{n,t},B_q^n)
 =\vol_k(B_q^k)^{-1/k}
 \max_{0\le j\le k}
    t^{j/k}\Pi(n-k+j,j)^{1/(qk)}
 \quad(1\le q<\infty,\ 1\le k\le n),
\end{equation}
with $0^0=1$ when $t=0$.
Indeed, each adjusted spike is an independent coordinate of weight
one in the $q$th-power sum. Each baseline has weight equal to the
number of unspiked positions in its block. The positive baseline
weights have sum at most $n-(k-j)$. Their product is maximized by
using all positions and balancing the weights. Every such balanced
choice is realized by consecutive blocks with the $k-j$ spikes
placed within them. The case $j=0$ is the coordinate subtuple.
Taking the reciprocal volume radius, scaling the tails, and using
\eqref{UB-eq:hull-profile} proves the formula.

\subsection{Matching full-balancing bounds for the continuous family}
Every signing of the coordinate tuple has $q$-norm $n^{1/q}$.
The scaled Haar tuple has discrepancy
$tn^{1/q}m_q(L)/4$ by \eqref{UB-eq:haar-all-q}.
Taking the larger proves the lower estimate in
\eqref{UB-eq:tail-family-main} for $D_{n,t}$.

For the upper bound, decompose any tuple in $D_{n,t}$ as
\[
 v_j=p_j+tUq_j,\qquad \|p_j\|_1+\|q_j\|_1\le1.
\]
Set $P=(p_j)$ and $Q=U(q_j)$. The columns of $Q$ lie in $C_n$,
the column mass of $P$ is at most one, and their joint rank is at
most $2n$. Apply Theorem C. Its $P$-error in infinity norm is
universally bounded, so its $q$-norm is at most $Cn^{1/q}$.
For $q\ge2$, use \eqref{UB-eq:tail-uniform-volume} and take the
smaller of the martingale type-2 and type-1 bounds, as above.
This bounds the $Q$-error by
$Cn^{1/q}\min\{\sqrt{qL},L\}$, including the type-1 endpoint
$q=\infty$. For $1\le q\le2$, use the $\ell_2$ target for $Q$
and transfer its error by norm comparison. Multiplying the
$Q$-error by $t$ and adding the $P$-error gives
$Cn^{1/q}(1+tm_q(L))$. The same law retains all prescribed-mean,
Gaussian and information conclusions of Theorem C. This completes
the proof of Theorem D.

In the cube target, the full-balancing transition occurs when
$t$ has order $1/\log n$. Every scalar $d_k$ stays exactly fixed
while the optimal order grows from constant to logarithmic.
The decomposition theorem records which part has bounded column
mass and which part accumulates across scales. Those data are lost
when only the scalar profile of $D_{n,t}$ is retained.

\section{Boxes, coordinate permutations, and full balancing}
\label{UB-sec:boxes}

The full-balancing scale for a box is determined by its side lengths
in every symmetric sequence norm. Allowing the coordinate order to
vary between input vectors changes that scale. A broader exact class
consists of bodies with isotropic contact points on their outer
Euclidean sphere. Every lower construction below is independent of
the symmetric target norm.

\subsection{A coordinatewise rounding bound}

We use the arbitrary-start partial-coloring theorem of Lovett and
Meka \cite[Theorem 4]{LovettMeka}. If rows $r_i\in\R^m$ and
thresholds $c_i\ge0$ satisfy
\[
 \sum_i e^{-c_i^2/16}\le m/16,
\]
then from any point of $[-1,1]^m$ their algorithm finds a new point
$y$ whose displacement in row $i$ is at most $c_i\|r_i\|_2$ and
at least half of whose coordinates have modulus at least $1-\delta$.
The success probability is an absolute positive constant, and the
running time is polynomial in the dimensions and $\delta^{-1}$.
The event is verifiable, so repetitions from the same starting point
give an expected polynomial-time successful call. Compactness as
$\delta\downarrow0$ gives an exact partial coloring.

\begin{proposition}[A bound for every row]\label{UB-prop:row-priority}
Let $A\in\R^{n\times N}$ satisfy $|A_{ij}|\le a_i$ with
$a_1\ge\cdots\ge a_n\ge0$. For every $x\in[-1,1]^N$ there is
$\varepsilon\in\{-1,1\}^N$ such that
\begin{equation}\label{UB-eq:row-priority}
 |(A(\varepsilon-x))_i|\le C\sqrt i\,a_i
 \qquad(1\le i\le n),
\end{equation}
where $C$ is universal. The signing can be found in randomized
expected polynomial time for rational input. There is no restriction
on $N$ relative to $n$.
\end{proposition}
\begin{proof}
At a stage with $m$ active coefficients, use thresholds
\begin{equation}\label{UB-eq:row-thresholds}
 c_i(m)=
 \begin{cases}
  0,&i\le\lfloor m/32\rfloor,\\
  8\sqrt{\log(128i/m)},&i>\lfloor m/32\rfloor.
 \end{cases}
\end{equation}
Only rows that exist are counted. For $r=\lfloor m/32\rfloor$
and $m\ge32$, one has $r\ge m/64$, and hence
\[
 \sum_{i>r}e^{-c_i(m)^2/16}
 \le(m/128)^4\sum_{i>r}i^{-4}
 \le\frac{(m/128)^4}{3r^3}\le\frac m{3072}.
\]
For $m<32$, the same sum is at most
$2(m/128)^4\le m/4096$. The protected rows contribute at most
$m/32$, so the total is below $m/16$. The logarithms are positive:
on an unprotected row, $128i/m>4$.

Apply the partial-coloring theorem to the restrictions of the rows
to the active coefficient set. Freeze its boundary coordinates and
repeat. At least half of the remaining coordinates freeze at each
stage. Row $i$ has zero displacement while
$i\le\lfloor m/32\rfloor$; otherwise its displacement is at most
\[
 8a_i\sqrt{m\log(128i/m)}.
\]
Fix $i$. At its first unprotected stage $m<32i$, and the subsequent
active counts $m_j$ satisfy $m_j\le32i\,2^{-j}$. The function
$t\log(128/t)$ is increasing for $0<t\le32$. Its total displacement
is therefore at most
\[
 8\sqrt{32}\,a_i\sqrt i
   \sum_{j\ge0}2^{-j/2}\sqrt{\log4+j\log2}
 \le C a_i\sqrt i .
\]
The sum is absolute. This proves the exact existence assertion.

For a finite-precision implementation, use $\delta=1/(4N)$ at each
successful call and round its almost-boundary coordinates to the
endpoints. This changes row $i$ by at most $m\delta a_i$.
The active counts sum to at most $2N$, so these corrections add
at most $a_i/2$ over the whole algorithm. They are absorbed into
the universal constant. There are $O(\log(N+1))$ stages and a fixed
expected number of attempts per stage. The computation keeps all
initially integral coefficients fixed.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1.33cm,y=.57cm]
 \node[anchor=east,font=\bfseries] at (-.70,5.3) {row $i$};
 \node[font=\bfseries] at (2.5,6.1) {active coefficient count $m$};
 \foreach \j/\m in {0/512,1/256,2/128,3/64,4/32,5/16}
  \node at (\j,5.3) {$\m$};
 \foreach \r/\i in {0/16,1/8,2/4,3/2,4/1} {
  \pgfmathsetmacro{\yy}{4-\r}
  \node[anchor=east] at (-.5,\yy) {$\i$};
  \foreach \j in {0,...,5} {
   \ifnum\j>\r
    \pgfmathtruncatemacro{\kk}{\j-\r-1}
    \fill[Coral!12] (\j-.46,\yy-.39) rectangle
                           (\j+.46,\yy+.39);
    \node[Coral] at (\j,\yy) {$\eta_{\kk}$};
   \else
    \fill[Teal!12] (\j-.46,\yy-.39) rectangle
                          (\j+.46,\yy+.39);
    \node[Teal] at (\j,\yy) {$0$};
   \fi
  }
 }
 \node[anchor=west,Teal] at (-.4,-1.05)
  {Preserved while $i\le\lfloor m/32\rfloor$};
 \node[anchor=west,Coral] at (-.4,-2.2)
  {$\eta_j=2^{-j/2}\sqrt{\log4+j\log2}$,\qquad
   $\sum_j\eta_j<\infty$};
 \node[anchor=west] at (-.4,-4.0)
  {$\displaystyle
   \sum_{\text{stages}}|\Delta_i|
          \le 8\sqrt{32}\,a_i\sqrt i\sum_{j\ge0}\eta_j$};
\end{tikzpicture}
\caption{The zero thresholds preserve each row until its index is
larger than a fixed fraction of the active coefficient count.
After release, its normalized stage bounds follow the same summable
sequence, starting at a different stage for each row. The displayed
counts illustrate exact halvings; the proof permits faster decreases.}
\label{UB-fig:row-priority}
\end{figure}

The row is charged only after its index exceeds a fixed fraction of
the active coefficient count. This is why the sum is proportional to
$\sqrt i\,a_i$, independently of the original input length.

\subsection{One lower input for every symmetric sequence target}

\begin{lemma}\label{UB-lem:rectangular-block}
For every integer $h\ge1$ there are $1\le m\le h$ and an
$h\times m$ sign matrix $R$ such that every signing
$\varepsilon\in\{-1,1\}^m$ has at least $h/24$ coordinates of
$R\varepsilon$ of modulus at least $\sqrt h/32$.
\end{lemma}
\begin{proof}
For $h<256$, use one column of ones. For $h\ge256$, take
$m=\lfloor h/256\rfloor$ and choose the entries independently and
uniformly from $\{-1,1\}$. For fixed $\varepsilon$, the row sums
are independent copies of a sum $S_m$ of $m$ independent signs.
The identities $\E S_m^2=m$ and $\E S_m^4\le3m^2$ give, by
Paley--Zygmund,
\[
 \PP\{|S_m|\ge\sqrt{m/2}\}\ge1/12.
\]
A Chernoff bound shows that fewer than $h/24$ such rows occur with
probability at most $e^{-h/96}$. The union bound over the $2^m$
signings is smaller than one because
\[
 2^m e^{-h/96}
 \le\exp\{h(\log2/256-1/96)\}<1.
\]
Finally $m\ge h/512$, so $\sqrt{m/2}\ge\sqrt h/32$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{UB-thm:boxes}]
Proposition~\ref{UB-prop:row-priority} proves the upper bound
coordinatewise. Monotonicity of a $1$-symmetric norm therefore
gives every upper estimate under the same signing.

For the lower bound, put $J=\lfloor\log_2n\rfloor$ and use the
disjoint row blocks
\[
 I_0=\{1\},\quad h_0=1;\qquad
 I_j=\{2^{j-1}+1,\ldots,2^j\},\quad h_j=2^{j-1}
 \quad(1\le j\le J).
\]
On $I_0$ use the single column $[a_1]$. On $I_j$ use
$a_{2^j}R_j$ from Lemma~\ref{UB-lem:rectangular-block},
giving different blocks disjoint column sets. Set every other
entry to zero. There are at most $2^J\le n$ columns, each in $C_a$.

Define a nonnegative vector $d$ by
\[
 d_1=a_1,\qquad d_i=a_{2^j}\sqrt{h_j}\quad(i\in I_j),
\]
and set $d_i=0$ on the incomplete tail beyond $2^J$.
For any signing put $z=|A\varepsilon|$ coordinatewise.
Let $T$ average coordinate permutations separately within each
complete block, fixing coordinate $1$ and the incomplete tail.
At least $h_j/24$ entries of block $I_j$ are at least $d_i/32$,
so
\begin{equation}\label{UB-eq:boxes-block-lower}
 d\le768Tz
 \qquad\hbox{coordinatewise}.
\end{equation}
The singleton is exact and the tail has $d_i=0$. Since $T$ is
a convex combination of permutations, every $1$-symmetric norm
satisfies $\|d\|_Y\le768\|z\|_Y$.

Write $b_i=\sqrt i\,a_i$. Assign $i=1,2$, when present, to
predecessor $1$. For
$2^{j-1}<i\le2^j$, $j\ge2$, including the final incomplete block,
assign
\[
 \phi(i)=2^{j-2}
       +\left\lceil\frac{i-2^{j-1}}2\right\rceil
       \in I_{j-1}.
\]
Monotonicity gives $b_i\le2d_{\phi(i)}$, and every predecessor
is used at most twice. Separate its first and second uses into
two injective partial coordinate maps and extend each to a
permutation $P_1,P_2$ of $[n]$. Since $d\ge0$, the completed
permutations give
\[
 b\le2(P_1d+P_2d)
 \qquad\hbox{coordinatewise}.
\]
Thus, for every $1$-symmetric $Y$,
\[
 \|b\|_Y\le4\|d\|_Y\le3072\|A\varepsilon\|_Y .
\]
Neither the input nor this coordinate domination depends on
$Y$. One input therefore forces the lower estimate for every
signing and every symmetric sequence target.

Every subtuple obeys \eqref{UB-eq:row-priority} at the origin.
Apply Proposition~\ref{UB-prop:unbiased-radius} with the target
box of side lengths $\sqrt i\,a_i$. It gives one prescribed-mean
sign law with hard coordinate bounds $2C\sqrt i\,a_i$, and
hence all symmetric-norm bounds at once. For dyadic means, that
proof uses a number of hereditary signing calls equal to the
number of binary digits. Each can use
Proposition~\ref{UB-prop:row-priority}, giving expected polynomial
running time in that precision and the input size.
\end{proof}

For the cube target, the exact box scale is the weak-$\ell_2$
quantity $\sup_i\sqrt i\,a_i$. At finite $q$ it is the weighted
$\ell_q$ quantity in Theorem~\ref{UB-thm:boxes}, equivalently the
usual Lorentz sequence quantity $\ell_{r,q}$ with
$1/r=1/2+1/q$. For side lengths $a_i=i^{-\alpha}$, its exact
order is
\[
 \left(\sum_{i=1}^n i^{q(1/2-\alpha)}\right)^{1/q}.
\]
For fixed finite $q$, the critical exponent is
$\alpha=1/2+1/q$, where the scale is
$(\log(n+1))^{1/q}$. At $q=\infty$, the scale is
$\max\{1,n^{1/2-\alpha}\}$.

The dyadic construction above gives prescribed means and hard
support. Corollary~\ref{UB-cor:weighted-box-complete} supplies
one law with coefficient Gaussian comparison and complete
information at the same coordinate scale.

\subsection{Hilbert factorization and optimized auxiliary norms}

The standard Hilbert-factorization quantity for the identity from
$C$ to the cube has the ellipsoidal formulation
\[
 \gamma_2(C,B_\infty^n)=
 \inf_{\substack{Q\succ0\\ C\subset Q^{1/2}B_2^n}}
             \max_i\sqrt{Q_{ii}}.
\]
See \cite[Section 4]{DNTT} for the corresponding operator norm.

\begin{proposition}\label{UB-prop:box-factorization}
For $C_a=\prod_i[-a_i,a_i]$,
\begin{equation}\label{UB-eq:box-factorization}
 \gamma_2(C_a,B_\infty^n)=\|a\|_2.
\end{equation}
In particular, at $a_i=i^{-1/2}$ the optimal Hilbert-factorization
cost is of order $\sqrt{\log(n+1)}$, while full cube balancing is
of constant order.
\end{proposition}
\begin{proof}
The containment condition is equivalent to $Q\succeq xx^T$ for
every $x\in C_a$, so the feasible set of $Q$ is convex.
Unconditional symmetry permits averaging $DQD$ over all diagonal
sign matrices $D$. This leaves $\diag Q$ feasible with the same
diagonal entries. For diagonal $Q$, containing the vertex $a$
requires $\sum_i a_i^2/Q_{ii}\le1$. If
$t^2=\max_iQ_{ii}$, this implies $\|a\|_2\le t$.
Conversely $Q=\|a\|_2^2I$ is feasible. Restriction or a limit
handles zero side lengths.
\end{proof}

Thus even the optimal enclosing ellipsoid, followed by a constant
Koml\'os theorem, does not characterize full balancing within a
universal factor.

\begin{proposition}\label{UB-prop:auxiliary-profile-obstruction}
For the harmonic box $C_a$ with $a_i=i^{-1/2}$,
\[
 \inf_{\substack{Z\ {\rm on}\ \R^n\\1\le p\le2}}
 \|\mathrm{id}:Z\to\ell_\infty^n\|\,M_p(Z)
 W_p^{(1/2)}(C_a,B_Z;4n)
 \ge c\sqrt{\log(n+1)}.
\]
The infimum runs over available martingale-type exponents.
The same lower bound holds with $C_a$ replaced by $B_2^n$.
\end{proposition}
\begin{proof}
For every $1\le k\le n$ there is a $k\times k$ sign matrix $R$
with $|\det R|\ge\sqrt{k!}$, since
$\E(\det R)^2=k!$ for independent uniform sign entries.
The first $k$ rows of
$\diag(1,1/\sqrt2,\ldots,1/\sqrt k)R$, extended by zero rows,
give columns in $C_a$ with determinant of modulus at least one.
Their inverse cube section has volume at most $2^k$. Hence
$d_k(C_a,B_\infty^n)\ge1/2$. Coordinate columns give the same
bound for $B_2^n$.

Put $L=\|\mathrm{id}:Z\to\ell_\infty^n\|$. Since
$B_Z\subset L B_\infty^n$, monotonicity and homogeneity imply
\[
 Ld_k(C_a,B_Z)\ge1/2\qquad(1\le k\le n).
\]
There are $J=\lfloor\log_2(4n)\rfloor+1$ dyadic phases in the
indicated $W_p^{(1/2)}$ functional. Its index at a count $s\le4n$
is either $1$ or $\lceil s/16384\rceil$, so every index used is
at most $n$. Every phase weight therefore satisfies
$L\omega_j\ge1/2$. Since $M_p(Z)\ge1$ and $p\le2$,
\[
 LM_p(Z)W_p^{(1/2)}(C_a,B_Z;4n)
 \ge\tfrac12J^{1/p}\ge\tfrac12\sqrt J.
\]
The Euclidean-ball proof is identical.
\end{proof}

This proposition permits every auxiliary norm and concerns the
residual profile term. Theorem~\ref{UB-thm:full-decomposition-obstruction}
below proves the obstruction for the entire optimized
mass-plus-residual certificate.

\subsection{Bodies with isotropic outer contact points}

We first record the normalization of the standard hereditary
volume bound needed for a single lower input.

\begin{lemma}\label{UB-lem:periodic-volume}
For an invertible $n\times n$ matrix $A$ and symmetric convex
body $K\subset\R^n$,
\[
 \operatorname{herdisc}(A,K)
 \ge\left(\frac{|\det A|}{\vol_nK}\right)^{1/n}.
\]
\end{lemma}
\begin{proof}
Write $H=\operatorname{herdisc}(A,K)$.
The binary dyadic argument in
Proposition~\ref{UB-prop:unbiased-radius} shows that every
$z\in[0,1]^n$ has a binary rounding $y$ with
$A(y-z)\in HK$. Translating by the integer lattice yields
$\R^n=\mathbb Z^n+A^{-1}(HK)$. Integrating the sum of indicators
of these translates over $[0,1]^n$ gives
\[
 1\le\vol_n(A^{-1}(HK))
   =H^n\vol_nK/|\det A|.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{UB-thm:permuted-boxes}]
A $1$-symmetric norm satisfies
\begin{equation}\label{UB-eq:symmetric-norm-sandwich}
 \frac{\varphi_Y(n)}n\|z\|_1
 \le\|z\|_Y
 \le\varphi_Y(n)\|z\|_\infty.
\end{equation}
For the first inequality, average all coordinate permutations of
$|z|$. Their average is $(\|z\|_1/n)\one$, and convexity and the
norm symmetries bound its norm by $\|z\|_Y$. The second inequality
is coordinatewise monotonicity.

Since $C\subset RB_2^n$, the cube specialization of the common
hard law in \cite[Theorem B and the section on simultaneous hard and Gaussian bounds]{BinaryRounding}
gives a prescribed-mean sign law with
$\|A(X-x)\|_\infty\le C_0R$, a universal coefficient Gaussian,
and its entropy, matrix and quantum inequalities. Its binary
hard radius is $4144R$; conversion to sign coordinates doubles
it. The second inequality in
\eqref{UB-eq:symmetric-norm-sandwich} proves every upper bound
under that same law.

For the lower bound choose independent $V_1,\ldots,V_n$ from
$\mu$ as columns of $A$. The isotropic second moment gives
\[
 \E(\det A)^2=n!(R^2/n)^n.
\]
Indeed, distinct permutation terms in the determinant expansion
vanish by the diagonal second moment in at least one column,
and $n!$ terms survive. Some realization is invertible and has
\[
 |\det A|^{1/n}\ge(n!)^{1/(2n)}R/\sqrt n.
\]
Since $\vol_nB_1^n=2^n/n!$,
Lemma~\ref{UB-lem:periodic-volume} and $n!\ge(n/e)^n$ give
\[
 \operatorname{herdisc}(A,B_1^n)
 \ge\frac{(n!)^{3/(2n)}}{2\sqrt n}R
 \ge\frac{n}{2e^{3/2}}R.
\]
Choose a subtuple attaining this hereditary lower bound.
For every signing of that same subtuple,
\eqref{UB-eq:symmetric-norm-sandwich} implies
\[
 \left\|\sum_{j\in S}\varepsilon_jV_j\right\|_Y
 \ge\frac{\varphi_Y(n)}n
       \left\|\sum_{j\in S}\varepsilon_jV_j\right\|_1
 \ge\frac{R\varphi_Y(n)}{2e^{3/2}} .
\]
The subtuple was chosen using only its $\ell_1$ lower bound;
it is independent of $Y$ and has at most $n$ columns.
\end{proof}

\begin{corollary}[Every pair of symmetric sequence norms]
\label{UB-cor:symmetric-sequence-pairs}
If $C$ is invariant under coordinate signs and permutations,
then, uniformly over all $1$-symmetric target norms $Y$,
\[
 \operatorname{vb}(C,B_Y)\asymp
     \left(\max_{v\in C}\|v\|_2\right)\|\one\|_Y.
\]
The upper law and lower input may be chosen independently of $Y$.
In particular, $C_a^{\rm sym}$ has exact scale
$\|a\|_2\varphi_Y(n)$, and $C=B_p^n$ has exact scale
$n^{\max\{1/2-1/p,0\}}\varphi_Y(n)$.
\end{corollary}
\begin{proof}
Choose $v\in C$ of maximum Euclidean norm $R$. The uniform
measure on its signed coordinate-permutation orbit is supported
in $C\cap RS^{n-1}$ and has second moment $(R^2/n)I$.
Apply Theorem~\ref{UB-thm:permuted-boxes}. The displayed special
cases follow by computing the maximum Euclidean norm.
\end{proof}

\begin{corollary}[L\"owner position]\label{UB-cor:loewner-position}
Theorem~\ref{UB-thm:permuted-boxes} applies whenever the
minimum-volume ellipsoid containing $C$ is $RB_2^n$.
\end{corollary}
\begin{proof}
Normalize $R=1$ and put $S=C\cap S^{n-1}$.
We give the standard contact-point argument.
If $I/n$ were outside $\conv\{vv^T:v\in S\}$, separation would
give a symmetric $H$ with
\[
 \tr H/n>\sup_{v\in S}v^THv.
\]
Subtracting an intermediate scalar multiple of $I$, one obtains
$\tr H>0$ and $v^THv<0$ uniformly on the compact set $S$.
For sufficiently small $\epsilon>0$,
\[
 x^T(I+\epsilon H)x\le1\qquad(x\in C):
\]
near $S$ the derivative is uniformly inward, and outside a fixed
neighborhood of $S$ the original norm inequality has uniform
slack. The matrix $I+\epsilon H$ is positive definite and has
determinant greater than one, since the derivative of its
logarithmic determinant at zero is $\tr H>0$. Its ellipsoid
therefore contains $C$ and has smaller volume than $B_2^n$,
a contradiction. Thus $I/n$ is a convex combination of the
contact matrices $vv^T$. The corresponding contact measure
satisfies the hypothesis of Theorem~\ref{UB-thm:permuted-boxes}.
\end{proof}

The same hypothesis holds whenever the orthogonal symmetry group
of $C$ acts irreducibly. Average the orbit of a point of Euclidean
norm $R$. Its symmetric second-moment operator commutes with the
group, so each of its eigenspaces is invariant. Irreducibility
makes that operator scalar, and its trace is $R^2$.

\begin{corollary}\label{UB-cor:harmonic-permutations}
Let $a_i=i^{-1/2}$. Uniformly over all $1$-symmetric target norms,
\[
 \operatorname{vb}(\pi C_a,B_Y)\asymp\varphi_Y(n)
 \quad(\pi\in\mathfrak S_n),\qquad
 \operatorname{vb}(C_a^{\rm sym},B_Y)
       \asymp\sqrt{\log(n+1)}\,\varphi_Y(n).
\]
The same lower input for the second statement works for every $Y$
and uses only vectors from the constituent permuted boxes.
For $Y=\ell_q^n$, both formulas have the common factor $n^{1/q}$.
\end{corollary}

The union of the harmonic boxes is the usual weak-$\ell_2$ unit
set $\{x:x_i^*\le i^{-1/2}\}$, where $(x_i^*)$ is the decreasing
sequence of absolute coordinates. Its convex hull is comparable
to the standard normed weak-$\ell_2$ ball. Indeed, convexity of
the sums of the $k$ largest absolute coordinates gives
\[
 \sum_{i=1}^k x_i^*\le\sum_{i=1}^k i^{-1/2}\le2\sqrt k
 \quad(x\in C_a^{\rm sym}),
\]
so $x_k^*\le2/\sqrt k$. Thus the corollary also determines full
balancing for that standard convex weak-$\ell_2$ ball against
every symmetric sequence norm.

The estimates distinguish a fixed coordinate order from a source
whose coordinate order may change between columns. A single
enclosing ellipsoid has the same optimal $\gamma_2$ cost for
both harmonic bodies, while their full-balancing constants differ
by order $\sqrt{\log n}$.

\subsection{The full mass-plus-residual converse fails}
\label{UB-sec:full-decomposition-obstruction}

The obstruction persists after optimizing the entire Minkowski
decomposition in Corollary~\ref{UB-cor:decomposition}. In fact, it
has a uniform form for every unconditional source body. Write
\[
 \mathcal W_2(E)=W_2^{(1/2)}(E,B_\infty^n;4n),
\]
with exactly the section profile and phase maxima in
\eqref{UB-eq:profile}.

\begin{theorem}[A necessary cost for decomposing weighted boxes]
\label{UB-thm:full-decomposition-obstruction}
There is a universal constant $C$ with the following property.
Let $a_1\ge\cdots\ge a_n\ge0$, let $E\subset\R^n$ be a
symmetric convex body, and let $T:\R^N\to\R^n$ be linear.
If
\[
 C_a=\prod_{i=1}^n[-a_i,a_i]\subset TB_1^N+E,
 \qquad b=\|T:\ell_\infty^N\to\ell_\infty^n\|,
\]
then
\begin{equation}\label{UB-eq:box-decomposition-necessary}
 \|a\|_2\le C\bigl[b+\mathcal W_2(E)\bigr].
\end{equation}
The constant is independent of both $n$ and $N$.
Consequently every auxiliary norm $Z$ and every martingale-type
exponent $1\le p\le2$ satisfy
\begin{equation}\label{UB-eq:box-full-certificate-lower}
 \begin{aligned}
 \|a\|_2\le C\bigl[ b
 &+\|\mathrm{id}:Z\to\ell_\infty^n\|\,M_p(Z)\\
 &\hspace{20mm}\cdot W_p^{(1/2)}(E,B_Z;4n)\bigr].
 \end{aligned}
\end{equation}
\end{theorem}

\begin{corollary}[Unconditional sources]
\label{UB-cor:unconditional-decomposition}
If $C\subset\R^n$ is invariant under coordinate sign changes,
then every inclusion $C\subset TB_1^N+E$ satisfies
\begin{equation}\label{UB-eq:unconditional-decomposition}
 b+\mathcal W_2(E)\ge cR_2(C)
       =c\gamma_2(C,B_\infty^n).
\end{equation}
In particular, for every unconditional $E$,
\[
 \gamma_2(E,B_\infty^n)
 \le C\inf_{\substack{Z\ {\rm on}\ \R^n\\1\le p\le2}}
 \|\mathrm{id}:Z\to\ell_\infty^n\|\,M_p(Z)
 W_p^{(1/2)}(E,B_Z;4n).
\]
\end{corollary}
\begin{proof}
For each $x\in C$, unconditional symmetry and convexity give
$\prod_i[-|x_i|,|x_i|]\subset C$. Apply
Theorem~\ref{UB-thm:full-decomposition-obstruction} to that box,
permuting coordinates if necessary, and maximize $\|x\|_2$.
Coordinate permutations preserve the cube profile and $b$.

For the identity with $\gamma_2$, average a feasible enclosing
covariance $Q$ over coordinate sign changes. This leaves
$\diag Q$ feasible with the same diagonal entries. If
$t^2=\max_iQ_{ii}$, every $x\in C$ then satisfies
\[
 \|x\|_2^2/t^2\le\sum_i x_i^2/Q_{ii}\le1.
\]
Conversely $R_2(C)^2I$ encloses $C$. Taking $T=0$ gives the
last assertion, by \eqref{UB-eq:box-full-certificate-lower}.
\end{proof}

\begin{corollary}[Failure of the optimized full converse]
\label{UB-cor:harmonic-decomposition}
Let $a_i=i^{-1/2}$. Then $\operatorname{vb}(C_a,B_\infty^n)
\asymp1$, whereas
\begin{equation}\label{UB-eq:harmonic-full-certificate}
 \begin{aligned}
 \inf_{C_a\subset TB_1^n+E}\biggl[
 \|T\|_{\infty\to\infty}
 &+\inf_{\substack{Z\ {\rm on}\ \R^n\\1\le p\le2}}
 \|\mathrm{id}:Z\to\ell_\infty^n\|\,M_p(Z)\\
 &\hspace{17mm}\cdot W_p^{(1/2)}(E,B_Z;4n)\biggr]
 \ge c\sqrt{\log(n+1)}.
 \end{aligned}
\end{equation}
Thus the full certificate of
Corollary~\ref{UB-cor:decomposition}, optimized over the
decomposition, auxiliary norm and exponent, has no universal
reverse inequality.
\end{corollary}
\begin{proof}
Theorem~\ref{UB-thm:boxes} gives the constant balancing scale.
Theorem~\ref{UB-thm:full-decomposition-obstruction} bounds
every displayed certificate from below by
$c\|a\|_2=c(\sum_{i=1}^n1/i)^{1/2}$. Absorbing the
nonnegative scalar in the original mass term into $T$ gives
exactly the infimum in \eqref{UB-eq:harmonic-full-certificate}.
\end{proof}

We prove the theorem using three geometric estimates. Put
$\kappa_j=\vol_j(B_2^j)$ and
$\operatorname{vrad}(V)=(\vol_j(V)/\kappa_j)^{1/j}$ for a
$j$-dimensional convex body. For a coordinate set $I$, let
$P_I$ be the coordinate projection, and use $P_F$ for an
orthogonal projection within $\R^I$.

\begin{lemma}[Projection volume and the section profile]
\label{UB-lem:projection-profile}
Let $|I|=k$ and let $F\subset\R^I$ have dimension $j$.
Then
\begin{equation}\label{UB-eq:projection-profile}
 \operatorname{vrad}(P_FP_IE)
 \le C_1\sqrt{k/j}\,d_j(E,B_\infty^n).
\end{equation}
\end{lemma}
\begin{proof}
Put $V=P_FP_IE$. A lower-dimensional $V$ has zero volume, so
assume that $V$ has dimension $j$. Let $X$ be uniform on $V$
and put $\Sigma=\E XX^T$ in orthonormal coordinates on $F$.
Symmetry gives $\E X=0$. Since
$\E X^T\Sigma^{-1}X=j$, Markov's inequality yields
\[
 \frac{\vol_jV}{2}
 \le\kappa_j(2j)^{j/2}\det(\Sigma)^{1/2}.
\]
For independent copies $X_1,\ldots,X_j$, expansion of the two
determinants gives
$\E\det[X_1\ \cdots\ X_j]^2=j!\det\Sigma$. Thus there are
$v_1,\ldots,v_j\in V$ such that
\begin{equation}\label{UB-eq:projection-determinant}
 |\det[v_1\ \cdots\ v_j]|^{1/j}
 \ge(j!)^{1/(2j)}\det(\Sigma)^{1/(2j)}
 \ge c_1\operatorname{vrad}(V).
\end{equation}
The last inequality uses $\kappa_j^{1/j}\asymp j^{-1/2}$
and $(j!)^{1/(2j)}\asymp\sqrt j$.

Choose $x_i\in E$ with $P_FP_Ix_i=v_i$. If
$\|\sum_i t_ix_i\|_\infty\le1$, then
$\|\sum_i t_iv_i\|_2\le\sqrt k$. The inverse cube section
for these columns therefore has volume at most
\[
 \frac{\kappa_j k^{j/2}}{|\det[v_1\ \cdots\ v_j]|}.
\]
Taking its reciprocal volume radius and using
\eqref{UB-eq:projection-determinant} gives
$d_j(E,B_\infty^n)\ge c\sqrt{j/k}\operatorname{vrad}(V)$.
\end{proof}

\begin{lemma}[A parallel-body volume lower bound]
\label{UB-lem:parallel-profile}
Fix $\rho>0$. There are positive constants $\epsilon_0,c_2$,
depending only on $\rho$, with the following property. Suppose
$|I|=k$, $W\subset\R^I$ has dimension $r\ge3k/4$, and
$K=P_WP_IE$. If $v>0$ and
\[
 \operatorname{vrad}(K+\epsilon_0vB_2^W)\ge\rho v,
\]
then some $1\le j\le r$ satisfies
\begin{equation}\label{UB-eq:parallel-profile}
 d_j(E,B_\infty^n)^2\ge c_2v^2k/j.
\end{equation}
\end{lemma}
\begin{proof}
Scale by $v$, so that $v=1$. The Steiner formula and Kubota's
projection formula, with normalized Haar measure on the
Grassmannian $G(W,j)$, give
\begin{equation}\label{UB-eq:parallel-steiner}
 \frac{\vol_r(K+\epsilon B_2^W)}{\kappa_r}
 =\sum_{j=0}^r\binom rj\epsilon^{r-j}
   \int_{G(W,j)}\operatorname{vrad}(P_FK)^j\,dF.
\end{equation}
The term at $j=0$ is $\epsilon^r$. These normalizations are
recorded in \cite[(1.2), Fact 2.1 and Remark 2.2]{LotzEtAlIV}.

Suppose $d_j(E,B_\infty^n)<\eta\sqrt{k/j}$ for all
$1\le j\le r$. Lemma~\ref{UB-lem:projection-profile} bounds
the $j$th projected volume radius by $C_1\eta k/j$.
Since $k/r\le4/3$ and $(r/j)^j\le e^{r/e}$,
\[
 \begin{aligned}
 \frac{\vol_r(K+\epsilon B_2^W)}{\kappa_r}
 &\le\sum_{j=0}^r\binom rj\epsilon^{r-j}
                     (C_1\eta k/j)^j\\
 &\le e^{r/e}\bigl(\epsilon+\tfrac43C_1\eta\bigr)^r.
 \end{aligned}
\]
Here the $j=0$ factor is interpreted as one. Choose fixed
$\epsilon_0,\eta>0$ so that
$e^{1/e}(\epsilon_0+\tfrac43C_1\eta)<\rho$.
This contradicts the assumed volume radius. Hence one index
satisfies \eqref{UB-eq:parallel-profile}, with $c_2=\eta^2$.
\end{proof}

\begin{lemma}[A projection of the mass term]
\label{UB-lem:mass-projection}
Let $S$ be a real $k\times N$ matrix, $k\ge4$, whose absolute
row sums are at most $b$. There is a subspace $W\subset\R^k$
of dimension at least $3k/4$ such that
\begin{equation}\label{UB-eq:mass-projection-width}
 w(P_WSB_1^N)\le C_2b\sqrt{\log(2k)},
\end{equation}
where $w(M)=\E\sup_{x\in M}\langle g,x\rangle$ is Gaussian
width and $g$ is standard Gaussian on $W$.
\end{lemma}
\begin{proof}
Write $s_l$ for the columns of $S$. The row bound gives
\[
 \sum_l\|s_l\|_2^2
 \le\sum_{i=1}^k\Bigl(\sum_l|S_{il}|\Bigr)^2\le kb^2.
\]
Remove $q=\lfloor k/4\rfloor$ columns of largest Euclidean
norm and take $W$ orthogonal to their span. If $N<q$, remove
all columns instead. Then $\dim W\ge3k/4$. The remaining
projected columns $v_l$ satisfy
\begin{equation}\label{UB-eq:mass-projection-energy}
 \max_l\|v_l\|_2^2\le4b^2,
 \qquad\sum_l\|v_l\|_2^2\le kb^2.
\end{equation}
Indeed, before projection the squared norm of any remaining
column is at most $kb^2/(q+1)\le4b^2$.

If $b=0$ or all columns vanish after projection, the conclusion
is immediate. Otherwise, for $t\ge\sqrt8b$, the Gaussian tail
and \eqref{UB-eq:mass-projection-energy} give
\[
 \begin{aligned}
 \PP\{\max_l|\langle g,v_l\rangle|>t\}
 &\le2\sum_{l:v_l\ne0}
       \exp\bigl(-t^2/(2\|v_l\|_2^2)\bigr)\\
 &\le\tfrac k2\exp\bigl(-t^2/(8b^2)\bigr).
 \end{aligned}
\]
For the last step, use $e^{-A/x}\le xe^{-A}$ for
$0<x\le1$ and $A\ge1$, with
$x=\|v_l\|_2^2/(4b^2)$ and $A=t^2/(8b^2)$.
Integration of this tail, capped at one, proves
\eqref{UB-eq:mass-projection-width}.
\end{proof}

\begin{proof}[Proof of
Theorem~\ref{UB-thm:full-decomposition-obstruction}]
We first consider a dyadic integer $k\ge4$ with $2k\le n$.
Set $I=\{k+1,\ldots,2k\}$ and
\[
 v_k=\sqrt{k}\,a_{2k}.
\]
Apply Lemma~\ref{UB-lem:mass-projection} to $P_IT$. For its
subspace $W$, put $r=\dim W$, $M=P_WP_ITB_1^N$ and
$K=P_WP_IE$. The original inclusion implies
\begin{equation}\label{UB-eq:mass-block-inclusion}
 a_{2k}P_WB_\infty^k\subset M+K.
\end{equation}

If $U$ is an $r\times k$ matrix with orthonormal rows,
the zonotope volume formula and Cauchy--Binet give
\[
 \vol_r(UB_\infty^k)
 =2^r\sum_{|J|=r}|\det U_J|
 \ge2^r\Bigl(\sum_{|J|=r}\det(U_J)^2\Bigr)^{1/2}
 =2^r.
\]
See \cite[(2.4) and (2.6)]{PaourisPivovarovZinnCube} for
these two formulas. Since $r\ge3k/4$, it follows that
\begin{equation}\label{UB-eq:mass-block-volume}
 \operatorname{vrad}(a_{2k}P_WB_\infty^k)
 \ge2a_{2k}/\kappa_r^{1/r}\ge v_k/4.
\end{equation}
A block with $v_k=0$ contributes nothing.

Use Lemma~\ref{UB-lem:parallel-profile} with $\rho=1/8$,
fixing $\epsilon_0$. Sudakov's minoration gives
\begin{equation}\label{UB-eq:mass-cover}
 \log N(M,\epsilon_0v_kB_2^W)
 \le C\frac{w(M)^2}{\epsilon_0^2v_k^2}
 \le C_3\frac{b^2\log(2k)}{v_k^2}.
\end{equation}
For completeness, a maximal $t$-separated set
$x_1,\ldots,x_m\in M$ is a $t$-net. Its Gaussian increments
have variance at least $t^2$. Sudakov--Fernique comparison with
independent $(t/\sqrt2)g_i$ gives
$w(M)\ge ct\sqrt{\log m}$, which proves the first inequality
in \eqref{UB-eq:mass-cover}; see
\cite[Proposition 5 and the following proof of Sudakov's
minoration]{TalagrandGaussian1987}.

Call a block good when
\begin{equation}\label{UB-eq:mass-good-block}
 kv_k^2\ge C_4b^2\log(2k),
\end{equation}
where $C_4$ is a fixed constant large enough that
\eqref{UB-eq:mass-cover} gives a cover with at most $2^r$
members. Then \eqref{UB-eq:mass-block-inclusion} is covered
by at most $2^r$ translates of $K+\epsilon_0v_kB_2^W$.
Volume subadditivity and \eqref{UB-eq:mass-block-volume} imply
\[
 \operatorname{vrad}(K+\epsilon_0v_kB_2^W)\ge v_k/8.
\]
Lemma~\ref{UB-lem:parallel-profile} supplies an index
$1\le j(k)\le r\le k$ such that
\begin{equation}\label{UB-eq:mass-good-charge}
 v_k^2\le C_5d_{j(k)}(E,B_\infty^n)^2\frac{j(k)}{k}.
\end{equation}
For a bad block, the negation of
\eqref{UB-eq:mass-good-block} yields
$v_k^2\le C_4b^2\log(2k)/k$. Therefore
\begin{equation}\label{UB-eq:mass-bad-charge}
 \sum_{\substack{k\ge4\text{ dyadic}\\k\text{ bad}}}v_k^2
 \le C_6b^2,
\end{equation}
because $\sum_{k\text{ dyadic}}\log(2k)/k$ is finite.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={rounded corners=2pt,draw=Teal,fill=Pale,
              text=Ink,text width=14cm,align=center,
              inner sep=7pt,font=\small},
  arr/.style={-{Latex[length=2mm]},draw=Teal,line width=.7pt},
  node distance=6mm]
\node[box] (block) {
  \textbf{Project a coordinate block}\\[2pt]
  $|I|=k,\quad r=\dim W\ge3k/4,\quad v_k=\sqrt{k}a_{2k}$\\[2pt]
  $a_{2k}P_WB_\infty^k\subset M+K,
   \qquad\operatorname{vrad}(a_{2k}P_WB_\infty^k)\ge v_k/4$
};
\node[box,below=of block,draw=Blue] (cover) {
  \textbf{Cover the remaining mass}\\[2pt]
  $w(M)\le Cb\sqrt{\log(2k)},\qquad
    kv_k^2\ge Cb^2\log(2k)$\\[2pt]
  $N(M,\epsilon_0v_kB_2^W)
    \le\exp\!\bigl(Cb^2\log(2k)/v_k^2\bigr)\le2^r$
};
\node[box,below=of cover,draw=Amber] (volume) {
  \textbf{Use parallel-body volume and the section profile}\\[2pt]
  $\operatorname{vrad}(K+\epsilon_0v_kB_2^W)\ge v_k/8$\\[2pt]
  $\displaystyle\Longrightarrow\quad
     \exists j\le r:\quad
     d_j(E,B_\infty^n)^2\ge c v_k^2\frac{k}{j}$
};
\node[box,below=of volume] (phase) {
  \textbf{Assign the index to its canonical phase}\\[2pt]
  $J_h/3\le j\le J_h,\quad d_j\le\omega_h,
     \qquad v_k^2\le C\omega_h^2J_h/k$\\[3pt]
  $\displaystyle\sum_{k\text{ assigned to }h}\frac{J_h}{k}\le6
     \quad\Longrightarrow\quad
     \sum_{k\text{ good}}v_k^2\le C\sum_h\omega_h^2$
};
\draw[arr] (block) -- (cover);
\draw[arr] (cover) -- (volume);
\draw[arr] (volume) -- (phase);
\end{tikzpicture}
\caption{The contribution of a good coordinate block.
The bound on the covering number preserves a fixed fraction of
the projected cube's volume radius. The factor $k/j$ in the
resulting profile bound is retained in the phase assignment,
where the dyadic geometric series makes the sum converge.}
\label{UB-fig:decomposition-obstruction}
\end{figure}

We next sum \eqref{UB-eq:mass-good-charge} using the exact
canonical phases. At $\beta=1/2$, their dimension fraction is
$\delta=1/16384$ and their small-count cutoff is $s_0=32768$.
Let $s_h=\lfloor2^{-h}4n\rfloor$ until the positive terms
end, and append zero. The phase maxima are
\[
 \omega_h=\max_{s_{h+1}<s\le s_h}
 \begin{cases}
 d_1(E,B_\infty^n),&s<s_0,\\
 d_{\lceil s/16384\rceil}(E,B_\infty^n),&s\ge s_0.
 \end{cases}
\]
In particular $\mathcal W_2(E)^2=\sum_h\omega_h^2$.

Restrict to dyadic blocks $4\le k\le n/8192$. If $j(k)\ge2$,
take $s=16384j(k)$. This satisfies $s_0\le s\le2n<4n$.
Let $h$ be its phase and put $J_h=s_h/16384$. Since
$s_{h+1}=\lfloor s_h/2\rfloor$, we have
\[
 J_h/3\le j(k)\le J_h,
 \qquad d_{j(k)}(E,B_\infty^n)\le\omega_h.
\]
Assign every block with $j(k)=1$ to the last phase and set
$J_h=1$ there. This phase is disjoint from those used for
$j(k)\ge2$. For all blocks assigned to a fixed phase $h$,
\eqref{UB-eq:mass-good-charge} gives
\[
 v_k^2\le C_5\omega_h^2J_h/k,
 \qquad k\ge J_h/3.
\]
The assigned $k$ are dyadic, so their geometric series satisfies
$\sum J_h/k\le6$. Summing first within each phase and then
over the phases proves
\begin{equation}\label{UB-eq:mass-profile-charge}
 \sum_{\substack{4\le k\le n/8192\text{ dyadic}\\
                  k\text{ good}}}v_k^2
 \le C_7\mathcal W_2(E)^2.
\end{equation}
Together with \eqref{UB-eq:mass-bad-charge}, this yields
\begin{equation}\label{UB-eq:mass-dyadic-energy}
 \sum_{\substack{4\le k\le n/8192\\k\text{ dyadic}}}
       ka_{2k}^2
 \le C_8\bigl[b^2+\mathcal W_2(E)^2\bigr].
\end{equation}

The first-coordinate support function in the original inclusion
also gives
\begin{equation}\label{UB-eq:mass-first-coordinate}
 a_1\le\max_l|T_{1l}|+h_E(e_1)
 \le b+2d_1(E,B_\infty^n)
 \le b+2\mathcal W_2(E).
\end{equation}
Let $k_{\max}$ be the largest dyadic integer at most $n/8192$.
If $k_{\max}<4$, dimension is bounded by an absolute constant,
and \eqref{UB-eq:mass-first-coordinate} proves the result.
Otherwise monotonicity of $a$ gives, for dyadic $k\ge8$,
\[
 \sum_{i=k+1}^{2k}a_i^2
 \le ka_k^2=2\bigl[(k/2)a_{2(k/2)}^2\bigr].
\]
The first eight coordinates cost at most $8a_1^2$, so
\[
 \sum_{i=1}^{2k_{\max}}a_i^2
 \le8a_1^2+
 2\sum_{\substack{4\le k\le k_{\max}\\k\text{ dyadic}}}
        ka_{2k}^2.
\]
Since $2k_{\max}>n/8192$, monotonicity of the averages gives
\[
 \sum_{i=1}^n a_i^2
 \le\frac{n}{2k_{\max}}\sum_{i=1}^{2k_{\max}}a_i^2
 \le8192\sum_{i=1}^{2k_{\max}}a_i^2.
\]
Equations \eqref{UB-eq:mass-dyadic-energy} and
\eqref{UB-eq:mass-first-coordinate} now prove
\eqref{UB-eq:box-decomposition-necessary}.

Finally, put $L=\|\mathrm{id}:Z\to\ell_\infty^n\|$.
The inclusion $B_Z\subset LB_\infty^n$ implies
$Ld_j(E,B_Z)\ge d_j(E,B_\infty^n)$ at every cardinality.
It therefore holds phase by phase. Since $M_p(Z)\ge1$ and
$\|\cdot\|_p\ge\|\cdot\|_2$ for $p\le2$,
\[
 \mathcal W_2(E)
 \le L W_2^{(1/2)}(E,B_Z;4n)
 \le LM_p(Z)W_p^{(1/2)}(E,B_Z;4n).
\]
This proves \eqref{UB-eq:box-full-certificate-lower}.
\end{proof}

The theorem proves the proposed factorization lower bound for
all unconditional source bodies, even when their residual body
has no coordinate symmetry. For arbitrary residual bodies $E$,
the stronger general estimate
\[
 \gamma_2(E,B_\infty^n)
 \le C\inf_{Z,\,1\le p\le2}
 \|\mathrm{id}:Z\to\ell_\infty^n\|M_p(Z)
 W_p^{(1/2)}(E,B_Z;4n)
\]
remains open. The full decomposition converse is already
disproved by Corollary~\ref{UB-cor:harmonic-decomposition}.
The sufficient rounding laws in
Corollary~\ref{UB-cor:decomposition} retain all their stated
coefficient and information guarantees.

% Ancillary result within REIS-VEC-13.
\subsection{Hilbert factorization from the \(p=1\) profile}
\label{UB-sec:p1-factorization}

For symmetric convex bodies \(E,K\subset\R^n\), write
\[
 \gamma_2(E,K)=
 \inf\{t>0:E\subset D\subset tK,\quad
                   D\text{ is a centered ellipsoid}\}.
\]
This is the Hilbert-factorization norm of the identity from
the space with unit ball \(E\) to the space with unit ball \(K\).
The full factorization bridge holds at \(p=1\), for every target.

\begin{theorem}[The \(p=1\) factorization bound]
\label{UB-thm:p1-factorization}
Let \(E,K\subset\R^n\) be symmetric convex bodies, \(n\ge1\),
let \(Y_K\) have unit ball \(K\), and let \(Z\) be any norm on
\(\R^n\). Put \(L=\|\mathrm{id}:Z\to Y_K\|\). Then
\begin{equation}\label{UB-eq:p1-factorization}
 \gamma_2(E,K)
 \le C L W_1^{(1/2)}(E,B_Z;4n).
\end{equation}
The constant is universal. Since \(M_1(Z)=1\), this proves
the factorization bridge at that exponent. Moreover,
\[
 \inf_Z\|\mathrm{id}:Z\to Y_K\|
          W_1^{(1/2)}(E,B_Z;4n)
       =W_1^{(1/2)}(E,K;4n).
\]
\end{theorem}

\begin{proof}
Take finite sets \(x_j\in E\) and \(f_i\in K^\circ\), and form
the evaluation matrix \(A=(f_i(x_j))\). The standard dual formula
\cite[Theorem~2.4]{MatousekNikolovTalwar} is
\begin{equation}\label{UB-eq:p1-dual-trace}
 \gamma_2(A)=
 \max_{\substack{P,Q\text{ diagonal and nonnegative}\\
                  \tr P=\tr Q=1}}
       \|P^{1/2}AQ^{1/2}\|_{S_1}.
\end{equation}
Fix \(P,Q\), let \(X=x_j\) with probability \(Q_{jj}\), and set
\[
 Rx=(\sqrt{P_{ii}}\,f_i(x))_i,\qquad
 \Sigma=\E(RX)(RX)^*.
\]
Then
\[
 \|Rx\|_2^2=\sum_iP_{ii}|f_i(x)|^2
          \le\|x\|_K^2\le L^2\|x\|_Z^2.
\]
Let \(s_1\ge\cdots\ge s_n\ge0\) be the singular values of
\(P^{1/2}AQ^{1/2}\), padded by zeros. Their squares are the
nonzero eigenvalues of \(\Sigma\). Here \(\Sigma\) is the
second-moment matrix; centering is unnecessary.

For independent copies \(X_1,\ldots,X_k\), let \(V\) have
columns \(RX_\ell\). Cauchy--Binet and independence give
\[
 \E\det(V^*V)=k!\,e_k(\Sigma)
                \ge k!\prod_{i=1}^k s_i^2.
\]
Indeed, on each \(k\)-row set \(I\),
\(\E\det(V_I)^2=k!\det(\Sigma_I)\), and summing the principal
minors gives the elementary symmetric polynomial \(e_k\).
Thus some \(k\)-tuple in \(E\) attains at least the displayed
Gram determinant. For its column map \(U\),
\[
 \{t:\|Ut\|_Z\le1\}\subset\{t:\|RUt\|_2\le L\}.
\]
If \(s_k>0\), the latter ellipsoid has volume
\(\kappa_kL^k/\det(V^*V)^{1/2}\). It follows that
\begin{equation}\label{UB-eq:p1-singular-profile}
 d_k(E,B_Z)\ge
 \frac{(k!)^{1/(2k)}}{L\kappa_k^{1/k}}
       \left(\prod_{i=1}^k s_i\right)^{1/k}
 \ge \frac{ck}{L}s_k.
\end{equation}
For \(s_k=0\) the last inequality holds trivially.

We now use the exact phases in \eqref{UB-eq:profile}.
If \(n<8192\), then
\(\sum_i s_i\le8192s_1\le CLd_1(E,B_Z)\), and the final
phase contributes \(d_1(E,B_Z)\) to \(W_1^{(1/2)}\).
For \(n\ge8192\), let \(K_0\) be the largest power of two
at most \(n/4096\). The decreasing-sequence average bound,
followed by the partition into \(\{k,\ldots,2k-1\}\), gives
\begin{align*}
 \sum_{i=1}^n s_i
 &\le\frac{n}{2K_0-1}\sum_{i=1}^{2K_0-1}s_i\\
 &\le8192\sum_{\substack{k\le K_0\\k\ {\rm dyadic}}}ks_k
 \le CL\sum_{\substack{k\le K_0\\k\ {\rm dyadic}}}d_k(E,B_Z).
\end{align*}
For each dyadic \(k\ge2\) in this sum, take \(s=16384k\).
Then \(32768\le s\le4n\), and the count profile at \(s\)
is exactly \(d_k(E,B_Z)\). Distinct such counts lie in
distinct phases: an interval \((\lfloor u/2\rfloor,u]\)
cannot contain both \(s\) and \(2s\). Assign \(k=1\) to
the final phase. Hence
\[
 \sum_{\substack{k\le K_0\\k\ {\rm dyadic}}}d_k(E,B_Z)
 \le W_1^{(1/2)}(E,B_Z;4n).
\]
This bounds every trace norm in \eqref{UB-eq:p1-dual-trace}.

For completeness, the supremum of \(\gamma_2(A)\) over
finite evaluation matrices is \(\gamma_2(E,K)\). The upper
bound follows by evaluating an enclosing ellipsoid.
For the reverse bound, take increasing finite sets dense in
\(E\) and \(K^\circ\), including fixed bases from the outset.
An ellipsoid for a finite evaluation matrix can be intersected
with the range of its evaluation map and pulled back to
\(\R^n\). If all finite costs are less than \(t\), its
covariance \(Q_m\) satisfies
\[
 Q_m\succeq x_jx_j^*\quad\text{for selected }x_j,\qquad
 f_i^*Q_mf_i\le t^2\quad\text{for selected }f_i.
\]
The fixed source basis implies
\(Q_m\succeq n^{-1}\sum_{j=1}^n x_jx_j^*\succ0\);
the fixed dual basis bounds \(Q_m\) above. Compactness and
density therefore give
\(E\subset Q^{1/2}B_2^n\subset tK\). Let \(t\) decrease
to the common finite bound. This proves
\eqref{UB-eq:p1-factorization}.

Finally, \(B_Z\subset LK\) implies
\(Ld_j(E,B_Z)\ge d_j(E,K)\) at every dimension, and thus
the same inequality for the phase sum. Equality in the
infimum is obtained by choosing \(Z=Y_K\).
\end{proof}

\begin{proposition}[Sharpness of the \(p=1\) summation]
\label{UB-prop:p1-phase-sharpness}
Let \(T_n\) be the lower triangular matrix of ones and set
\(E_n=T_nB_1^n\). Then
\[
 d_j(E_n,B_\infty^n)=\frac12\quad(1\le j\le n),\qquad
 \gamma_2(E_n,B_\infty^n)\asymp\log(n+1).
\]
Consequently, for \(1\le p\le2\),
\[
 W_p^{(1/2)}(E_n,B_\infty^n;4n)
   =\frac12\bigl(\lfloor\log_2(4n)\rfloor+1\bigr)^{1/p}.
\]
Thus the \(p=1\) factorization bound cannot use \(W_p\),
\(p>1\), without an additional geometric factor.
\end{proposition}
\begin{proof}
For any \(j\) distinct columns of \(T_n\), the inverse
cube inequalities are the \(j\) successive partial-sum
inequalities. Their coefficient matrix is triangular with
determinant one, so the inverse body has volume \(2^j\).
Equation~\eqref{UB-eq:hull-profile} extends this equality
to \(E_n\). Every profile dimension used at a count
\(s\le4n\) is at most \(n\), and there are exactly
\(\lfloor\log_2(4n)\rfloor+1\) phases, proving the formula
for \(W_p\).

The upper bound for \(\gamma_2\) follows from
Theorem~\ref{UB-thm:p1-factorization}. For the lower bound,
\(\gamma_2(E_n,B_\infty^n)=\gamma_2(T_n)\).
The inverse \(D=T_n^{-1}\) is the first-difference matrix.
The tridiagonal \(D^*D\) has diagonal \(2,\ldots,2,1\)
and off-diagonal entries \(-1\). Its eigenvectors
\((\sin(i\theta))_{i=1}^n\), with
\(\theta=(2j-1)\pi/(2n+1)\), show that the singular values
of \(T_n\) are
\[
 \frac1{2\sin((2j-1)\pi/(4n+2))},\qquad 1\le j\le n.
\]
Taking \(P=Q=I/n\) in \eqref{UB-eq:p1-dual-trace} and
using \(\sin t\le t\) proves
\[
 \gamma_2(T_n)\ge\frac1n\|T_n\|_{S_1}
 \ge\frac{2n+1}{\pi n}\sum_{j=1}^n\frac1{2j-1}
 \ge c\log(n+1).
\]
This is the classical triangular-matrix example
\cite[Section~4.1]{MatousekNikolovTalwar}, here combined
with its exact phase profile.
\end{proof}

The factorization estimate for arbitrary residuals at
\(1<p\le2\), with the proposed multiplier \(M_p(Z)\), remains
open. Theorem~\ref{UB-thm:p1-factorization} gives the
\(\ell_1\) sum of the dual singular-value contributions.
It does not replace that sum by the \(\ell_p\) phase sum
at cost \(M_p(Z)\). Proposition~\ref{UB-prop:p1-phase-sharpness}
excludes dropping the geometric factor and makes no claim
against the estimate with that factor.

\section{Lattice covering and one law for all symmetric sequence targets}
\label{UB-sec:lattice-universal}

For a full-rank lattice $\Lambda\subset\mathbb R^n$, write
$\mu(\Lambda,K)$ for the least $r$ such that
$\Lambda+rK=\mathbb R^n$, and let $\lambda_n(\Lambda,C)$ be the
least $s$ for which $\Lambda\cap sC$ contains $n$ independent
vectors. The lattice parameter introduced by Banaszczyk and Szarek is
\begin{equation}\label{UB-eq:lattice-alpha}
 \alpha(C,K)=\sup_\Lambda
       \frac{\mu(\Lambda,K)}{\lambda_n(\Lambda,C)}
 =\sup_{\lambda_n(\Lambda,C)\le1}\mu(\Lambda,K).
\end{equation}
The bodies here are full-dimensional and symmetric. The standard
comparisons, also recorded in \cite{Szusterman}, are
\begin{equation}\label{UB-eq:lattice-classical}
 \alpha(C,K)\le\beta_n(C,K)\le\operatorname{vb}(C,K)
       \le2\beta_n(C,K),
\end{equation}
where $\beta_n$ restricts the input to $n$ columns, with zeros
allowed. To see the first inequality, choose independent lattice
vectors in $C$. They generate a sublattice. The binary dyadic
rounding argument of Proposition~\ref{UB-prop:unbiased-radius}
rounds every point in its fundamental parallelepiped to a vertex
at distance at most the hereditary discrepancy of those vectors,
which is at most $\beta_n$. For the last inequality, float in the
kernel of an arbitrary input until at most $n$ coefficients remain
fractional, then apply the sign version of the same dyadic argument.
Scaling gives the general successive-minimum normalization.

\subsection{Symmetric permutahedra and the binomial vector}

For $v\in\mathbb R^n$, put
\[
 \mathcal K(v)=\operatorname{conv}
 \{P\operatorname{diag}(\epsilon)v:
          P\text{ a permutation matrix},\ \epsilon\in\{-1,1\}^n\}.
\]
Write $x_i^*$ for the decreasing rearrangement of $|x_i|$.
The following elementary criterion will be used both for upper
laws and for lattice holes:
\begin{equation}\label{UB-eq:permutahedron-criterion}
 x\in\mathcal K(v)\quad\Longleftrightarrow\quad
 \sum_{i=1}^j x_i^*\le\sum_{i=1}^j v_i^*
                    \quad(1\le j\le n).
\end{equation}
Indeed, the support function of $\mathcal K(v)$ is
$\sum_i w_i^*v_i^*$. The head-sum inequalities imply
$\sum_i w_i^*x_i^*\le\sum_i w_i^*v_i^*$ by summation by parts,
and separation gives the forward membership assertion. The reverse
implication follows because every head sum is convex and invariant
under coordinate permutations and sign changes. In particular,
every $1$-symmetric norm satisfies
\begin{equation}\label{UB-eq:permutahedron-norm}
 \sup_{x\in\mathcal K(v)}\|x\|_Y=\|v\|_Y.
\end{equation}

Let $n=2^L$, $L\ge1$, and retain the tail body
$C_n=\operatorname{absconv}\{\mathbf1_{\{i,\ldots,n\}}:i\in[n]\}$.
Let $r_L\in\mathbb R^n$ list the values $L-2j$ with multiplicities
$\binom Lj$, and put $K_L=\mathcal K(r_L)$. Thus a uniformly
chosen coordinate of $r_L$ has the law of $R_L$, the sum of $L$
independent fair signs.

\begin{theorem}[One law for every symmetric sequence target]
\label{UB-thm:universal-symmetric-law}
For every finite tuple $A$ with columns in $C_n$, and every
$y\in[-1,1]^N$, there is one signing law $X$ such that
\begin{equation}\label{UB-eq:universal-symmetric-law}
 \mathbb EX=y,\qquad A(X-y)\in C K_L\quad\text{almost surely},
 \qquad X-y\cx C_GG_{J(y)}.
\end{equation}
The constants are universal, and the law is chosen independently
of every $1$-symmetric target norm $Y$. The same law satisfies
\[
 \HH(X)\ge\frac18\sum_i h((1+y_i)/2)-\log(4/3),\qquad
 \frac18\sum_i I(X_i:\mathsf E)
       \le I(X:\mathsf E)+\log(4/3),
\]
and the source-relative matrix comparison of
Theorem~\ref{UB-thm:repair}, with coefficient $1/8$ and factor $4/3$.
Consequently
\begin{equation}\label{UB-eq:universal-symmetric-sharp}
 \operatorname{vb}(C_n,B_Y)\asymp\|r_L\|_Y
\end{equation}
for every $1$-symmetric norm, with universal comparison constants.

For a matroid base polytope and a prescribed binary mean $x$,
one vertex law on the minimal face instead has
$A(X-x)\in C K_L$, coefficient Gaussian $C G_H$, and the same
information conclusions with coefficient $1/16$. More generally,
under the face condition \eqref{UB-eq:face} with fixed $\beta>0$,
the coefficient is $\beta/8$, the Gaussian constant is
$C\beta^{-1/2}$, and the hard constant depends only on $\beta$.
\end{theorem}

\begin{lemma}[Head sums of the binomial vector]
\label{UB-lem:binomial-head-sums}
For $n=2^L$ define
\[
 b_i=\min\{L,\sqrt{L\log(en/i)}\},\qquad 1\le i\le n.
\]
Then $\mathcal K(b)\subset C K_L$, with an absolute constant.
\end{lemma}
\begin{proof}
The Rademacher moment estimates
\eqref{UB-eq:rademacher-moments} give
$\|R_L\|_q\asymp\min\{\sqrt{qL},L\}$ for $q\ge2$ and
$\mathbb E|R_L|\ge c\sqrt L$. For $2\le q\le L$ the ratio
$\|R_L\|_{2q}/\|R_L\|_q$ is bounded. Paley--Zygmund applied to
$|R_L|^q$ therefore gives absolute $c_0,C_0>0$ such that
\begin{equation}\label{UB-eq:binomial-lower-tail}
 \Pr\{|R_L|\ge c_0\sqrt{qL}\}\ge e^{-C_0q}
                       \qquad(2\le q\le L).
\end{equation}
Increase $C_0$ if necessary. If $j/n\le e^{-2C_0}$, take
$q=\log(n/j)/C_0$. This is at most $L$ because $n=2^L$ and
$C_0\ge\log2$. At least $j$ coordinates of $r_L$ then have
modulus at least $c\sqrt{L\log(n/j)}$.

On the other hand, integration of the decreasing square-root
logarithm gives
\begin{equation}\label{UB-eq:bernstein-head-upper}
 \sum_{i=1}^j b_i\le Cj\sqrt{L\log(en/j)}.
\end{equation}
For example, split $\{1,\ldots,j\}$ into intervals with endpoints
$j/2^h$; the resulting upper bound is a constant multiple of
$j\sqrt L\sum_{h\ge0}2^{-h}
\sqrt{\log(en/j)+(h+1)\log2}$, which proves the display.
These estimates compare the head sums when $j/n\le e^{-2C_0}$.
For larger $j$, the average of the largest $j$ moduli of $r_L$
is at least its full average $c\sqrt L$, while
\eqref{UB-eq:bernstein-head-upper} is at most
$Cj\sqrt L$ with another absolute constant. This also covers
small $L$ for which the first range is empty.
Apply \eqref{UB-eq:permutahedron-criterion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{UB-thm:universal-symmetric-law}]
First work in binary coordinates on a polytope satisfying
\eqref{UB-eq:face}. Use the unselected process from
Theorem~\ref{UB-thm:full}, fixing its physical target to the cube.
The exact tail profile gives $d_k(C_n,B_\infty^n)=1/2$ for
$k\le n$, and zero beyond $n$. Every phase threshold is therefore
at most $1/2$. Kernel reduction has zero physical displacement and
leaves at most $\lceil2n/\beta\rceil$ active coordinates. There
are at most
\[
 J\le1+\lfloor\log_2\lceil2n/\beta\rceil\rfloor
\]
possible nonempty phases. Zero-rank inputs are handled by the
zero-displacement rank process.

Let $\Delta_j$ be a complete physical phase increment and $N_j$
its number of attempts. Conditional on the start of the phase,
$N_j$ is dominated by a geometric variable of success probability
$31/32$, while optional stopping of the bounded coefficient
martingale gives $\mathbb E[\Delta_j\mid\mathcal F_j]=0$.
For a constant $B_\beta$ depending only on $\beta$,
\[
 \|\Delta_j\|_\infty\le B_\beta N_j,
 \qquad
 \mathbb E[|(\Delta_j)_i|^k\mid\mathcal F_j]
             \le k!(C B_\beta)^k\quad(k\ge2).
\]
The latter estimate follows by bounding powers by a fixed
exponential moment of the geometric variable. Conditional centering
and the exponential series imply
\[
 \mathbb E[e^{t(\Delta_j)_i}\mid\mathcal F_j]
       \le e^{C B_\beta^2t^2}\qquad(|t|\le c/B_\beta).
\]
For the terminal physical error $Z=A(V-z)$, conditional iteration
and Chernoff's bound consequently give
\begin{equation}\label{UB-eq:phase-bernstein}
 \Pr\{|Z_i|>s\}\le
 2\exp\left[-c\min\left\{
       \frac{s^2}{J B_\beta^2},\frac{s}{B_\beta}\right\}\right].
\end{equation}
The same conditional exponential-moment argument shows that
\[
 \Pr\left\{\sum_jN_j>C_1J\right\}\le1/32
\]
for a sufficiently large absolute $C_1$. Write $E$ for the
complementary event. Then $\|Z\|_\infty\le C_1B_\beta J$ on $E$.

For this estimate only, put $Z_i'=Z_i\mathbf1_E$. Below the
cutoff $C_1B_\beta J$, the exponent in
\eqref{UB-eq:phase-bernstein} is bounded below by
$c's^2/(J B_\beta^2)$; above the cutoff $Z_i'$ vanishes.
Integration of this tail, after decreasing an absolute $c_2>0$,
gives
\[
 \mathbb E\exp\{c_2(Z_i')^2/(J B_\beta^2)\}\le3.
\]
Markov's inequality therefore bounds the sum of these exponentials
by $24n$ with probability at least $7/8$. Its intersection with $E$
has probability at least $27/32$, hence at least $3/4$. On that
intersection,
\[
 Z_i^*\le C B_\beta
       \min\{J,\sqrt{J\log(24n/i)}\}\qquad(1\le i\le n).
\]
For fixed $\beta$, $J\le C_\beta L$. A lower comparison between
$J$ and $L$ is neither needed nor asserted, since the input rank
may be small. Thus $Z_i^*\le C_\beta b_i$ on this event.
By \eqref{UB-eq:permutahedron-criterion}, the symmetric convex body
$C_\beta\mathcal K(b)$ contains the error with probability at
least $3/4$, uniformly from every source mean in the initial face.

The complete unselected path satisfies
$U\preceq(8/\beta)\diag U$. Apply
Theorem~\ref{UB-thm:repair} once with this convex good body.
The mean repair doubles its hard radius, retains the coefficient
Gaussian, and gives coefficient $\beta/8$ and defect $\log(4/3)$
for the entropy and quantum comparisons, together with the
source-relative matrix comparison on that same law. The passage
to the permutahedron is needed here because an order-statistic
event itself need not be convex. Lemma~\ref{UB-lem:binomial-head-sums}
places the repaired error in $C_\beta K_L$.

For the cube take $\beta=1$ and rescale binary coordinates to
signs. For matroid bases take $\beta=1/2$. Finally,
Lemma~\ref{UB-lem:haar-distribution} gives one input of $n-1$
Haar columns whose every signing has coordinate multiset $r_L/4$.
It supplies the simultaneous lower bound
$\|r_L\|_Y/4$ for every $1$-symmetric $Y$, proving
\eqref{UB-eq:universal-symmetric-sharp}.
\end{proof}

\subsection{Mass and residuals under general binary constraints}

\begin{theorem}[Constrained simultaneous mass and volume rounding]
\label{UB-thm:constrained-mixed-law}
Let $\mathcal P\subset[0,1]^N$ be a binary polytope whose every
face $F'$ satisfies
$\dim\operatorname{span}(F'-F')\ge\beta_0|J(F')|$, where
$0<\beta_0\le1$. Fix a mean $x$, its minimal face $F$, and
$H=\operatorname{span}(F-F)$. Let
$P:\mathbb R^{J(F)}\to\mathbb R^m$ and
$Q:\mathbb R^{J(F)}\to Y$, with
$\max_j\|Pe_j\|_1\le a$, and put
\[
 r=\operatorname{rank}(P,Q),\qquad
 m_* =\min\{|J(F)|,\lceil2r/\beta_0\rceil\}.
\]
Suppose $Y$ has martingale type $p\in[1,2]$. There is one vertex
law $X\in F$ with mean $x$ satisfying
\begin{equation}\label{UB-eq:constrained-mixed-main}
 \begin{gathered}
 \|P(X-x)\|_\infty\le8a/\beta_0,\qquad
 \|Q(X-x)\|_Y\le
 C e^{C/\beta_0}M_p(Y)W_p^{(\beta_0/2)}(Q;m_*),\\
 X-x\cx C\beta_0^{-1/2}G_H.
 \end{gathered}
\end{equation}
Writing $c=\beta_0/16$, the same law obeys
\[
 \HH(X)\ge c\sum_i h(x_i)-\log(4/3),\qquad
 c\sum_i I(X_i:\mathsf E)\le I(X:\mathsf E)+\log(4/3).
\]
There is one source $z^*\in F$, common to all matrix sizes and
tests, such that
\begin{equation}\label{UB-eq:constrained-mixed-matrix}
 \mathbb E\tr e^{J+c\sum_i\log F_i(X_i)}
 \le\frac43\tr\exp\left(J+c\sum_i
       \log[(1-z_i^*)F_i(0)+z_i^*F_i(1)]\right)
\end{equation}
for every Hermitian $J$ and positive definite matrix pairs.
Zero components are interpreted on their nonzero range; when
$r=0$ the physical error is zero and no selection loss is needed.
\end{theorem}
\begin{proof}
Kernel reduction preserves both physical maps with covariance
$U\preceq(8/\beta_0)\diag U$ and leaves at most $m_*$ active
coordinates. At the start of an attempt with active set $S$,
$s=|S|$, preserve every mass row whose remaining mass
$\rho_i(S)=\sum_{j\in S}|P_{ij}|$ exceeds $4a/\beta_0$.
Since $\sum_i\rho_i(S)\le as$, fewer than $\beta_0s/4$ rows
are imposed. Before half the active coordinates freeze, the
current count $s_t$ is greater than $s/2$. The available tangent
therefore has dimension at least
\[
 \beta_0s_t-\beta_0s/4>(\beta_0/2)s_t.
\]
Proposition~\ref{UB-prop:attempt} applies with effective fraction
$\beta=\beta_0/2$, including these extra row equations. Its
physical residual cost is at most $B_\beta a_Q(s)$, its success
probability is at least $31/32$, and
$U\preceq(16/\beta_0)\diag U$.

Recompute heavy rows between attempts. A row stays exactly
preserved until its remaining mass is at most $4a/\beta_0$.
Every remaining binary coefficient can subsequently move by at
most one. Thus every unselected path satisfies
$\|P(V-z)\|_\infty\le4a/\beta_0$.
Group complete attempts by the dyadic phases of
$W_p^{(\beta)}(Q;m_*)$. Their increments are martingale
differences, and their numbers of attempts have uniformly bounded
conditional geometric $p$th moments. Exactly as in the proof of
Theorem C, martingale type gives
\[
 (\mathbb E\|Q(V-z)\|_Y^p)^{1/p}
 \le C e^{C/\beta_0}M_p(Y)W_p^{(\beta)}(Q;m_*)=:R.
\]
The event $\|Q(V-z)\|_Y\le4R$ has probability at least $3/4$.
Apply one mean repair to the joint symmetric convex good body
$[-4a/\beta_0,4a/\beta_0]^m\times4R B_Y$.
It doubles the first bound and changes the second only by an
absolute factor. The covariance ratio gives coefficient
$c=\beta_0/16$ in Lemma~\ref{UB-lem:tests}, and the same single
repair yields all displayed Gaussian and information comparisons,
including \eqref{UB-eq:constrained-mixed-matrix}.
\end{proof}

\begin{corollary}[The mixed family on one law]
\label{UB-cor:universal-mixed-family}
Let $D_{n,t}=\operatorname{absconv}(B_1^n\cup tC_n)$, where
$n=2^L\ge2$ and $t\ge0$. Every finite input from $D_{n,t}$
and every prescribed sign mean admit one law with
\begin{equation}\label{UB-eq:universal-mixed-body}
 A(X-y)\in C\bigl(B_\infty^n+tK_L\bigr)
                       \quad\text{almost surely}.
\end{equation}
The law has a universal coefficient Gaussian and the complete
information coefficient $1/16$, with defect $\log(4/3)$ and
matrix factor $4/3$. For the same law, simultaneously for every
$1$-symmetric target,
\begin{equation}\label{UB-eq:universal-mixed-norm}
 \|A(X-y)\|_Y\le
 C\bigl(\varphi_Y(n)+t\|r_L\|_Y\bigr).
\end{equation}
The binary matroid-base version holds on the minimal face with
coefficient $1/32$ and the same dimensional scale. More generally
the face-fraction version has coefficient $\beta_0/16$, Gaussian
constant $C\beta_0^{-1/2}$, and physical constants depending only
on $\beta_0$.
\end{corollary}
\begin{proof}
Decompose each column as $p_j+q_j$, where
$\|p_j\|_1\le1$ and $q_j\in tC_n$. The joint rank is at most
$2n$. In the unselected process of
Theorem~\ref{UB-thm:constrained-mixed-law}, fix the residual
target to the cube. Its profile is bounded by $t/2$, and there
are $O_{\beta_0}(\log n)$ possible phases after kernel reduction.
The Bernstein and rearrangement argument in the preceding theorem
therefore puts the residual in $C_{\beta_0}tK_L$ on one event of
probability at least $3/4$. The mass error is bounded on every
unselected path by $4/\beta_0$. Repair once in the joint convex
body $(4/\beta_0)B_\infty^n\times C_{\beta_0}tK_L$.
This proves the common physical and information assertions.
Equation \eqref{UB-eq:permutahedron-norm} gives
\eqref{UB-eq:universal-mixed-norm}. For the cube use $\beta_0=1$
and convert to signs; for matroid bases use $\beta_0=1/2$.
When $t=0$ the residual is identically zero.
\end{proof}

\subsection{Lattice witnesses for the exact classes}

\begin{theorem}[Lattice covering characterizes the established classes]
\label{UB-thm:lattice-classes}
The following comparisons have universal constants for every
$1$-symmetric target norm $Y$.
\begin{enumerate}
\item If $C\subset R B_2^n$ supports a probability measure on
$C\cap R S^{n-1}$ with second moment $(R^2/n)I$, then
\[
 \alpha(C,B_Y)\asymp\operatorname{vb}(C,B_Y)
           \asymp R\varphi_Y(n).
\]
This includes every $1$-symmetric source, and the other isotropic
contact classes of Theorem~\ref{UB-thm:permuted-boxes}.
\item For $C_a=\prod_i[-a_i,a_i]$ with
$a_1\ge\cdots\ge a_n>0$ and $b_i=\sqrt i\,a_i$,
\[
 \frac1{8e}\|b\|_Y\le\alpha(C_a,B_Y)
       \le\operatorname{vb}(C_a,B_Y)\le C\|b\|_Y.
\]
\item For the tail body,
\[
 \frac18\|r_L\|_Y\le\alpha(C_n,B_Y)
       \le\operatorname{vb}(C_n,B_Y)\le C\|r_L\|_Y.
\]
\item For $D_{n,t}$ with any $t\ge0$,
\[
 \alpha(D_{n,t},B_Y)\asymp\operatorname{vb}(D_{n,t},B_Y)
           \asymp\varphi_Y(n)+t\|r_L\|_Y.
\]
\end{enumerate}
In each of the first three assertions, one lattice and one hole,
chosen independently of $Y$, supply all the lower bounds. The
upper laws for the tail and mixed families are independent of
$Y$ as well.
\end{theorem}

We use the elementary covering-volume bound
\begin{equation}\label{UB-eq:lattice-volume-hole}
 \mu(\Lambda,K)\ge
       \left(\frac{\det\Lambda}{\operatorname{vol}_nK}\right)^{1/n}.
\end{equation}
If translates of $rK$ cover a fundamental domain, integration of
their indicator sum gives $r^n\operatorname{vol}_nK\ge\det\Lambda$.
The covering-radius maximum is attained on the compact quotient
torus, so a point with this distance exists.

\begin{proof}[Proof of Theorem~\ref{UB-thm:lattice-classes}]
The upper bounds in the first two parts are
Theorems~\ref{UB-thm:permuted-boxes} and \ref{UB-thm:boxes};
the latter two upper bounds are proved above. It remains to
construct the lattice holes.

For the first part, sample $n$ independent points from the stated
measure as columns of $A$. Determinant expansion gives
\[
 \mathbb E(\det A)^2=n!(R^2/n)^n.
\]
One realization therefore has
$|\det A|^{1/n}\ge(n!)^{1/(2n)}R/\sqrt n$.
The basis columns of $\Lambda=A\mathbb Z^n$ lie in $C$.
Since $\operatorname{vol}_nB_1^n=2^n/n!$,
\eqref{UB-eq:lattice-volume-hole} gives a point $y$ with
\[
 \inf_{\lambda\in\Lambda}\|y-\lambda\|_1
 \ge\frac{(n!)^{3/(2n)}}{2\sqrt n}R
 \ge\frac{nR}{2e^{3/2}}.
\]
Permutation averaging gives
$\|z\|_Y\ge\varphi_Y(n)\|z\|_1/n$ for every $1$-symmetric
norm. This same lattice and hole work for every $Y$. For a
$1$-symmetric source, the signed-permutation orbit of a point
of maximum Euclidean norm is an isotropic measure on its outer
sphere, as already used in Theorem~\ref{UB-thm:permuted-boxes}.

For the weighted box, put $J=\lfloor\log_2n\rfloor$,
$I_0=\{1\}$, and
$I_j=\{2^{j-1}+1,\ldots,2^j\}$, of size $h_j=2^{j-1}$.
On a complete block use the Sylvester Hadamard lattice
\[
 \Lambda_j=a_{2^j}H_{h_j}\mathbb Z^{h_j},
 \qquad H_{h_j}H_{h_j}^{\mathsf T}=h_jI.
\]
Its basis columns belong to the restricted box, and its
determinant root is $a_{2^j}\sqrt{h_j}$. The covering-volume
bound in $\ell_1^{h_j}$ supplies a hole $y_j$ with every residual
having $\ell_1$ norm at least
\[
 \frac{a_{2^j}\sqrt{h_j}(h_j!)^{1/h_j}}2
       \ge\frac{a_{2^j}h_j^{3/2}}{2e}.
\]
Use $a_1\mathbb Z$ on the singleton, with hole $a_1/2$, and
coordinate lattice steps at most $a_i$ on the incomplete final
tail, with hole zero there. Take the product lattice and hole.
Define $d_1=a_1$, $d_i=a_{2^j}\sqrt{h_j}$ on $I_j$, and
$d_i=0$ on the incomplete tail. Averaging $|y-\lambda|$ within
each complete block gives a vector coordinatewise at least
$d/(2e)$. Such averaging contracts every $1$-symmetric norm.

For clarity, the predecessor comparison used in the weighted-box
proof can be written explicitly. Set $\phi(1)=\phi(2)=1$.
When $2^{j-1}<i\le2^j$ and $j\ge2$, including an incomplete
last block, put
\[
 \phi(i)=2^{j-2}+\left\lceil\frac{i-2^{j-1}}2\right\rceil.
\]
Then $b_i\le2d_{\phi(i)}$ and each predecessor is used at most
twice. Separate first and second children and extend the resulting
two partial injections to permutations $P_1,P_2$. Thus
$b\le2(P_1d+P_2d)$ coordinatewise and
$\|b\|_Y\le4\|d\|_Y$. Every lattice residual consequently has
norm at least $\|b\|_Y/(8e)$. Dimension one is immediate from
the singleton lattice. If side lengths vanish, both bodies and
the lattice definition are restricted to their nonzero coordinate
support; no full-dimensional lattice invariant is assigned to a
degenerate source without that restriction.

For the tail source, let $h_I$ be the $n-1$ Haar columns of
Lemma~\ref{UB-lem:haar-distribution}. Their tail identity puts
them in $C_n$, and together with $\mathbf1=u_1$ they form a basis.
Set
\begin{equation}\label{UB-eq:haar-lattice}
 \Lambda=\mathbb Z\mathbf1+\sum_I\mathbb Zh_I,
 \qquad y=\frac12\sum_Ih_I.
\end{equation}
Every residual has the form
\[
 y-\lambda=z\mathbf1+\sum_I a_Ih_I,
 \qquad z\in\mathbb Z,\quad a_I\in\tfrac12+\mathbb Z.
\]
At a uniformly chosen leaf, its Haar part is a predictable
Rademacher martingale $M_L$: each increment is conditionally
plus or minus a magnitude at least $1/8$. For every convex $f$,
\begin{equation}\label{UB-eq:adaptive-haar-convex}
 \mathbb E f(z+M_L)\ge\mathbb E f(z+R_L/8).
\end{equation}
Indeed, let $F_j(x)=\mathbb E f(x+R_j/8)$. These functions are
convex, and for $|a|\ge1/8$,
\[
 \frac{F_j(x+a)+F_j(x-a)}2
 \ge\frac{F_j(x+1/8)+F_j(x-1/8)}2=F_{j+1}(x).
\]
The symmetric average of a convex function is nondecreasing in
the nonnegative displacement. Integrate the last martingale
increment and proceed backward; predictability permits the
amplitude to depend on the earlier branch. This proves
\eqref{UB-eq:adaptive-haar-convex} for arbitrary coefficients,
not only for signs. If $f$ is even, symmetry of $R_L$ and
convexity also give
$\mathbb E f(z+R_L/8)\ge\mathbb E f(R_L/8)$.

Apply these inequalities to $f_t(s)=(|s|-t)_+$ for every $t\ge0$.
For a nonnegative vector $v$, its largest $j$ coordinates sum to
\[
 \inf_{t\ge0}\left\{jt+\sum_i(v_i-t)_+\right\}.
\]
Thus $|r_L|/8$ is weakly majorized by $|y-\lambda|$.
Equations \eqref{UB-eq:permutahedron-criterion} and
\eqref{UB-eq:permutahedron-norm} prove
$\|y-\lambda\|_Y\ge\|r_L\|_Y/8$ simultaneously for all $Y$.

Finally, $\mathbb Z^n$ with hole $\mathbf1/2$ gives
$\alpha(B_1^n,B_Y)\ge\varphi_Y(n)/2$. Source monotonicity and
homogeneity give
\[
 \alpha(D_{n,t},B_Y)\ge
 \max\{\varphi_Y(n)/2,\ t\|r_L\|_Y/8\}
 \ge c\bigl(\varphi_Y(n)+t\|r_L\|_Y\bigr).
\]
Combine this with Corollary~\ref{UB-cor:universal-mixed-family}.
\end{proof}

\begin{remark}[A finite averaging certificate for the Haar comparison]
\label{UB-rem:haar-averaging}
The adaptive comparison also has an explicit finite certificate.
Scale Haar values by eight and orient each pair of branches so
that every amplitude is at least one. Put
\[
 M(a)=\frac12\begin{pmatrix}1+1/a&1-1/a\\1-1/a&1+1/a\end{pmatrix}
                  \qquad(a\ge1).
\]
This matrix is doubly stochastic and maps $(x+a,x-a)$ to
$(x+1,x-1)$. Induction from the bottom of the binary tree first
converts each child subtree to its common binomial vector, then
uses $M(a)\otimes I$ at the parent. Their product is a doubly
stochastic matrix $S$ which maps the adaptive Haar values to
$r_L$. Negative original amplitudes only require branch
permutations. The constant shift is preserved by $S$. If $P$ is
a permutation with $Pr_L=-r_L$, then
$\frac12(I-P)S$ removes that shift and produces $r_L$.
As an average of signed permutation contractions, this gives
the same lower inequality for every $1$-symmetric norm.
\end{remark}

\begin{figure}[ht]\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
 \node[draw=Ink,fill=Pale,rounded corners,align=center,
       inner sep=8pt] (v) at (0,0)
 {$a+b$\\$a-b$\\$-a+c$\\$-a-c$};
 \node[draw=Teal,fill=Teal!10,rounded corners,align=center,
       inner sep=8pt] (w) at (4.5,0)
 {$a+1$\\$a-1$\\$-a+1$\\$-a-1$};
 \node[draw=Blue,fill=Blue!10,rounded corners,align=center,
       inner sep=8pt] (r) at (9,0)
 {$2$\\$0$\\$0$\\$-2$};
 \draw[->,thick] (v)--node[above,align=center]
 {$\operatorname{diag}(M(b),M(c))$\\child pairs}(w);
 \draw[->,thick] (w)--node[above,align=center]
 {$M(a)\otimes I_2$\\root pair}(r);
 \node[align=center,anchor=north] at (4.5,-1.4)
 {$a,b,c\ge1$, \quad $M(t)=\frac12
 \begin{pmatrix}1+1/t&1-1/t\\1-1/t&1+1/t\end{pmatrix}$\\[4pt]
 Every map is doubly stochastic; the same contraction is repeated
 at each depth.};
\end{tikzpicture}
\caption{The depth-two Haar lattice calculation after scaling by
eight. Child amplitudes may depend on the branch. Bottom-up
averaging converts all three amplitudes to one and leaves the
binomial vector $r_2=(2,0,0,-2)$. A common constant shift is
preserved and can then be removed by an antipodal permutation
average, as in Remark~\ref{UB-rem:haar-averaging}.}
\label{UB-fig:haar-lattice-averaging}
\end{figure}

\subsection{The boundary of the lattice comparison}

The lattice parameter detects both the anisotropic weighted-box
scale and Haar accumulation across levels. In the mixed family
it distinguishes full balancing even when every scalar cube
section profile is fixed. The preceding theorems establish
\begin{equation}\label{UB-eq:alpha-open}
 \operatorname{vb}(C,K)\asymp\alpha(C,K)
\end{equation}
for the stated classes. A universal reverse inequality for arbitrary
symmetric pairs is false. The companion paper
\cite[Theorems A and B]{LatticeSeparation} constructs explicit
ellipsoidal sources $C_e\subset\R^{2^{k-1}}$ with
$\operatorname{vb}(C_e,B_\infty)\ge\sqrt k$ and
$\alpha(C_e,B_\infty)\le C\sqrt{1+\log k}$.
Its degeneration theorem shows that thin-source lattice coverings
retain quotient norms, whereas the signing obstruction remains in a
target section. The equivalences proved above retain their stated
class restrictions.

For comparison, a bound depending on dimension is elementary.
If $r=\max_{v\in C}\|v\|_K$, take a functional $f$, a point
$v\in C$ maximizing $f$, and $n-1$ independent sufficiently
short vectors in $C\cap\ker f$. Their lattice has
$f(\Lambda)=h_C(f)\mathbb Z$. A point with $f$-coordinate
$h_C(f)/2$ is at distance at least $h_C(f)/(2h_K(f))$ from the
lattice. Taking the supremum gives $\alpha(C,K)\ge r/2$;
\eqref{UB-eq:lattice-classical} and $\beta_n(C,K)\le nr$ give
$\operatorname{vb}(C,K)\le4n\alpha(C,K)$. This dimension-dependent
comparison is compatible with the unbounded separation.

The universal symmetric-target laws above use the established
posterior process and a single mean repair. They are law-existence
results; they do not supply an efficient exact sampler. An
unrestricted constructive characterization would also require a
computable certificate or a specified oracle for the upper scale,
followed by an efficient signing or rounding procedure. Taking a
supremum over all target sections of the corresponding lattice
parameters is a remaining geometric candidate; its constant-factor
comparison and constructive interpretation are separate questions.

\section{Weighted boxes with Gaussian and information control}
\label{UB-sec:weighted-box-strong}

The sharp coordinate bounds in Theorem~\ref{UB-thm:boxes} admit
one common Gaussian and information law. The construction uses
one unselected martingale throughout all active-count phases and
one terminal mean repair. At centered means its Gaussian comparison
implies complete information inequalities with no defect. A dyadic
extension preserves those inequalities at every prescribed mean,
including within integral submodular base polytopes.
The following concentration estimate
strengthens the success guarantee in
Proposition~\ref{UB-prop:attempt}.

\begin{lemma}[Exponential success probability]
\label{UB-lem:attempt-exponential-success}
The attempt in Proposition~\ref{UB-prop:attempt}, with $s$ initially
active coordinates and tangent fraction $0<\beta\le1$, fails to make
half the coordinates integral with probability at most
\begin{equation}\label{UB-eq:attempt-exponential-success}
 \min\left\{\frac1{32},\,
  e^{-\beta^2s/65536}+e^{-\beta^2s/4}\right\}
 \le\min\left\{\frac1{32},\,2e^{-\beta^2s/65536}\right\}.
\end{equation}
The hard displacement and instantaneous covariance bounds of
that proposition are unchanged.
\end{lemma}

\begin{proof}
Use exactly the posterior process of
Proposition~\ref{UB-prop:attempt}, with
$\varepsilon=\beta/256$ and stopping time $\tau\le1$.
The initial coefficient space $\R^s$, Gaussian-reference subspace
$W$, and posterior variable $Y\in W$ stay fixed during an attempt,
including across changes of the feasible face.
Only the controlled covariance is changed at a face change.
Since $x+a_t/\varepsilon$ stays in the initial cube face,
\begin{equation}\label{UB-eq:posterior-path-energy}
 |a_t|^2\le\varepsilon^2s\qquad(0\le t\le\tau).
\end{equation}
The posterior density on $W$ is a Gaussian with quadratic
precision $I_W+B_t\succeq I_W$, restricted to the fixed convex
set $rD\cap W$ and tilted by a linear function.
The Brascamp--Lieb variance inequality~\cite{BrascampLieb1976}
therefore gives the Poincar\'e inequality
\[
 \operatorname{Var}_{\nu_t}f
 \le\mathbb E_{\nu_t}|\nabla_W f|^2.
\]
Convex-boundary approximation gives the same statement for the
possibly nonsmooth restriction used here.

The controlled posterior identity following
\eqref{UB-post-2.10} is
\[
 d\nu_t(f)=\sum_j
 \left\langle\operatorname{Cov}_{\nu_t}(Y,f),
       M_j\,dW_t^{(j)}\right\rangle.
\]
It holds for a fixed test $f$ of polynomial growth and for the
adaptively selected matrices $M_j$: their quadratic covariance
is $Q_t=\sum_jM_jM_j^T\preceq4P_W$, and the drift terms cancel
by the displayed posterior equations.
Apply the identity to $f(Y)=|Y|^2$ and write
\[
 S_t=\nu_t(|Y|^2)=\tr\Sigma_t+|a_t|^2,
 \qquad z_t=\operatorname{Cov}_{\nu_t}(Y,|Y|^2).
\]
This is a bounded martingale, since
$0\le S_t\le(1+\varepsilon^2)s$.
The Poincar\'e inequality and covariance Cauchy--Schwarz yield
\[
 \operatorname{Var}_{\nu_t}|Y|^2\le4S_t\le8s,
 \qquad |z_t|^2
 \le\|\Sigma_t\|_{\op}\operatorname{Var}_{\nu_t}|Y|^2\le8s.
\]
Consequently
\begin{equation}\label{UB-eq:posterior-second-moment-bracket}
 d\langle S\rangle_t=z_t^TQ_tz_t\,dt\le32s\,dt.
\end{equation}
At a deficit failure,
$D_\tau=s-\tr\Sigma_\tau=\beta s/16$.
Since $D_0\le\beta s/1024$, \eqref{UB-eq:posterior-path-energy}
implies
\[
 S_\tau-S_0
 =D_0-D_\tau+|a_\tau|^2
 \le-\beta s/32.
\]
The exponential inequality for a continuous martingale with
quadratic variation bounded by $32s$ therefore gives failure
probability at most $e^{-\beta^2s/65536}$.

For a clock failure, consider the energy martingale
\[
 E_t=|a_t|^2-\int_0^t\tr U_u\,du,
 \qquad
 d\langle E\rangle_t=4a_t^TU_ta_t\,dt
                    \le2\varepsilon^2s\,dt.
\]
Here $\|U_t\|_{\op}\le1/2$ is retained by the smooth covariance
selection. If time one is reached before either other stopping
event, \eqref{UB-post-2.8} holds throughout and gives
\[
 E_1\le\varepsilon^2s-\beta^2s/128
      \le-\beta^2s/256.
\]
The same continuous-martingale inequality now bounds this
probability by $e^{-\beta^2s/4}$.
The two failure events exhaust failure of the attempt.
Combining their bounds with the previously proved $1/32$
estimate proves \eqref{UB-eq:attempt-exponential-success}.
All stochastic calculations use one fixed posterior test during
the attempt; neither a coordinate deletion nor a posterior reset
is performed at a change of face.
\end{proof}

\subsection{A local complete-information consequence of Gaussian comparison}
For a positive definite matrix $M$, let
\[
 T_M(Z)=D\log(M)[Z]
       =\int_0^\infty(M+tI)^{-1}Z(M+tI)^{-1}\,dt,
 \qquad
 \Omega_M(B)=\int_0^1M^tBM^{1-t}\,dt.
\]
On the Hilbert space of Hermitian matrices with the trace inner
product these are inverse positive operators, as diagonalization
of $M$ shows. Write
\[
 H_\mu(F)=\mathbb E_\mu\tr(F\log F)
                 -\tr\bigl((\mathbb E_\mu F)\log(\mathbb E_\mu F)\bigr).
\]
The convention is $0\log0=0$. The following argument is included
locally so the complete-information conclusion of the weighted-box
theorem does not require an unpublished companion result.

\begin{lemma}[The Gaussian first Hermite component and matrix entropy]
\label{UB-lem:gaussian-matrix-first-chaos}
For a standard Gaussian $G\in\R^d$ and a bounded measurable
positive semidefinite matrix function $f$, put
$M=\mathbb Ef(G)$ and $Z_j=\mathbb E[G_jf(G)]$.
Then, on $\supp M$,
\begin{equation}\label{UB-eq:gaussian-matrix-first-chaos}
 \sum_j\tr\bigl(Z_jT_M(Z_j)\bigr)\le2H_\gamma(f).
\end{equation}
Every finite matrix size is allowed.
\end{lemma}

\begin{proof}
First, $(A,Z)\mapsto\tr(ZT_A(Z))$ is jointly convex.
Indeed, Lieb's concavity theorem~\cite{Lieb} makes
\[
 A\longmapsto\tr(B\Omega_A(B))
      =\int_0^1\tr(BA^tBA^{1-t})\,dt
\]
concave for every fixed Hermitian $B$, and
\[
 \tr(ZT_A(Z))=
 \sup_{B=B^*}\{2\tr(BZ)-\tr(B\Omega_A(B))\}.
\]

Suppose first that $f$ is smooth with bounded derivatives and
$\eta I\preceq f\preceq LI$ for $\eta>0$.
Let $P_t$ be the Ornstein--Uhlenbeck semigroup with generator
$\Delta-x\cdot\nabla$, and define
\[
 \mathcal I(f)=\sum_j\mathbb E_\gamma
       \tr\bigl((\partial_jf)T_f(\partial_jf)\bigr).
\]
The gradient identity
$\partial_jP_tf=e^{-t}P_t(\partial_jf)$ and the joint convexity
just proved give $\mathcal I(P_tf)\le e^{-2t}\mathcal I(f)$.
Gaussian integration by parts gives
\[
 \frac d{dt}H_\gamma(P_tf)=-\mathcal I(P_tf).
\]
Since $P_tf\to M$ in $L^2$ and stays between $\eta I$ and $LI$,
its entropy tends to zero. Integration gives
$H_\gamma(f)\le\mathcal I(f)/2$; applying this to $P_tf$ yields
\begin{equation}\label{UB-eq:gaussian-matrix-entropy-decay}
 H_\gamma(P_tf)\le e^{-2t}H_\gamma(f).
\end{equation}

The Hermite expansion is
\[
 P_tf-M=e^{-t}\sum_jG_jZ_j+R_t,
 \qquad\|R_t\|_{L^2(\gamma;\mathrm{HS})}=O(e^{-2t}).
\]
Fix $s\ge\tfrac12\log3$.
Gaussian hypercontractivity~\cite{GrossLogSobolev}, applied to
the finitely many matrix entries, gives
$\|P_sR_{t-s}\|_{L^4}=O(e^{-2t})$.
Hence $\|P_tf-M\|_{L^4}=O(e^{-t})$.
On the matrix interval $[\eta I,LI]$, the third derivative of
$A\mapsto\tr(A\log A)$ is bounded. Its Taylor expansion at $M$
therefore has integrated remainder $O(e^{-3t})$.
The linear term integrates to zero and the Hessian is $T_M$,
so
\[
 \lim_{t\to\infty}e^{2t}H_\gamma(P_tf)
      =\frac12\sum_j\tr(Z_jT_M(Z_j)).
\]
Together with \eqref{UB-eq:gaussian-matrix-entropy-decay}, this
proves \eqref{UB-eq:gaussian-matrix-first-chaos}.

For bounded measurable $f\succeq\eta I$, apply the proved case
to $P_sf$ and let $s\downarrow0$; the first Hermite coefficients
are $e^{-s}Z_j$, and the entropy converges by bounded
approximation. For a positive semidefinite $f$, first compress
to $\supp M$. Positivity implies $f(G)v=0$ almost surely for
every $v\in\ker M$, so this loses no terms. On the remaining
space $M>0$; apply the result to $f+\eta I$ and let
$\eta\downarrow0$. Continuity of the finite-dimensional
matrix entropy and of $T_{M+\eta I}$ proves the assertion.
\end{proof}

\begin{lemma}[Sharp binary matrix entropy bound]\label{UB-lem:binary-weight}
For $0<p<1$, let $q=1-p$ and define
\[
 K_2(p)=\max\left\{\frac pq\log\frac1p,
                    \frac qp\log\frac1q\right\}.
\]
For positive semidefinite $A_+,A_-$ set $M=pA_++qA_-$ and
$Z=2pq(A_+-A_-)$. On the support of $M$,
\begin{equation}\label{UB-eq:binary-bias-weight}
 p\tr(A_+\log A_+)+q\tr(A_-\log A_-)-\tr(M\log M)
       \le\frac{K_2(p)}{4pq}\tr(ZT_M(Z)).
\end{equation}
The factor $K_2(p)$ is optimal, with $K_2(1/2)=\log 2$.
\end{lemma}
\begin{proof}
Compress to $M>0$. On Hilbert--Schmidt space use
$C_s(A)W=(1-s)AW+sWA$. Integration on the matrix units in an
eigenbasis of $A>0$ gives $T_A=\int_0^1 C_s(A)^{-1}\,ds$.
In particular $T_A$ decreases in the positive semidefinite order.

Let $D=A_+-A_-$ and replace $A_+,A_-$ on the left by $M+tqD,M-tpD$.
The value and first derivative vanish at $t=0$. For each $s$, put
$C=C_s(M)$, $B=C^{-1/2}C_s(D)C^{-1/2}$ and $W=C^{-1/2}D$.
The constraints $M+qD,M-pD\succeq0$ place the spectrum of $B$
in $[-1/q,1/p]$. The second derivative divided by $pq$ is
\[
 \int_0^1\left\langle W,
       \left[q(I+tqB)^{-1}+p(I-tpB)^{-1}\right]W
              \right\rangle_{\rm HS}\,ds.
\]
Integrating in $t$ with weight $1-t$ multiplies each spectral
component of the squared norm of $W$ by
\[
 k(x)=\int_0^1(1-t)\left[\frac q{1+tqx}
                                +\frac p{1-tpx}\right]dt .
\]
This function is convex on the spectral interval and has endpoint
values $(q/p)\log(1/q)$ and $(p/q)\log(1/p)$, respectively.
The weighted reciprocals stay bounded at the endpoints, so the
integrals extend there by continuity. The maximum is $K_2(p)$.
Now use $\int_0^1\|W\|_{\rm HS}^2\,ds=\tr(DT_M(D))$ and $Z=2pqD$.
Taking one scalar input zero and the other positive realizes each
endpoint.
\end{proof}

\begin{lemma}[Centered Gaussian signs have complete information]
\label{UB-lem:gaussian-complete-binary}
\label{UB-prop:centered-gaussian-complete}
Let $\mu$ be a centered law of signs $\varepsilon\in\{-1,1\}^N$
with $\varepsilon\cx\sigma G_N$, and put $c=1/(2\sigma^2\log 2)$.
For every positive semidefinite matrix function $F$ on its
support,
\begin{equation}\label{UB-eq:centered-complete-entropy}
 H_\mu(F)\ge c\sum_j
 H_{u_2}\bigl(\mathbb E[F\mid\varepsilon_j]\bigr),
 \qquad u_2=(1/2,1/2).
\end{equation}
Equivalently, for every Hermitian $H$ and positive definite
matrix pairs $F_j(-1),F_j(1)$,
\begin{equation}\label{UB-eq:centered-complete-matrix}
 \mathbb E_\mu\tr\exp\left(H+c\sum_j\log F_j(\varepsilon_j)\right)
 \le\tr\exp\left(H+c\sum_j
             \log\frac{F_j(-1)+F_j(1)}2\right).
\end{equation}
These comparisons hold on the same law in every matrix size,
with no defect. They imply complete relative-entropy and
quantum-information comparisons for the actual quantum marginal.
In particular $c\sum_jI(\varepsilon_j:Q)\le I(\varepsilon:Q)$
for every finite quantum encoding.
\end{lemma}

\begin{proof}
By Strassen's martingale characterization of convex order
\cite{Strassen}, couple $\varepsilon$ with standard $G$ so that
$\mathbb E[G\mid\varepsilon]=\varepsilon/\sigma$.
Put $f(G)=\mathbb E[F(\varepsilon)\mid G]$,
$M=\mathbb E_\mu F$, and $Z_j=\mathbb E_\mu[\varepsilon_jF]$.
Then $\mathbb Ef=M$, $\mathbb E[G_jf]=Z_j/\sigma$, and
convexity of $\tr(A\log A)$ gives $H_\gamma(f)\le H_\mu(F)$.
Lemma~\ref{UB-lem:gaussian-matrix-first-chaos} implies
\begin{equation}\label{UB-eq:centered-bkm-mean}
 \sum_j\tr(Z_jT_M(Z_j))\le2\sigma^2H_\mu(F).
\end{equation}

Lemma~\ref{UB-lem:binary-weight} at $p=1/2$ gives, for $-M\preceq Z\preceq M$,
\begin{equation}\label{UB-eq:binary-matrix-entropy-upper}
 \frac12\tr\bigl((M+Z)\log(M+Z)+(M-Z)\log(M-Z)\bigr)
       -\tr(M\log M)\le(\log 2)\tr(ZT_M(Z)).
\end{equation}
Centered signs have uniform marginals, and
$\mathbb E[F\mid\varepsilon_j=\pm1]=M\pm Z_j$.
Apply \eqref{UB-eq:binary-matrix-entropy-upper} and sum
\eqref{UB-eq:centered-bkm-mean} to obtain
\eqref{UB-eq:centered-complete-entropy}.

For completeness, the entropy-to-matrix implication is finite
dimensional. For a Hermitian matrix function $B_x$, Gibbs'
variational formula expresses
$\log\mathbb E_\mu\tr e^{B_x}$ as the supremum of
\[
 \mathbb E_\mu\tr(F_xB_x)-\mathbb E_\mu\tr(F_x\log F_x)
 \quad\text{over }F_x\succeq0,\quad
                 \mathbb E_\mu\tr F_x=1.
\]
Take $B_x=H+c\sum_j\log F_j(x_j)$ and use
\eqref{UB-eq:centered-complete-entropy}. For each coordinate,
joint convexity of generalized quantum relative entropy gives,
with $M=\mathbb EF_x$ and $G_j=\mathbb E[F_x\mid x_j]$,
\[
 \mathbb E_{u_2}\tr(G_j\log F_j)
       -H_{u_2}(G_j)
 \le\tr\bigl(M\log\mathbb E_{u_2}F_j\bigr).
\]
The remaining supremum over $M\succeq0$, $\tr M=1$, is exactly
the logarithm of the right side of
\eqref{UB-eq:centered-complete-matrix}.
Conversely, given a matrix test $F$ of normalized mean $M$,
use $H=\log M-c\sum_j\log\mathbb E_{u_2}F_j$ in the matrix
comparison and Gibbs' inequality, then choose
$F_j=\mathbb E[F\mid\varepsilon_j]$.
Regularization gives \eqref{UB-eq:centered-complete-entropy}.
The same equivalence holds with arbitrary coordinate reference
marginals in place of $u_2$.

Finally, for a supported classical--quantum state
$\rho_{\varepsilon Q}=\sum_x|x\rangle\langle x|\otimes\rho_x$,
put $F(x)=\rho_x/\mu(x)$. Then $M=\rho_Q=\sum_x\rho_x$ and
$H_\mu(F)=D(\rho_{\varepsilon Q}\Vert\mu\otimes\rho_Q)$;
the coordinate entropies are the corresponding marginal relative
entropies with this same actual $\rho_Q$.
This proves the complete statement and its information case.
\end{proof}

\begin{theorem}[A common law for weighted coordinate bounds]
\label{UB-thm:weighted-box-strong}
Let $A:\R^N\to\R^n$ satisfy $|A_{ij}|\le a_i$, where $a_i\ge0$,
and put $r=\rank A$ and $b_i=\sqrt i\,a_i$.
Every $x\in[0,1]^N$ admits one binary law $X$ such that
\begin{equation}\label{UB-eq:weighted-box-strong}
 \mathbb EX=x,\qquad X-x\cx C G_{J(x)},\qquad
 |(A(X-x))_i|\le Cb_i\quad(1\le i\le n).
\end{equation}
The same law satisfies
\begin{equation}\label{UB-eq:weighted-box-information}
 \HH(X)\ge\frac1{16}\sum_jh(x_j)-\log(4/3),\qquad
 \frac1{16}\sum_j I(X_j:\mathsf E)
 \le I(X:\mathsf E)+\log(4/3)
\end{equation}
for every finite-dimensional quantum encoding $\mathsf E$ of $X$.
There is one $z^*$ in the initial face, common to every matrix test,
such that
\begin{equation}\label{UB-eq:weighted-box-matrix}
 \mathbb E\tr\exp\left(H+\frac1{16}\sum_j\log F_j(X_j)\right)
 \le\frac43\tr\exp\left(H+\frac1{16}\sum_j
 \log\bigl[(1-z_j^*)F_j(0)+z_j^*F_j(1)\bigr]\right)
\end{equation}
for every Hermitian $H$ and positive definite pairs
$F_j(0),F_j(1)$ of a common size.

No ordering assumption on $a$ is needed for this upper bound.
The coordinate bound holds simultaneously for every $1$-unconditional
target norm $Y$, with upper radius $C\|b\|_Y$.
When $a_1\ge\cdots\ge a_n$ and $Y$ is $1$-symmetric,
Theorem~\ref{UB-thm:boxes} identifies $\|b\|_Y$ with the optimal
body-pair radius up to universal factors.
The sign formulation follows by $X\mapsto2X-\one$ and changes
only universal constants.
\end{theorem}

\begin{proof}
Rows with $a_i=0$ are zero and can be omitted from all constraints.
The case $r=0$ has zero physical displacement. For $r>0$, first
apply Lemma~\ref{UB-lem:rank} to $A$ and the cube face. This has
zero physical cost, instantaneous covariance at most eight times
its diagonal, and leaves at most
\[
 m_*\le\min\{|J(x)|,2r\}
\]
active coordinates.

At the start of an attempt let $S$ be the active set and $s=|S|$.
Preserve the first $k_s=\min\{n,\lfloor s/4\rfloor\}$ rows of
$A$ exactly. Before half the coordinates freeze, the feasible
tangent has dimension at least
\[
 s_t-k_s\ge s_t-s/4>s_t/2.
\]
Define a symmetric convex body, possibly a cylinder, in $\R^S$ by
\begin{equation}\label{UB-eq:weighted-attempt-body}
 D_s=\left\{z:
 |(A_Sz)_i|\le4a_i\sqrt{s\log(2+i/s)}
 \text{ for every nonzero row }i\right\}.
\end{equation}
For a standard Gaussian $G_S$, the variance of $(A_SG_S)_i$ is
at most $s a_i^2$. The failure probability of its displayed slab
is therefore at most
\[
 p_i\le2(2+i/s)^{-8}\le1/128.
\]
The Gaussian rectangular correlation inequality of
\v{S}id\'ak~\cite{Sidak1967} gives
$\gamma_S(D_s)\ge\prod_i(1-p_i)$, without an independence
assumption on the row evaluations. Since
$-\log(1-u)\le2u$ for $0\le u\le1/2$,
\begin{equation}\label{UB-eq:weighted-gaussian-mass}
 \begin{aligned}
 -\log\gamma_S(D_s)
 &\le4\sum_{i\ge1}(2+i/s)^{-8}\\
 &\le4s\int_0^\infty(2+t)^{-8}\,dt=s/224.
 \end{aligned}
\end{equation}
Proposition~\ref{UB-prop:attempt} now applies with
$W=\R^S$, $\beta=1/2$ and $\alpha=1/224$.
It gives a universal $B$ such that each stopped attempt has
\begin{equation}\label{UB-eq:weighted-attempt-cost}
 |\Delta_i|\le B a_i\sqrt{s\log(2+i/s)},\qquad
 d\langle Z\rangle\preceq16\operatorname{diag}
                   (d\langle Z\rangle),
\end{equation}
while its protected rows have displacement zero.
At least half the active coordinates freeze with probability
at least $31/32$. These are unselected assertions from every
starting point, so the attempts concatenate as one martingale.

Use the dyadic phases
$s_j=\lfloor2^{-j}m_*\rfloor$, with a final threshold zero,
and let $N_j$ count the attempts started with active count in
$(s_{j+1},s_j]$. Each successful attempt leaves its phase. Hence,
conditionally on the past,
\begin{equation}\label{UB-eq:weighted-geometric}
 \Pr(N_j>t)\le32^{-t}\qquad(t=0,1,2,\ldots).
\end{equation}
A row $i$ can move only when $\lfloor s/4\rfloor<i$, which
implies $s<4i+4\le8i$. The phase threshold then satisfies
$s_j<2s\le16i$. The function
$s\mapsto s\log(2+i/s)$ is increasing, because its derivative
is $\log(2+i/s)-(i/s)/(2+i/s)>0$.
Thus the total cost of phase $j$ in row $i$ is at most
\[
 B a_iN_j\sqrt{s_j\log(2+i/s_j)}.
\]
The dyadic scale sum obeys
\begin{equation}\label{UB-eq:weighted-release-sum}
 \sum_{j:\,s_j\le16i}
       \sqrt{s_j\log(2+i/s_j)}\le C\sqrt i.
\end{equation}
To see this, the bounded number of scales between $i$ and $16i$
contribute $O(\sqrt i)$. Below $i$, grouping the thresholds in
$(2^{-h-1}i,2^{-h}i]$ gives at most a universal multiple of
$\sqrt i\,2^{-h/2}\sqrt{h+1}$ per group. The resulting series
converges; integer floors change the multiplicity by a universal
factor. Therefore every complete terminal path satisfies
\begin{equation}\label{UB-eq:weighted-path-bound}
 \max_{i:a_i>0}
 \frac{|(A(Z_{\rm term}-x))_i|}{\sqrt i\,a_i}
 \le C\max_jN_j.
\end{equation}

We now control all retry counts by a universal constant with
fixed joint probability. In this application $\beta=1/2$ is
fixed. Let $c=1/65536$ and choose a sufficiently large universal
threshold $s_*=\lceil16/(c\beta^2)\rceil$.
Before the first failed attempt among phases with $s_j>s_*$,
each visited phase contains at most one attempt. Its actual
starting count is $s>s_{j+1}=\lfloor s_j/2\rfloor$, hence
$s>s_j/2$. Lemma~\ref{UB-lem:attempt-exponential-success} and
a first-failure union bound give
\[
 \Pr\{\text{some failure in a phase with }s_j>s_*\}
 \le\sum_{j:\,s_j>s_*}2e^{-c\beta^2s_j/2}
 \le2\sum_{h\ge0}e^{-c\beta^2 2^hs_*/2}<\frac1{16}.
\]
The last comparison uses the fact that consecutive dyadic
thresholds increase by a factor at least two when read backwards.
There are at most $J_*\le1+\log_2s_*$ remaining phases.
Choose a universal integer $N_*$ with
$J_*32^{-N_*}\le1/16$. The original geometric estimate
\eqref{UB-eq:weighted-geometric} implies
\[
 \Pr\{N_j>N_*\text{ for some phase with }s_j\le s_*\}
 \le\frac1{16}.
\]
It follows that $\max_jN_j\le\max\{1,N_*\}$ with probability
at least $7/8$, independently of $r,n,N$. In view of
\eqref{UB-eq:weighted-path-bound}, the unselected terminal law
therefore lies in $C\prod_i[-b_i,b_i]$ with that probability.
The bound holds uniformly in the starting point and face;
smaller initial active counts are handled by allowing empty
initial phases.

The instantaneous covariance bound in
\eqref{UB-eq:weighted-attempt-cost} holds for the entire path,
including rank reduction. Lemma~\ref{UB-lem:tests} gives all
coefficient Gaussian and matrix tests with exponent $1/16$.
Apply Theorem~\ref{UB-thm:repair} once, using the last displayed
symmetric convex coordinate box as the good set. This changes
its centered radius by at most a universal factor and yields
\eqref{UB-eq:weighted-box-strong}--\eqref{UB-eq:weighted-box-matrix}.
There is one terminal selection and repair for all rows and
all target norms. Coordinatewise domination implies the stated
conclusion for every $1$-unconditional norm.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
 \node[anchor=west,font=\bfseries,text=Ink] at (0,5.55)
  {A row is charged only after its release scale};
 \draw[->,Ink,thick] (0,4.55)--(12.1,4.55);
 \foreach \x/\lab in {1/{16i},4.25/{i},7.5/{i/4},10.75/{i/16}}{
  \draw[Ink] (\x,4.45)--(\x,4.65);
  \node[above] at (\x,4.7) {$s_j=\lab$};}
 \node[text=Teal] at (6.05,3.7)
  {$\displaystyle
    |\Delta_i^{(j)}|
    \le B a_iN_j\sqrt{s_j\log(2+i/s_j)}$};
 \node[draw=Teal,rounded corners,fill=Pale,align=center,
  text width=5.4cm,minimum height=2.6cm,inner sep=7pt] at (2.9,1.5)
  {$\displaystyle
   \sum_{s_j\le16i}\sqrt{s_j\log(2+i/s_j)}
       \le C\sqrt i$\\[4pt]
   Summable costs after release};
 \node[draw=Blue,rounded corners,fill=Pale,align=center,
  text width=5.4cm,minimum height=2.6cm,inner sep=7pt] at (9.05,1.5)
  {$\displaystyle\Pr(N_j>t)\le32^{-t}$\\[4pt]
   $\Pr(\text{first failure at }s)\le2e^{-cs}$\\[5pt]
   Large phases: first try\\
   Small phases: bounded retries};
\end{tikzpicture}
\caption{Exact preservation of early rows removes all larger
active-count scales from a row's error. The geometric retry counts
are controlled jointly once at the end. Exponential success at
large active counts removes the loss in the number of phases.}
\label{UB-fig:weighted-box-strong}
\end{figure}

\begin{corollary}[Binary face constraints]
\label{UB-cor:weighted-box-constrained}
Let a binary polytope satisfy \eqref{UB-eq:face} with fraction
$0<\beta_0\le1$, let $x$ lie in its face $F$, and suppose
$|A_{ij}|\le a_i$. Put $r=\rank(A|H_F)$.
There is one prescribed-mean vertex law with
\[
 |(A(X-x))_i|
 \le C e^{C/\beta_0}\sqrt i\,a_i,
 \qquad X-x\cx C\beta_0^{-1/2}G_{H_F}.
\]
The information coefficient is $\beta_0/16$, with additive defect
$\log(4/3)$, and the source-relative matrix comparison has
exponent $\beta_0/16$ and factor $4/3$.
For matroid bases the coefficient is $1/32$, with universal
physical and Gaussian constants. The coordinate bounds remain
simultaneous for every $1$-unconditional target norm.
If $A|H_F=0$, both the physical error and the additive
information losses can be zero.
\end{corollary}

\begin{proof}
Rank reduction leaves at most
$m_*\le\min\{|J(F)|,\lceil2r/\beta_0\rceil\}$ active coordinates,
at zero physical cost and covariance factor $8/\beta_0$.
At active count $s$, preserve the first
$\min\{n,\lfloor\beta_0s/4\rfloor\}$ rows. Before half the
coordinates freeze, the remaining tangent has dimension at least
\[
 \beta_0s_t-\beta_0s/4>\beta_0s_t/2.
\]
Use the same $D_s$ and Gaussian mass estimate
\eqref{UB-eq:weighted-gaussian-mass}. Proposition~\ref{UB-prop:attempt}
applies with $\beta=\beta_0/2$, has covariance factor
$16/\beta_0$, success probability $31/32$, and physical constant
$Ce^{C/\beta_0}$. A row can move only at $s<8i/\beta_0$.
The scale sum in \eqref{UB-eq:weighted-release-sum} is now at most
$C\sqrt{i/\beta_0}$, whose extra factor is absorbed into
$Ce^{C/\beta_0}$. Apply the exponential attempt estimate with
$\beta=\beta_0/2$ and choose $s_*=O(\beta_0^{-2})$.
The first-failure union over larger phases has probability at
most $1/16$. There are $O(1+\log(2/\beta_0))$ smaller phases,
so their maximum retry count is
$O(1+\log(2+\log(2/\beta_0)))$ with probability at least $15/16$.
This factor is also absorbed into $Ce^{C/\beta_0}$.
One terminal repair proves the asserted bounds.
Lemma~\ref{UB-lem:tests} gives exponent
$\beta_0/16$ from the full-path covariance factor. For a matroid
base, use $\beta_0=1/2$.
\end{proof}

\begin{corollary}[Gaussian hard laws do not force a small ellipsoid]
\label{UB-cor:strong-law-no-factorization}
There are source bodies $C_{a^{(n)}}\subset\R^n$ for which every finite
input admits one coefficient-$O(1)$-Gaussian prescribed-mean law
with hard cube radius $O(1)$, whereas
\[
 \gamma_2(C_{a^{(n)}},B_\infty^n)\asymp\sqrt{\log(n+1)},
 \qquad \operatorname{vb}(C_{a^{(n)}},B_\infty^n)\asymp1.
\]
The same laws can satisfy the complete information and matrix
comparisons of Corollary~\ref{UB-cor:weighted-box-complete}, with
the actual prescribed marginals and no defect.
\end{corollary}

\begin{proof}
Take $a_i^{(n)}=i^{-1/2}$ and
$C_{a^{(n)}}=\prod_{i=1}^n[-i^{-1/2},i^{-1/2}]$.
Then $b_i=1$, so Theorem~\ref{UB-thm:boxes} gives the constant
full-balancing radius, and Corollary~\ref{UB-cor:weighted-box-complete}
gives the law uniformly over all finite input lengths.
Proposition~\ref{UB-prop:box-factorization} gives
$\gamma_2(C_{a^{(n)}},B_\infty^n)=
(\sum_{i=1}^ni^{-1})^{1/2}$.
Since $\sqrt{\log n}$ tends to infinity, the hard
radius and a universal coefficient Gaussian constant cannot
control $\gamma_2$ within a universal factor.
\end{proof}

\begin{corollary}[Centered signs and classical information]
\label{UB-cor:centered-classical-information}
Let $\varepsilon\in\{-1,1\}^N$ have mean zero and satisfy
\[
 \mathbb E e^{\langle w,\varepsilon\rangle}
 \le e^{\sigma^2\|w\|_2^2/2}\qquad(w\in\R^N).
\]
Set $c=(2\sigma^2\log2)^{-1}$. For every classical channel $Q$
from $\varepsilon$,
\begin{equation}\label{UB-eq:centered-classical-information}
 c\sum_j I(\varepsilon_j:Q)\le I(\varepsilon:Q),
 \qquad \HH(\varepsilon)\ge cN\log2.
\end{equation}
Equivalently, for all positive scalar functions $f_j$ on
$\{-1,1\}$,
\begin{equation}\label{UB-eq:centered-classical-product}
 \mathbb E\prod_j f_j(\varepsilon_j)^c
 \le\prod_j\left(\frac{f_j(-1)+f_j(1)}2\right)^c.
\end{equation}
In particular, the centered weighted-box law of
Theorem~\ref{UB-thm:weighted-box-strong} has a universal positive
classical information coefficient with no additive defect, on
the same law as its complete quantum and matrix comparisons.
Thus the classical conclusion needs only the scalar moment bound.
Under Gaussian convex order, Lemma~\ref{UB-lem:gaussian-complete-binary}
gives the same coefficient for matrix tests.
Conversely, \eqref{UB-eq:centered-classical-product} implies the
Gaussian moment generating bound with $\sigma^2=1/c$.
\end{corollary}

\begin{proof}
Write $\mu$ for the sign law. For any probability $\nu$ supported
on $\supp\mu$, put $m=\mathbb E_\nu\varepsilon$.
The variational formula for relative entropy and the moment
generating bound imply
\[
 D(\nu\Vert\mu)
 \ge\sup_w\{\langle w,m\rangle-\sigma^2\|w\|_2^2/2\}
 =\frac{\|m\|_2^2}{2\sigma^2}.
\]
Every marginal $\mu_j$ is uniform. For $|u|\le1$,
\[
 \frac{1+u}{2}\log(1+u)+\frac{1-u}{2}\log(1-u)
 =\sum_{k\ge1}\frac{u^{2k}}{2k(2k-1)}
 \le(\log2)u^2.
\]
Consequently
\[
 c\sum_jD(\nu_j\Vert\mu_j)
 \le\frac{\|m\|_2^2}{2\sigma^2}
 \le D(\nu\Vert\mu).
\]
Average this inequality over the posterior laws of
$\varepsilon$ conditioned on $Q$. Taking $Q=\varepsilon$
gives the entropy bound. The product comparison follows by
relative-entropy duality: for $f_j>0$,
\begin{align*}
 \log\mathbb E_\mu e^{c\sum_j\log f_j(\varepsilon_j)}
 &=\sup_\nu\left\{c\sum_j\mathbb E_{\nu_j}\log f_j
                        -D(\nu\Vert\mu)\right\}\\
 &\le c\sum_j\sup_{\nu_j}
       \{\mathbb E_{\nu_j}\log f_j-D(\nu_j\Vert\mu_j)\}\\
 &=c\sum_j\log\mathbb E_{\mu_j}f_j.
\end{align*}
Gaussian convex order in the centered sign formulation of
Theorem~\ref{UB-thm:weighted-box-strong} supplies its moment
generating bound with universal $\sigma$.
For the converse, substitute $f_j(u)=\exp(w_ju/c)$ in
\eqref{UB-eq:centered-classical-product} and use
$\log\cosh t\le t^2/2$.
\end{proof}

\begin{corollary}[A prescribed-mean law with complete information]
\label{UB-cor:weighted-box-complete}
\label{UB-cor:weighted-box-classical}
Under the hypotheses of Theorem~\ref{UB-thm:weighted-box-strong},
every $x\in[0,1]^N$ admits one binary law $\mu$ of $X$ with
\[
 \mathbb EX=x,\qquad X-x\cx C G_{J(x)},\qquad
 |(A(X-x))_i|\le C\sqrt i\,a_i.
\]
There is a universal $c>0$ such that this same law satisfies,
in every finite matrix size,
\begin{equation}\label{UB-eq:weighted-box-complete-entropy}
 H_\mu(F)\ge c\sum_j
 H_{\mu_j}\bigl(\mathbb E[F\mid X_j]\bigr)
 \qquad(F\succeq0),
 \quad \mu_j=\operatorname{Bernoulli}(x_j),
\end{equation}
and equivalently
\begin{equation}\label{UB-eq:weighted-box-complete-matrix}
 \mathbb E\tr\exp\left(H+c\sum_j\log F_j(X_j)\right)
 \le\tr\exp\left(H+c\sum_j
       \log\bigl[(1-x_j)F_j(0)+x_jF_j(1)\bigr]\right)
\end{equation}
for every Hermitian $H$ and all positive definite matrix pairs.
All tests may be chosen after the law.
For every supported classical--quantum state these are complete
relative-entropy inequalities with its actual quantum marginal.
In particular, for every finite quantum encoding $Q$ of $X$,
\[
 c\sum_jI(X_j:Q)\le I(X:Q),\qquad
 \HH(X)\ge c\sum_jh(x_j).
\]
There is no additive or multiplicative defect.
All hard bounds hold simultaneously for every $1$-unconditional
target norm, with radius $C\|b\|_Y$; for decreasing $a$ and
$1$-symmetric $Y$ this is the full-balancing scale from
Theorem~\ref{UB-thm:boxes}.
\end{corollary}

\begin{proof}
Every restriction of the input has a centered law from
Theorem~\ref{UB-thm:weighted-box-strong} with the same constants.
Convert each centered binary law to a sign law $U^J$ and choose
one universal $\sigma$ with $U^J\cx\sigma G_J$ for every
restriction. Lemma~\ref{UB-lem:gaussian-complete-binary} gives
complete matrix comparison at $c=1/(2\sigma^2\log 2)$ on each of
these same laws.

Use the dyadic construction of
Theorem~\ref{UB-thm:center-law-extension}. At denominator $2^j$,
it adds $2^{-j}U^J$ on the coordinates with odd numerators.
The hard coordinate costs sum as $\sum_j2^{-j}\le1$.
Conditional Gaussian comparisons compose with squared scales,
$\sum_j4^{-j}\le1/3$, as in that theorem, so the asserted
hard and Gaussian constants remain universal.
For fixed positive matrix pairs put
$M_j(t)=(1-t)F_j(0)+tF_j(1)$. At every dyadic step of size
$\delta$, the two matrices $M_j(z_j-\delta)$ and
$M_j(z_j+\delta)$ average to $M_j(z_j)$.
Lemma~\ref{UB-lem:gaussian-complete-binary}, with the unchanged
coordinate logarithms absorbed into $H$, therefore makes
\[
 \Phi(z)=\tr\exp\left(H+c\sum_j\log M_j(z_j)\right)
\]
a supermartingale. Iteration gives
\eqref{UB-eq:weighted-box-complete-matrix} with the actual
initial mean $x$.

Approximate real means by dyadic points in their initial face
and take a convergent subsequence of laws on its finite vertex
set. Means, the closed hard bounds, Gaussian comparisons, and
all matrix comparisons pass to the same limit. The entropy and
quantum conclusions follow from the local finite-dimensional
matrix--entropy equivalence proved in
Lemma~\ref{UB-lem:gaussian-complete-binary}, which applies to
the actual coordinate marginals. No choice of test enters the
construction or its limiting subsequence.
\end{proof}

\subsection{Complete information inside integral base polytopes}
The nearest-integer-cell argument for Theorem~\ref{UB-thm:full}
has the following precise form. We give the details because its
closure under dyadic scaling is needed for complete information
at arbitrary means.

\begin{lemma}[Nearest integer cells are matroid base polytopes]
\label{UB-lem:integral-base-cell}
Let $f:2^E\to\mathbb Z$ be submodular with $f(\varnothing)=0$,
and suppose its base polytope
\[
 B(f)=\{z\in\R^E:z(S)\le f(S)\ (S\subseteq E),\quad
                         z(E)=f(E)\}
\]
is nonempty. For $y\in B(f)$ put $a=\lfloor y\rfloor$ and
$J=\{i:y_i\notin\mathbb Z\}$. Then
\[
 \bigl(B(f)\cap[a,a+\one_J]\bigr)-a=B(r)
\]
for an integer matroid rank function $r$, with loops outside $J$.
In particular every vertex of the cell is integral.
\end{lemma}

\begin{proof}
Set $g(S)=f(S)-a(S)$ and
\[
 g_0(S)=\min_{U\supseteq S}g(U),\qquad
 q(S)=|S\cap J|,\qquad
 r(S)=\min_{U\subseteq S}\{g_0(U)+q(S\setminus U)\}.
\]
The feasible point $y-a\ge0$ implies $g(S)\ge0$ for every $S$.
Thus $g_0$ is normalized, nonnegative, integer and monotone.
If $U\supseteq S$ and $V\supseteq T$ attain the two minima,
submodularity of $g$ gives
\[
 g_0(S)+g_0(T)=g(U)+g(V)
 \ge g(U\cup V)+g(U\cap V)
 \ge g_0(S\cup T)+g_0(S\cap T).
\]
For nonnegative $z$, the constraints $z(S)\le g(S)$ are
equivalent to $z(S)\le g_0(S)$: use $z(S)\le z(U)$ for
$U\supseteq S$, and then take the minimum.

The function $r$ is normalized, nonnegative and integer.
For $S\subseteq T$ and $U\subseteq T$,
$g_0(U)\ge g_0(U\cap S)$ and
$q(T\setminus U)\ge q(S\setminus U)$, which prove monotonicity.
For minimizers $U\subseteq S$ and $V\subseteq T$, use
submodularity of $g_0$ and the modular identity
\[
 q(S\setminus U)+q(T\setminus V)
 =q((S\cup T)\setminus(U\cup V))
  +q((S\cap T)\setminus(U\cap V))
\]
to prove submodularity of $r$. Also
$r(\{i\})\le q(\{i\})\le1$. These are the rank axioms
for a matroid, with loops outside $J$.

For $z\ge0$, the constraints $z(S)\le g_0(S)$ together with
$z_i\le\one_J(i)$ are equivalent to $z(S)\le r(S)$.
For one direction split $S=U\cup(S\setminus U)$ and minimize
over $U$. For the reverse use $r(S)\le g_0(S)$ and the
singleton constraints. Since $y-a$ satisfies these inequalities
and has total $g(E)$, while $r(E)\le g_0(E)=g(E)$, feasibility
forces $r(E)=g(E)$. Monotonicity of $r$ also implies
$z_i=r(E)-z(E\setminus\{i\})\ge r(E)-r(E\setminus\{i\})\ge0$
for every $z\in B(r)$, so nonnegativity is already implied by
the base constraints. This proves the asserted equality of cells.

For clarity, integrality here follows directly from the rank
axioms. Order a linear objective as $w_1\ge\cdots\ge w_{|E|}$,
put $S_i=\{1,\ldots,i\}$, and set
$u_i=r(S_i)-r(S_{i-1})\in\{0,1\}$. Diminishing returns gives
$u(T)\le r(T)$ for every $T$, and $u(E)=r(E)$.
For every $z\ge0$ with the rank constraints and this total,
summation by parts gives
\[
 w\cdot z=w_{|E|}r(E)
       +\sum_{i<|E|}(w_i-w_{i+1})z(S_i)
 \le w_{|E|}r(E)
       +\sum_{i<|E|}(w_i-w_{i+1})r(S_i)=w\cdot u.
\]
Every objective therefore has a binary optimal point, so the
polytope is the convex hull of binary matroid bases.
\end{proof}

\begin{corollary}[One complete law for integral submodular bases]
\label{UB-cor:weighted-box-integral-base}
Let $f:2^{[N]}\to\mathbb Z$ be normalized and submodular, let
$x\in B(f)$, and let $A:\R^N\to\R^n$ satisfy $|A_{ij}|\le a_i$.
Write $\ell=\lfloor x\rfloor$, $p=x-\ell$, and let $F$ be the
minimal face containing $x$ in
$B(f)\cap[\ell,\ell+\one_{\{p_i>0\}}]$.
There is one law of an integral $X\in F$ such that
\begin{equation}\label{UB-eq:weighted-box-integral-base}
 \mathbb EX=x,\qquad X-x\cx C G_{H_F},\qquad
 |(A(X-x))_i|\le C\sqrt i\,a_i,
 \quad X_j\in\{\lfloor x_j\rfloor,\lceil x_j\rceil\}.
\end{equation}
For a universal $c>0$, this same law satisfies every complete
matrix comparison
\begin{equation}\label{UB-eq:integral-base-complete-matrix}
 \mathbb E\tr\exp\left(H+c\sum_j\log F_j(X_j)\right)
 \le\tr\exp\left(H+c\sum_j
       \log\bigl[(1-p_j)F_j(\ell_j)
                         +p_jF_j(\ell_j+1)\bigr]\right).
\end{equation}
Here $H$ is any Hermitian matrix and the $F_j$ are positive
definite matrix pairs of one arbitrary finite size, all chosen
after the law. At an initially integral coordinate only
$F_j(\ell_j)$ is used.
The complete entropy and quantum inequalities use the actual
coordinate and quantum marginals, with coefficient $c$ and no
defect. In particular
\[
 c\sum_jI(X_j:Q)\le I(X:Q),\qquad
 \HH(X)\ge c\sum_jh(p_j).
\]
The same law satisfies the hard
bounds for every $1$-unconditional target norm simultaneously.
This includes matroid base polytopes. Every constraint tight
at $x$ stays tight at every outcome.
For a dyadic $x$ of denominator $2^m$, the construction uses at
most $m$ centered constrained-law calls on matroid base cells.
\end{corollary}

\begin{proof}
First suppose that $x$ has denominator $2^m$. At stage $j$, the
current point $z$ has denominator $2^j$ and belongs to $B(f)$.
Then $y=2^{j-1}z$ belongs to the integral base polytope
$B(2^{j-1}f)$, and each coordinate of $y$ is an integer or a
half-integer. By Lemma~\ref{UB-lem:integral-base-cell}, the cell
of nearest integers to $y$, after subtracting $\lfloor y\rfloor$,
is a matroid base polytope. Its current point is $1/2$ on each
varying coordinate and zero elsewhere.

Apply Corollary~\ref{UB-cor:weighted-box-constrained} in the
minimal face of this cell, with $\beta_0=1/2$, and convert its
binary output to centered signs $U$ on the active coordinates.
For universal $R,\sigma$ this gives
\[
 |(AU)_i|\le R\sqrt i\,a_i,
 \qquad U\cx\sigma G_{H_j},
\]
where $H_j$ is the tangent of that cell face. The constants are
independent of the cell, stage, mean and input length.
Adding an independent Gaussian in the complementary coordinate
subspace gives $U\cx\sigma G_J$ on its active set $J$.
Lemma~\ref{UB-lem:gaussian-complete-binary} therefore gives
complete coefficient $c=1/(2\sigma^2\log 2)$ on this same centered law.

The chosen integer point of the cell is
$Y=\lfloor y\rfloor+(\one_J+U)/2$. Set
$z'=2^{1-j}Y$. Then
\[
 z'-z=2^{-j}U,
 \qquad \mathbb E[z'\mid z]=z,
\]
and $z'$ has denominator $2^{j-1}$ while remaining in $B(f)$.
The grids are nested, so this coarser cell lies in the original
unit cell of $x$. Initially tight inequalities stay tight:
their gaps are nonnegative random variables of conditional
mean zero. Thus every step remains in $F$, and $H_j\subseteq H_F$.
The hard costs sum as $R\sum_j2^{-j}\le R$.
Embedding each conditional Gaussian in $H_F$ and composing
convex comparisons gives
\[
 X-x\cx\sigma\Bigl(\sum_{j=1}^m4^{-j}\Bigr)^{1/2}G_{H_F}
       \cx\frac{\sigma}{\sqrt3}G_{H_F}.
\]
This proves the physical and Gaussian assertions.

For fixed positive matrix tests define on each initial unit
interval the affine interpolation
\[
 M_i(t)=(1-(t-\ell_i))F_i(\ell_i)
                          +(t-\ell_i)F_i(\ell_i+1).
\]
At an active step of size $\delta=2^{-j}$, the two arguments
$z_i\pm\delta$ stay in that interval and
$[M_i(z_i-\delta)+M_i(z_i+\delta)]/2=M_i(z_i)$.
The centered complete comparison therefore makes
$\tr\exp(H+c\sum_i\log M_i(z_i))$ a supermartingale,
with unchanged logarithms absorbed into $H$.
Iteration proves \eqref{UB-eq:integral-base-complete-matrix}.

For a real $x$, the original unit cell and its face $F$ are
convex hulls of integral vertices by
Lemma~\ref{UB-lem:integral-base-cell}. Approximate the convex
coefficients of $x$ by dyadic coefficients within $F$. These
give dyadic starting points with all initially fixed coordinates
unchanged. Each such point has its own nearest-integer cell
and minimal face contained in the original cell and $F$;
enlarge its Gaussian comparator to $G_{H_F}$ before taking
the limit. Their vertex laws have a common finite support;
compactness gives a subsequential limit. All the preceding
means, closed hard bounds, Gaussian comparisons and matrix
comparisons pass to this same limit. The local matrix--entropy
equivalence in Lemma~\ref{UB-lem:gaussian-complete-binary}
gives the complete relative-entropy and quantum conclusions
with the actual marginals.
The limiting argument is an existence assertion, rather than
an efficient exact sampler for arbitrary real means.
\end{proof}

The all-mean complete conclusion uses the closure of integral
base polytopes under the scaled nearest-integer cells above.
For general binary polytopes satisfying the face-fraction
hypothesis, Corollary~\ref{UB-cor:weighted-box-constrained}
supplies the direct law with its explicit coefficient and defect.

\subsection{Static density certificates on weighted boxes}
The following calculation gives a separate obstruction to
characterizing full balancing by one physical density with small
derivatives in every source direction. It concerns the static
quantities defined below; it places no restriction on adaptive
density constructions.

For a probability density $\rho$ supported in $[-R,R]^n$, define
its Fisher information matrix by
\[
 I_\rho=\int\frac{\nabla\rho\,\nabla\rho^T}{\rho}.
\]
The integrand is interpreted in the Sobolev sense when
$\rho=f^2$, in which case $I_\rho=4\int\nabla f\nabla f^T$.
For $C_a=\prod_i[-a_i,a_i]$, with arbitrary $a_i\ge0$, put
\[
 \mathcal F(C_a,R)=\inf_\rho\sup_{v\in C_a}
                       (v^TI_\rho v)^{1/2},\qquad
 \mathcal T(C_a,R)=\inf_\rho\sup_{v\in C_a}
                       \int|\partial_v\rho|.
\]
The infima may be taken over nonnegative smooth compactly
supported probability densities in $(-R,R)^n$.
The second expression uses the $L^1$ directional variation;
the usual probability total-variation convention has one half
of this value. Fisher and directional-variation methods for
balancing are developed in
\cite{SmirnovVershynin2026,GuoFangLu2026}.

\begin{theorem}[The density costs of an axis box]
\label{UB-thm:static-density-cost}
For every $R>0$ and $a_i\ge0$,
\begin{equation}\label{UB-eq:static-density-cost}
 \mathcal F(C_a,R)=\frac\pi R\|a\|_2,
 \qquad
 \frac{\|a\|_2}{\sqrt3 R}
 \le\mathcal T(C_a,R)
 \le\frac{\pi\|a\|_2}{R}.
\end{equation}
The Fisher infimum is attained in the class
$\rho=f^2$, $f\ge0$, $f\in H_0^1((-R,R)^n)$, $\|f\|_2=1$,
by the product cosine-square density
\begin{equation}\label{UB-eq:cosine-density}
 \rho_0(x)=R^{-n}\prod_{i=1}^n
       \cos^2\left(\frac{\pi x_i}{2R}\right)
       \ind_{\{|x_i|<R\ \forall i\}}.
\end{equation}
Thus bounded values of either static certificate require
$R\asymp\sqrt{\log n}$ on the harmonic boxes, whose
full-balancing radius into the cube is bounded.
\end{theorem}

\begin{proof}
Write $\rho=f^2$. The Dirichlet Poincar\'e inequality on
$(-R,R)$, applied on each coordinate fiber and integrated in
the remaining coordinates, yields
\[
 (I_\rho)_{ii}=4\int|\partial_i f|^2
 \ge\frac{\pi^2}{R^2}\int f^2=\frac{\pi^2}{R^2}.
\]
For independent uniform signs $\eta_i$, the vector
$(a_i\eta_i)_i$ lies in $C_a$. Averaging the quadratic form gives
\[
 \sup_{v\in C_a}v^TI_\rho v
 \ge\sum_i a_i^2(I_\rho)_{ii}
 \ge\frac{\pi^2}{R^2}\|a\|_2^2.
\]
For \eqref{UB-eq:cosine-density}, the coordinate scores are
independent and centered, with
\[
 \partial_i\log\rho_0(x)
 =-\frac\pi R\tan\left(\frac{\pi x_i}{2R}\right),
 \qquad I_{\rho_0}=\frac{\pi^2}{R^2}I.
\]
This proves equality in the Sobolev class.
Nonnegative compactly supported smooth approximation to
$\sqrt{\rho_0}$ in $H_0^1$, followed by $L^2$ normalization
and squaring, converges in each Fisher matrix entry.
In finite dimension the supremum of the quadratic form over
the compact box $C_a$ is continuous in that matrix. This proves
the stated smooth-infimum identity.

For the variation lower bound, let $S=\sum_i\eta_i c_i$.
Its moments satisfy $\mathbb ES^2=\|c\|_2^2$ and
$\mathbb ES^4\le3\|c\|_2^4$. H\"older interpolation gives
\[
 \mathbb E|S|\ge
 \frac{(\mathbb ES^2)^{3/2}}{(\mathbb ES^4)^{1/2}}
 \ge\frac1{\sqrt3}\|c\|_2.
\]
Apply this pointwise with $c_i=a_i\partial_i\rho(x)$,
integrate, and use the Euclidean triangle inequality for an
integral:
\begin{align*}
 \sup_{v\in C_a}\int|\partial_v\rho|
 &\ge\frac1{\sqrt3}
       \int\Big(\sum_i a_i^2|\partial_i\rho|^2\Big)^{1/2}\\
 &\ge\frac1{\sqrt3}
       \Big(\sum_i a_i^2\big(\int|\partial_i\rho|\big)^2\Big)^{1/2}.
\end{align*}
For every nonnegative coordinate fiber $g$ supported in
$[-R,R]$, its variation is at least $2\sup g$, while
$\int g\le2R\sup g$. Hence
$\int|g'|\ge R^{-1}\int g$, and Fubini gives
$\int|\partial_i\rho|\ge1/R$ for every $i$.
This proves the lower bound in \eqref{UB-eq:static-density-cost}.
The upper bound follows from Cauchy--Schwarz,
$\int|\partial_v\rho|\le(v^TI_\rho v)^{1/2}$,
and the smooth approximations to \eqref{UB-eq:cosine-density}.
Finally take $a_i=i^{-1/2}$ and apply
Theorem~\ref{UB-thm:boxes} to compare these costs with full
balancing.
\end{proof}

The unrestricted constant-factor body-pair strong-law question
remains open. Corollary~\ref{UB-cor:weighted-box-complete} gives
sharp hard rounding, coefficient Gaussian comparison and
complete information at the actual mean for weighted boxes
into every symmetric sequence target, with one law for all
those targets and no information defect.
Corollary~\ref{UB-cor:weighted-box-integral-base} retains these
properties under integral submodular base constraints.
The harmonic boxes show that
neither an enclosing ellipsoid nor either static density cost
can be necessary at the radius of such a law.

\section{Near-endpoint coefficient laws and repeated columns}
\label{UB-sec:near-endpoint}
Write $\sigma_*=\sqrt{\pi/2}$, let $G_N$ be standard Gaussian,
and let $U_N$ be uniform on $\{-1,1\}^N$. The scalar convex
test $|x_i|$ shows that a sign law dominated by $\sigma G_N$
must have $\sigma\ge\sigma_*$. We first describe the consequences
of approaching this endpoint, and then construct such laws for
repeated columns at the original hard radius. All logarithms
in this section are natural.

\subsection{Endpoint stability and the entropy budget}
Let $\varphi$ and $\Phi$ denote the standard normal density and
distribution function, and put
\begin{align}
 t_\varepsilon&=
 \sqrt{2\log\frac{2(1+\varepsilon)}{2+\varepsilon}},
 &p_\varepsilon&=2\Phi(t_\varepsilon)-1,
 \label{UB-eq:endpoint-error}\\
 \beta_\varepsilon&=
 \min\left\{
 h(\min\{p_\varepsilon,1/2\}),
 \sqrt{\frac{\pi}{3}}\sqrt{\frac{\varepsilon}{1+\varepsilon}}
 \right\},
 &h(p)&=-p\log p-(1-p)\log(1-p).
 \label{UB-eq:endpoint-budget}
\end{align}
The convention at $p=0,1$ is by continuity.

\begin{theorem}[Endpoint coupling and entropy]
\label{UB-thm:endpoint-stability}
If a sign vector $X$ satisfies
$X\cx\sigma_*(1+\varepsilon)G_N$, where $\varepsilon\ge0$,
then there is a coupling with $U\sim U_N$ for which
\begin{equation}\label{UB-eq:endpoint-coupling}
 \PP\{X_i\ne U_i\}\le p_\varepsilon
 \qquad(1\le i\le N).
\end{equation}
Moreover,
\begin{equation}\label{UB-eq:endpoint-entropy}
 \KL(\LL(X)\Vert U_N)\le N\beta_\varepsilon,\qquad
 \HH(X)\ge N\log2-N\beta_\varepsilon,\qquad
 |\supp X|\ge2^N e^{-N\beta_\varepsilon}.
\end{equation}
Every coordinate projection satisfies the same assertions with
its own number of coordinates. The Wasserstein distance for
Hamming cost is at most
$N\min\{p_\varepsilon,1/2\}$.
As $\varepsilon\downarrow0$,
\[
 p_\varepsilon=\sqrt{2/\pi}\sqrt\varepsilon
                 +O(\varepsilon^{3/2}),
 \qquad \beta_\varepsilon=O(\sqrt\varepsilon).
 \]
At $\varepsilon=0$ the only possible sign law is $U_N$.
\end{theorem}

\begin{proof}
Put $\sigma=\sigma_*(1+\varepsilon)$ and
$m=\E|G_1|=\sqrt{2/\pi}=1/\sigma_*$.
Strassen's theorem~\cite{Strassen} gives a coupling with
$\E[\sigma G_N\mid X]=X$. Convex order fixes $\E X=0$,
so each sign coordinate is fair. Let $U_i=\operatorname{sign}G_i$.
Then $U\sim U_N$, and
$\E X_iG_i=1/\sigma$. For $E_i=\{X_i\ne U_i\}$ this gives
\begin{equation}\label{UB-eq:endpoint-weighted-error}
 \E\bigl[|G_i|\ind_{E_i}\bigr]
 =\frac12\left(m-\frac1\sigma\right)
 =\frac{m\varepsilon}{2(1+\varepsilon)}.
\end{equation}
For any event $E$ and $t\ge0$,
\[
 (|G_i|-t)
 \bigl(\ind_E-\ind_{\{|G_i|\le t\}}\bigr)\ge0
 \]
pointwise. If the two events have the same probability, integration
therefore gives
\[
 \E[|G_i|\ind_E]\ge
 \E[|G_i|\ind_{\{|G_i|\le t\}}]
 =m(1-e^{-t^2/2}).
\]
This remains valid if $E$ uses additional randomness. Applying it
to \eqref{UB-eq:endpoint-weighted-error} proves
\eqref{UB-eq:endpoint-coupling}, since
$e^{-t_\varepsilon^2/2}=(2+\varepsilon)/(2+2\varepsilon)$.

Given $X$, the error indicators determine $U$. Thus
\[
 \HH(U\mid X)\le\sum_i h(\PP(E_i))
       \le N h(\min\{p_\varepsilon,1/2\}).
\]
The identity $\HH(U)=N\log2$ and
$\HH(U)\le\HH(X)+\HH(U\mid X)$ prove the first entropy
budget in \eqref{UB-eq:endpoint-budget}.

We include the stronger entropy argument from the sharp-vector
Gaussian-reference law~\cite{SharpVectorLaws}, which only uses
the same martingale coupling. Independence of the Gaussian coordinates gives
\[
 \HH(X)\ge\ii(X:G_N)\ge\sum_{i=1}^N\ii(X_i:G_i).
\]
Indeed,
$\ii(X:G_N)=\sum_i\ii(X,G_{<i}:G_i)$, and data processing
applies to each summand. If
$r_i(g)=\E[X_i\mid G_i=g]$, the variational formula for the
binary divergence from the fair law yields, for every $t>0$,
\[
 \ii(X_i:G_i)\ge
 t\,\E[G_i r_i(G_i)]-\E\log\cosh(tG_i)
 =\frac t\sigma-\E\log\cosh(tG_1).
\]
Now
\[
 \log\cosh(tg)=t|g|-\log2+\log(1+e^{-2t|g|}).
\]
The half-normal density is at most $m$, and hence
\[
 \E\log(1+e^{-2t|G_1|})
 \le\frac m{2t}\int_0^\infty\log(1+e^{-u})\,du
 =\frac{m\pi^2}{24t}.
\]
Consequently
\[
 \frac1N\KL(\LL(X)\Vert U_N)
 \le\inf_{t>0}
 \left\{\frac{m\varepsilon}{1+\varepsilon}t
                    +\frac{m\pi^2}{24t}\right\}
 =\sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}}.
\]
For $\varepsilon=0$ take $t\to\infty$. This retains the
$O(\sqrt\varepsilon)$ entropy rate of the earlier argument.
Taking the better budget proves the first two assertions of
\eqref{UB-eq:endpoint-entropy}; the support bound follows from
$\HH(X)\le\log|\supp X|$.

Coordinate projections preserve convex order. The constructed
coupling has expected Hamming cost at most $Np_\varepsilon$,
whereas an independent coupling has cost $N/2$. Taylor expansion
gives the asserted asymptotic. Finally,
\eqref{UB-eq:endpoint-weighted-error} at $\varepsilon=0$
forces $X=\operatorname{sign}G_N$ almost surely, proving
endpoint uniqueness.
\end{proof}

\subsection{An exact convex-potential criterion for hard support}
The finite-law dual from~\cite{GeneralFeasibleLaws}, in the
normalization below allowing arbitrary positive reference weights,
retains every convex test and applies beyond Gaussian references.
Its proof is included here. The criterion concerns existence of
one common law.

\begin{theorem}[Finite supported-law entropy dual]
\label{UB-thm:finite-law-dual}
Let $S\subset\R^N$ be finite and nonempty, let $r_s>0$
for $s\in S$, and let $\rho$ be a probability measure with
finite first moment. The weights $r_s$ need not sum to one.
Then
\begin{equation}\label{UB-eq:finite-law-dual}
 \inf_{\substack{p\in\mathcal P(S)\\p\cx\rho}}
       \sum_{s\in S}p_s\log\frac{p_s}{r_s}
 =
 \sup_{\substack{\phi:\R^N\to\R\ {\rm convex}\\
                        \rho\phi<\infty}}
 \left\{-\log\sum_{s\in S}r_s e^{-\phi(s)}-\rho\phi\right\}.
\end{equation}
An empty feasible set has value $+\infty$. Whenever feasible,
the infimum is attained. Attainment of the dual supremum is
not asserted.
\end{theorem}

\begin{proof}
Every finite convex function has an affine lower bound.
Its negative part is therefore $\rho$-integrable, and tests
with $\rho\phi=+\infty$ impose no condition on a measure
supported on $S$. Finite maxima of affine functions have
finite expectation and suffice to test convex order:
after subtraction of an affine lower bound, every finite
convex function is an increasing limit of finite maxima of
supporting affine functions. Monotone convergence then applies.
Thus all relevant constraints are closed linear inequalities
on the compact probability simplex $\mathcal P(S)$.
The objective
$D_r(p)=\sum_s p_s\log(p_s/r_s)$ is continuous there.

First impose finitely many convex tests $\phi_1,\ldots,\phi_k$,
with $g_j(p)=p\phi_j-\rho\phi_j\le0$.
For $\lambda_j\ge0$, the finite Gibbs variational identity gives
\begin{align*}
 \inf_{p\in\mathcal P(S)}
       \left\{D_r(p)+\sum_j\lambda_jg_j(p)\right\}
 &=-\log\sum_{s\in S}
             r_s e^{-\sum_j\lambda_j\phi_j(s)}
               -\rho\sum_j\lambda_j\phi_j.
\end{align*}
There is no strict-feasibility assumption in the resulting
finite-constraint dual. To see this when the constraints are
feasible, replace each bound $0$ by $\delta>0$.
The original feasible point is strictly feasible for the relaxed
inequalities, so finite-dimensional separation gives strong
duality for the relaxed problem. Compactness of the simplex
and continuity of $D_r$ imply that its minimum increases to
the original minimum as $\delta\downarrow0$.
The original dual objective is the relaxed one plus
$\delta\sum_j\lambda_j$, so weak duality and this limit prove
equality at $\delta=0$. If the finite system is infeasible,
separate the compact convex set
$\{(g_j(p))_{j=1}^k:p\in\mathcal P(S)\}$ from the negative
orthant. This gives $\lambda_j\ge0$ and
$\inf_p\sum_j\lambda_jg_j(p)>0$; scaling these multipliers
makes the dual tend to $+\infty$.

Finally pass to all tests. For any number strictly below the
full constrained minimum, the compact entropy sublevel set
has empty intersection with all the closed constraint sets.
The finite-intersection property supplies a finite list that
already excludes this sublevel. If the full feasible set is
empty, the same compactness argument gives a finite infeasible
list. Hence the full minimum is the supremum of the
finite-list minima, including the value $+\infty$.
Every nonnegative linear combination of the $\phi_j$ is an
admissible convex function, and every admissible convex
function occurs as a one-test list. This proves
\eqref{UB-eq:finite-law-dual}. A nonempty full feasible set is
closed in the simplex, proving primal attainment. Affine
tests with both signs enforce equality of the barycenters.
\end{proof}

For a linear map $A:\R^N\to E$, a symmetric convex body
$K\subset E$, and $R\ge0$, write
\[
 T_R=\{s\in\{-1,1\}^N:As\in RK\},\qquad
 \mathcal B_A(R,\sigma)=
 \inf_{\substack{\mu(T_R)=1\\\mu\cx\sigma G_N}}
                  \KL(\mu\Vert U_N).
\]

\begin{corollary}[Exact criterion at the endpoint entropy budget]
\label{UB-cor:hard-law-dual}
For every $\sigma>0$,
\begin{equation}\label{UB-eq:hard-law-dual}
 \mathcal B_A(R,\sigma)
 =\sup_{\substack{\phi:\R^N\to\R\ {\rm convex}\\
                          \E\phi(\sigma G_N)<\infty}}
 \left\{-\log\E_{U_N}\bigl[\ind_{T_R}e^{-\phi}\bigr]
                    -\E\phi(\sigma G_N)\right\}.
\end{equation}
For $\sigma=(1+\varepsilon)\sigma_*$, the following are
equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item There exists a law $\mu$ supported on $T_R$ with
      $\mu\cx\sigma G_N$.
\item Such a law exists with
      $\KL(\mu\Vert U_N)\le N\beta_\varepsilon$.
\item Every finite convex $\phi$ with finite Gaussian expectation
      satisfies
\begin{equation}\label{UB-eq:hard-law-partition}
 \E_{U_N}\bigl[\ind_{T_R}e^{-\phi}\bigr]
 \ge
 \exp\{-N\beta_\varepsilon-\E\phi(\sigma G_N)\}.
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
If $T_R$ is nonempty, apply
Theorem~\ref{UB-thm:finite-law-dual} with $S=T_R$,
$r_s=2^{-N}$ and $\rho=\LL(\sigma G_N)$.
If $T_R$ is empty, use $-\log0=+\infty$.
Theorem~\ref{UB-thm:endpoint-stability} makes the entropy
budget automatic whenever a feasible law exists.
Equation~\eqref{UB-eq:hard-law-dual}, together with primal
attainment, proves the equivalence at the exact budget.
\end{proof}

\subsection{The optimal Gaussian comparator of a uniform slice}
For $m\ge2$ and $1\le k\le m-1$, set
\[
 \mathcal S_{m,k}=
 \{s\in\{-1,1\}^m:\#\{i:s_i=1\}=k\},\quad
 p=k/m,\quad q=2p-1,\quad
 P_m=I_m-m^{-1}\one\one^T.
\]
Define the Gaussian profile and the two constants
\begin{equation}\label{UB-eq:slice-constant}
 I(u)=\varphi(\Phi^{-1}(u)),\qquad
 \alpha_{m,k}=\frac{\E I(B)}{2p(1-p)},\qquad
 \kappa_{m,k}=\alpha_{m,k}^{-1},
 \quad B\sim\operatorname{Beta}(k,m-k).
\end{equation}

\begin{theorem}[Optimal Gaussian comparison for a slice]
\label{UB-thm:slice-gaussian}
If $S$ is uniform on $\mathcal S_{m,k}$, there is an explicit
coupling with
\begin{equation}\label{UB-eq:slice-martingale}
 \E[\kappa_{m,k}P_mG_m\mid S]=S-q\one.
\end{equation}
In particular,
\begin{equation}\label{UB-eq:slice-comparison}
 S-q\one\cx\kappa_{m,k}P_mG_m
       \cx\kappa_{m,k}G_m,\qquad
 \kappa_{m,k}\le\sigma_*(1+1/m).
\end{equation}
Among all laws on $\mathcal S_{m,k}$ with every coordinate
mean equal to $q$, the least possible isotropic Gaussian
scale is exactly $\kappa_{m,k}$.
For even $m$,
\begin{equation}\label{UB-eq:middle-slice-asymptotic}
 \kappa_{m,m/2}
 =\sigma_*\left(1+\frac{\pi}{4m}+O(m^{-2})\right).
\end{equation}
For $k=0,m$ the centered slice is zero and requires no Gaussian
component.
\end{theorem}

\begin{proof}
Draw independent standard Gaussian coordinates, assigning
$S_i=1$ to the $k$ largest coordinates and $S_i=-1$ to the
others. Ties have probability zero, and exchangeability makes
$S$ uniform on the slice. The Gaussian sample mean is
independent of the centered vector and of its ranks.
Permutation symmetry within the two sign groups therefore gives
\begin{equation}\label{UB-eq:slice-regression}
 \E[G_m\mid S]=\E[P_mG_m\mid S]=\alpha(S-q\one)
\end{equation}
for a scalar $\alpha$.

Conditional on $G_1=t$, the probability that the first coordinate
is selected is
\[
 Q(t)=\PP\{\operatorname{Bin}(m-1,\Phi(t))\ge m-k\}.
\]
Differentiating the binomial tail shows that $Q'(t)$ is
$\varphi(t)$ times the density of a
$\operatorname{Beta}(m-k,k)$ variable at $\Phi(t)$.
Gaussian integration by parts and $I(u)=I(1-u)$ imply
\[
 \E[G_1S_1]=2\E Q'(G_1)=2\E I(B).
\]
On the other hand, \eqref{UB-eq:slice-regression} gives
$\E[G_1S_1]=\alpha(1-q^2)=4\alpha p(1-p)$.
This proves \eqref{UB-eq:slice-constant} and
\eqref{UB-eq:slice-martingale}. Adding an independent Gaussian
in the constant direction gives the second comparison in
\eqref{UB-eq:slice-comparison}.

For optimality, let $X$ be any law on the slice with these
coordinate means, and suppose $X-q\one\cx\sigma G_m$.
A martingale coupling gives
\[
 \frac{m(1-q^2)}{\sigma}
 =\E\langle G_m,X-q\one\rangle
 \le\E\max_{s\in\mathcal S_{m,k}}
                       \langle G_m,s-q\one\rangle.
\]
The maximizer is precisely the rank construction above.
By \eqref{UB-eq:slice-regression}, its expected objective is
$\alpha_{m,k}m(1-q^2)$.
Thus $\sigma\ge\kappa_{m,k}$, proving optimality among all
the stated laws.

For the explicit upper bound, the scalar Gaussian profile obeys
\begin{equation}\label{UB-eq:gaussian-profile-quadratic}
 I(u)\ge4\varphi(0)u(1-u)\qquad(0\le u\le1).
\end{equation}
Here is a direct verification. For $t\ge0$ put
$v(t)=2\Phi(t)-1$ and
$F(t)=v(t)^2+e^{-t^2/2}-1$.
Then $F(0)=F(\infty)=0$ and
\[
 F'(t)=e^{-t^2/2}\bigl(4\varphi(0)v(t)-t\bigr).
\]
The derivative of the parenthesis is
$(4/\pi)e^{-t^2/2}-1$, which is strictly decreasing and has
one zero. The parenthesis first increases and then decreases
through zero once. Thus $F$ increases and then decreases to
zero, proving $F\ge0$ and
\eqref{UB-eq:gaussian-profile-quadratic}.
Since
$\E B(1-B)=p(1-p)m/(m+1)$, this yields
\[
 \alpha_{m,k}\ge2\varphi(0)\frac m{m+1}
              =\sqrt{\frac2\pi}\frac m{m+1},
\]
as required.

For the middle slice,
$B\sim\operatorname{Beta}(m/2,m/2)$ and
$\alpha_{m,m/2}=2\E I(B)$. Its variance and fourth central
moment are
\[
 \E(B-\tfrac12)^2=\frac1{4(m+1)},\qquad
 \E(B-\tfrac12)^4=\frac3{16(m+1)(m+3)}.
\]
The beta density gives exponentially small mass outside
$[1/4,3/4]$. On this interval, $I$ is smooth and symmetric
about $1/2$, with
$I(1/2)=\varphi(0)$ and $I''(1/2)=-1/\varphi(0)$.
Taylor expansion with a bounded fourth-order remainder gives
\[
 \E I(B)=\varphi(0)
       -\frac1{8\varphi(0)(m+1)}+O(m^{-2}).
\]
Inverting $2\E I(B)$ proves
\eqref{UB-eq:middle-slice-asymptotic}.
\end{proof}

\subsection{Replication at the original hard radius}
Let $v_1,\ldots,v_d\in E$ be column types, with multiplicities
$m_j\ge1$ and $N=\sum_jm_j$. Prescribe a common sign mean
$\theta_j\in[-1,1]$ in block $j$; write
$\vartheta_{j,r}=\theta_j$ for the corresponding vector in
$[-1,1]^N$ and $q_j=m_j\theta_j$.
Choose adjacent allowable parity integers
$\ell_j,\ell_j+2\in[-m_j,m_j]$ bracketing $q_j$, and put
$x_j=q_j-\ell_j-1\in[-1,1]$.
At an endpoint use an adjacent pair containing that endpoint.
Define
\[
 J_jt=\frac{t}{m_j}\one\in\R^{m_j},\quad
 J=\bigoplus_jJ_j,\quad
 P_j=I_{m_j}-m_j^{-1}\one\one^T,\quad
 s_j=\sigma_*(1+1/m_j).
\]

\begin{theorem}[Replication of a prescribed-mean hard law]
\label{UB-thm:replication-transfer}
Suppose a base sign law $\tau\in\{-1,1\}^d$ satisfies
\begin{equation}\label{UB-eq:replication-base}
 \E\tau=x,\qquad
 \sum_jv_j(\tau_j-x_j)\in K\ \text{almost surely},\qquad
 \tau-x\cx N(0,\Sigma_0),
\end{equation}
where $\Sigma_0\succeq0$ and $K\subset E$ is a prescribed
hard error set. There is one law of repeated signs $S$ with
$\E S=\vartheta$ and
\begin{align}
 \sum_{j,r}v_j(S_{j,r}-\theta_j)&\in K
                       \quad\text{almost surely},
 \label{UB-eq:replication-hard}\\
 S-\vartheta&\cx N(0,\Lambda),\qquad
 \Lambda=\bigoplus_j s_j^2P_j+J\Sigma_0J^T.
 \label{UB-eq:replication-covariance}
\end{align}
In particular, if $\Sigma_0=b^2I_d$, then
\begin{equation}\label{UB-eq:replication-maximum}
 \Lambda\preceq
       \max_j\{s_j^2,b^2/m_j\}\,I_N.
\end{equation}
For $\varepsilon>0$, multiplicities
\begin{equation}\label{UB-eq:replication-multiplicity}
 m_j\ge \max\{1/\varepsilon,b^2/\sigma_*^2\}
 \qquad\text{for every }j
\end{equation}
therefore give
$S-\vartheta\cx(1+\varepsilon)\sigma_*G_N$
at exactly the hard error set $K$.
\end{theorem}

\begin{proof}
Set $T_j=\ell_j+1+\tau_j$.
Conditional on $\tau$, independently choose each block
uniformly among signs with total $T_j$. Then
$\E[S_{j,r}\mid\tau]=T_j/m_j$, so
$\E S_{j,r}=\theta_j$, and
\begin{equation}\label{UB-eq:replication-error-identity}
 \sum_{j,r}v_j(S_{j,r}-\theta_j)
 =\sum_jv_j(T_j-q_j)
 =\sum_jv_j(\tau_j-x_j).
\end{equation}
This proves the hard assertion.

For each nontrivial conditional slice, couple its signs to
the Gaussian reference in
Theorem~\ref{UB-thm:slice-gaussian}, and add an independent
Gaussian of covariance
$(s_j^2-\kappa_{m_j,k_j}^2)P_j$, where
$k_j=(m_j+T_j)/2$. For a deterministic slice use an independent
Gaussian of covariance $s_j^2P_j$. In every case the resulting
$W_j$ has conditional law $N(0,s_j^2P_j)$, independent of
the value of $T_j$, and
\[
 \E[W_j\mid S_j,T_j]
                  =S_j-(T_j/m_j)\one.
\]

Choose a martingale coupling of the base comparison,
with $Z_0\sim N(0,\Sigma_0)$ and
$\E[Z_0\mid\tau]=\tau-x$.
Conditional on $(\tau,Z_0)$, perform the preceding block
constructions independently, with kernels depending only on
$\tau$. Their conditional Gaussian marginals are constant,
so $W=(W_j)_j$ is independent of $(\tau,Z_0)$.
Moreover, the signs determine their block totals and hence
$\tau$; given $\tau$, they reveal no further information
about $Z_0$. It follows that
\[
 \E[W+JZ_0\mid S]
       =S-JT+J(T-q)=S-\vartheta.
\]
The reference is Gaussian with covariance
\eqref{UB-eq:replication-covariance}.
When $\Sigma_0=b^2I_d$, each block-constant direction has
eigenvalue $b^2/m_j$, while each perpendicular direction has
eigenvalue $s_j^2$. These spaces are orthogonal, proving
\eqref{UB-eq:replication-maximum}. Condition
\eqref{UB-eq:replication-multiplicity} then proves the final
comparison.
\end{proof}

\begin{corollary}[Near-endpoint laws for repeated weighted-box columns]
\label{UB-cor:replicated-weighted-box}
There are universal constants $C_0,C_1$ with the following
property. Let $a_1\ge\cdots\ge a_n\ge0$, let
$v_1,\ldots,v_d\in C_a$, and let each $v_j$ occur
$m_j\ge C_0+1/\varepsilon$ times. For every prescribed sign
mean that is constant within each block, one law satisfies
\begin{equation}\label{UB-eq:replicated-weighted-box}
 |(A(S-\vartheta))_i|\le C_1\sqrt i\,a_i
 \quad(1\le i\le n),\qquad
 S-\vartheta\cx(1+\varepsilon)\sigma_*G_N.
\end{equation}
The same law gives all unconditional target-norm bounds
implied by this coordinate envelope. Its cube radius is
$C_1\max_i\sqrt i\,a_i$, with no enlargement in
$\varepsilon$.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{UB-cor:weighted-box-complete} to the
representative columns and the parity means $x_j$ in
\eqref{UB-eq:replication-base}, using the affine change from
binary coordinates to signs. Its hard coordinate constants
and coefficient Gaussian constant $b$ are universal.
Theorem~\ref{UB-thm:replication-transfer} preserves those hard
coordinate bounds. Choose $C_0\ge b^2/\sigma_*^2$.
\end{proof}

The corollary is hereditary under restrictions that delete
whole types or retain the required multiplicity in every
remaining type. It covers deterministic blocks and every
block-constant bias. An arbitrary coordinate restriction can
leave a block below the multiplicity threshold, and arbitrary
unequal means inside a block require a further construction.
When a base sampler is available, the lifted sampler draws
the base signs and then a uniform subset of the required
size in each block; it inherits exactly the algorithmic scope
of that base sampler.
Equation~\eqref{UB-eq:middle-slice-asymptotic} shows that the
order $1/\varepsilon$ is necessary for exact middle-slice
balancing at the claimed Gaussian scale.

\subsection{Entropy and information of the replicated law}
Let $K_j=(m_j+T_j)/2$ be the positive count in block $j$,
and put $p_j=(1+\theta_j)/2$.
The conditional block law is uniform, giving the exact
identities
\begin{align}
 \HH(S)&=\HH(K)+
              \sum_j\E\log\binom{m_j}{K_j},
 \label{UB-eq:replication-entropy}\\
 \KL\left(\LL(S)\,\middle\Vert\,
       \bigotimes_j\operatorname{Bern}(p_j)^{\otimes m_j}\right)
 &=\KL\left(\LL(K)\,\middle\Vert\,
       \bigotimes_j\operatorname{Bin}(m_j,p_j)\right).
 \label{UB-eq:replication-count-divergence}
\end{align}
The signs on the left of the second identity are identified
with their positive indicators. The entropy chain rule proves
the first identity. For the second, the actual law and the
product reference have the same uniform conditional law given
the counts, so the conditional divergence is zero.
Deterministic blocks satisfy the same identity by restriction
to their support.

When $\vartheta=0$, Theorem~\ref{UB-thm:endpoint-stability}
applies to \eqref{UB-eq:replicated-weighted-box}, including
the retained $O(\sqrt\varepsilon)$ entropy budget.
For independent middle slices the exact entropy deficit is
$\sum_j\log(2^{m_j}/\binom{m_j}{m_j/2})$,
which is of order $\sum_j\log m_j$.
Lemma~\ref{UB-lem:gaussian-complete-binary} gives the complete
coordinate coefficient
$c=1/[\pi(1+\varepsilon)^2\log 2]$ on the same centered law.
All tests may be chosen after this law has been fixed.

For biased means there is also a complete comparison at the
actual coordinate marginals.

\begin{lemma}[Biased Gaussian signs and complete coordinate entropy]
\label{UB-lem:biased-gaussian-complete}
Let $S\in\{-1,1\}^N$ have mean $\vartheta$ and satisfy
$S-\vartheta\cx\sigma G_N$. Write $p_i=(1+\vartheta_i)/2$
and use $K_2$ from Lemma~\ref{UB-lem:binary-weight}.
For every positive semidefinite
matrix function $F$ on its support,
\begin{equation}\label{UB-eq:biased-gaussian-complete}
 H_\mu(F)\ge
 \sum_{i:\,|\vartheta_i|<1}
       \frac{1-\vartheta_i^2}{2\sigma^2 K_2(p_i)}\,
       H_{\mu_i}\bigl(\E[F\mid S_i]\bigr).
\end{equation}
It has the equivalent complete matrix-exponential and quantum
relative-entropy formulations at the actual coordinate
marginals. Every finite matrix size is allowed.
\end{lemma}

\begin{proof}
Put $M=\E F$ and $Z_i=\E[(S_i-\vartheta_i)F]$.
The martingale coupling with $\sigma G_N$ and
Lemma~\ref{UB-lem:gaussian-matrix-first-chaos}, exactly as in
\eqref{UB-eq:centered-bkm-mean}, give
\[
 \sum_i\tr(Z_iT_M(Z_i))\le2\sigma^2H_\mu(F).
\]
For positive semidefinite $A$ and positive definite $M$,
the generalized relative entropy obeys
\begin{equation}\label{UB-eq:matrix-relative-entropy-bkm}
 \tr(A\log A-A\log M-A+M)
 \le\tr((A-M)T_M(A-M)).
\end{equation}
Indeed, along $M+t(A-M)\succeq(1-t)M$,
the quadratic-form monotonicity of $T_M$ established in
Lemma~\ref{UB-lem:binary-weight} bounds the second
derivative of $\tr(B\log B)$ by
$(1-t)^{-1}\tr((A-M)T_M(A-M))$.
Integration of the Bregman remainder with factor $1-t$
proves \eqref{UB-eq:matrix-relative-entropy-bkm}.

Write $A_\pm=\E[F\mid S_i=\pm1]$ and
$p=(1+\vartheta_i)/2$. Then
$A_+-M=Z_i/(2p)$ and
$A_--M=-Z_i/(2(1-p))$.
Averaging \eqref{UB-eq:matrix-relative-entropy-bkm} gives the
bound with factor one below. The stronger binary estimate of
Lemma~\ref{UB-lem:binary-weight}, with $Z=Z_i$, gives
\[
 H_{\mu_i}(\E[F\mid S_i])
 \le K_2(p)\frac{\tr(Z_iT_M(Z_i))}{1-\vartheta_i^2}.
\]
Multiply by $(1-\vartheta_i^2)/(2\sigma^2 K_2(p))$ and sum.
Compress to $\supp M$ and regularize to cover singular
matrices; deterministic marginals contribute zero.
The finite-dimensional Gibbs argument in
Lemma~\ref{UB-lem:gaussian-complete-binary}, using the actual
marginals in place of the fair law, gives the complete
matrix and quantum equivalents.
\end{proof}

Applied to Corollary~\ref{UB-cor:replicated-weighted-box},
this yields coefficients
$(1-\vartheta_i^2)/[\pi(1+\varepsilon)^2 K_2((1+\vartheta_i)/2)]$
on its near-endpoint law for every nondeterministic coordinate.
Corollary~\ref{UB-cor:weighted-box-complete} continues to give
a universal complete coefficient for arbitrary coordinate
means at its earlier universal Gaussian scale. The two
statements retain their respective simultaneous conclusions.

\subsection{An obstruction to conditioning the Gaussian reference}
The next example separates the existence of a near-endpoint
hard law from a procedure that first conditions the original
independent Gaussian coefficients on the hard physical event.

\begin{theorem}[A hard Gaussian conditioning obstruction]
\label{UB-thm:conditioning-obstruction}
Fix $R\ge1$, $\varepsilon>0$, and
$\sigma=(1+\varepsilon)\sigma_*$. There are finite lists
of columns in the harmonic boxes
$C_a$, $a_i=i^{-1/2}$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item A centered sign law satisfies
      $\|AS\|_\infty\le1$ almost surely and $S\cx\sigma G_N$.
\item If $\sigma G_N$ is conditioned on
      $\mathcal E=\{\|A(\sigma G_N)\|_\infty\le R\}$,
      the conditional variance of one coefficient tends to
      zero as the number of rows increases.
\end{enumerate}
For sufficiently many rows, no sign law is convex-dominated
by that conditioned Gaussian. The same is true of every
reference obtained from it by subsequent convex-order contraction.
\end{theorem}

\begin{proof}
Choose a fixed $L$ with
\[
 L^2\ge\max\{4R^2/\sigma^2,1/\varepsilon,2\},
 \qquad
 m_i=2\left\lceil\frac{L^2i}{2}\right\rceil.
\]
Use one distinguished column
$v=(i^{-1/2})_{i=1}^n$ and, for every row $i$, use $m_i$
copies of $a_ie_i$. All columns belong to $C_a$, and
$\max_i\sqrt i\,a_i=1$.
Take the distinguished sign independently and fairly.
In each row block take an independent uniform middle slice
of length $m_i$. Every row block sums to zero, so
$AS=\pm v$ and $\|AS\|_\infty=1$.
The scalar fair sign is dominated by $\sigma_*G_1$
through the coupling with $\operatorname{sign}G_1$.
Tensorization of this coupling and
Theorem~\ref{UB-thm:slice-gaussian} gives comparator
$\sigma G_N$, since $m_i\ge1/\varepsilon$.
This proves (i), with an explicit sampler.

Let $G_0$ be the distinguished Gaussian coordinate.
The normalized sums of the row-background Gaussian
coordinates are independent standard Gaussians.
Given $G_0=z$, the event $\mathcal E$ is an intersection
of independent interval events. Its probability is positive,
and the conditional density of $G_0$ is proportional to
\begin{equation}\label{UB-eq:conditioned-gaussian-density}
 \varphi(z)\prod_{i=1}^nq_{t_i}(z/\sqrt{m_i}),\qquad
 q_t(u)=\int_{-t}^t\varphi(y-u)\,dy,\qquad
 t_i=\frac{R}{\sigma a_i\sqrt{m_i}}\le\frac12.
\end{equation}
Differentiating the interval partition function gives
\[
 (\log q_t)''(u)=\operatorname{Var}_{t,u}(Y)-1
                    \le t^2-1\le-\frac34,
\]
where the variance is for density proportional to
$\varphi(y-u)$ on $[-t,t]$. The inequality follows from
that interval support.
Thus the even negative log-density $V$ in
\eqref{UB-eq:conditioned-gaussian-density} satisfies
\[
 V''(z)\ge
 1+\frac34\sum_{i=1}^n\frac1{m_i}=:\lambda_n.
\]
Evenness gives conditional mean zero.
Moreover $zV'(z)\ge\lambda_nz^2$, while integration by
parts against $e^{-V}$ gives $\E[zV'(z)]=1$.
The density has Gaussian tails, which justify this integration.
Consequently
\begin{equation}\label{UB-eq:conditioned-variance-collapse}
 \operatorname{Var}(\sigma G_0\mid\mathcal E)
 \le\frac{\sigma^2}
          {1+\frac34\sum_{i=1}^n1/m_i}
 \longrightarrow0.
\end{equation}
Indeed, $m_i\le L^2i+2\le(L^2+2)i$, so
$\sum_i1/m_i\ge(\sum_i1/i)/(L^2+2)\to\infty$.

Every sign vector has second moment one in its distinguished
coordinate. Once the bound in
\eqref{UB-eq:conditioned-variance-collapse} is below one,
the convex test $x\mapsto x_0^2$ excludes domination of
any sign law by the conditioned reference.
Convex order is transitive, so subsequent contractions cannot
remove this obstruction.
There is also an explicit divergent dual witness in
Theorem~\ref{UB-thm:finite-law-dual}: use
$\phi_t(x)=tx_0^2$ and the conditioned reference.
For the nonempty feasible sign set $T_R$, its dual value
contains
\[
 t\bigl(1-\E[(\sigma G_0)^2\mid\mathcal E]\bigr)
                -\log U_N(T_R)\longrightarrow+\infty.
\]
The unconditional Gaussian comparison in (i) holds for the
same inputs.
\end{proof}

\subsection{The remaining weighted-box endpoint problem}
For an arbitrary finite list of distinct or repeated columns
in $C_a$, the following near-endpoint target remains open:
for each $0<\varepsilon\le1$, construct a centered sign law with
\begin{equation}\label{UB-eq:weighted-endpoint-target}
 \|AS\|_\infty\le
 C\varepsilon^{-1/2}\max_i\sqrt i\,a_i
 \quad\text{almost surely},\qquad
 S\cx(1+\varepsilon)\sigma_*G_N,
\end{equation}
with a universal $C$. Such a theorem would be hereditary
in the column list. Theorem~\ref{UB-thm:center-law-extension}
would then give arbitrary prescribed means at twice the hard
radius and Gaussian scale
$2(1+\varepsilon)\sigma_*/\sqrt3$.
Corollary~\ref{UB-cor:replicated-weighted-box} proves a stronger
hard radius on the stated high-multiplicity class and directly
covers block-constant prescribed means.
It does not turn a general list into repeated columns while
preserving the original sign variables.

Corollary~\ref{UB-cor:hard-law-dual} makes
\eqref{UB-eq:weighted-endpoint-target} equivalent to the
partition-function inequalities
\eqref{UB-eq:hard-law-partition} at the proposed radius.
The entropy budget is automatic from the desired Gaussian
comparison. The static-density obstruction in
Theorem~\ref{UB-thm:static-density-cost} and the conditioning
obstruction in Theorem~\ref{UB-thm:conditioning-obstruction}
identify limitations of two constructions. They leave this
all-convex criterion and the unrestricted existence problem
open.

\section{Affine grids and heterogeneous block means}
\label{UB-sec:grids-heterogeneous}
The first construction in this section concerns sparse biased
selection on affine grids, whose columns may all be distinct.
The second extends the repeated-column construction to prescribed
means that vary within each block. Their mean regimes and hard
constraints are specified separately.

\subsection{The optimal Gaussian reference of a permutation matrix}
Use the Frobenius inner product on real matrices. Let $G$ be an
$m\times m$ matrix of independent standard normal entries, and set
\begin{equation}\label{UB-eq:permutation-constant}
 W_m=\E\max_{\pi\in\mathfrak S_m}\sum_{i=1}^mG_{i,\pi(i)},
 \qquad
 \kappa_m^{\rm perm}=\frac{2(m-1)}{W_m}\quad(m\ge2).
\end{equation}
Write $J_m=\one\one^T$ and
$\mathcal Q_m(T)=P_mTP_m$, the orthogonal projection onto
matrices with zero row and column sums.

\begin{theorem}[Optimal Gaussian comparison at permutation means]
\label{UB-thm:permutation-gaussian}
Let $P$ be a uniform permutation matrix, let $S=2P-J_m$, and
put $\theta_m=2/m-1$. There is an explicit coupling with
\begin{equation}\label{UB-eq:permutation-martingale}
 \E[\kappa_m^{\rm perm}\mathcal Q_m(G)\mid P]
       =S-\theta_mJ_m=2(P-J_m/m).
\end{equation}
Thus
\begin{equation}\label{UB-eq:permutation-comparison}
 S-\theta_mJ_m\cx\kappa_m^{\rm perm}\mathcal Q_m(G)
                       \cx\kappa_m^{\rm perm}G.
\end{equation}
This is the least isotropic Gaussian scale among all laws
supported on permutation sign matrices with these coordinate
means. Moreover,
\begin{equation}\label{UB-eq:permutation-asymptotic}
 \kappa_m^{\rm perm}\sim\sqrt{\frac2{\log m}},
 \qquad
 \kappa_m^{\rm perm}\le\frac54<\sigma_*
                         \quad(m\ge1024).
\end{equation}
\end{theorem}

\begin{proof}
Select the assignment maximizing the Gaussian objective.
It is almost surely unique. Row and column permutations
preserve the Gaussian law and act transitively on assignments,
so its permutation matrix $P$ is uniform.
Adding a row vector and a column vector to $G$ changes every
assignment objective by the same amount. Therefore $P$ is
measurable with respect to $\mathcal Q_mG$; its complementary
Gaussian projection is independent. For the identity
assignment, simultaneous row and column permutations make
the conditional mean constant on the diagonal and constant
off the diagonal. Its row sums vanish. Transforming this
assertion to every assignment yields
\[
 \E[G\mid P]=\E[\mathcal Q_mG\mid P]
                         =\gamma_m(P-J_m/m).
\]
Taking the inner product with $P$ and averaging gives
$W_m=\gamma_m(m-1)$, proving
\eqref{UB-eq:permutation-martingale}.

For optimality, every permitted sign matrix $X$ satisfies
$\|X-\theta_mJ_m\|_F^2=4(m-1)$.
If $X-\theta_mJ_m\cx\sigma G$, a martingale coupling gives
\[
 \frac{4(m-1)}{\sigma}
 =\E\langle G,X-\theta_mJ_m\rangle
 \le2\,\E\max_\pi\sum_iG_{i,\pi(i)}=2W_m.
\]
The subtracted term $(2/m)\sum_{ij}G_{ij}$ has mean zero.
This proves the optimality claim.

Put $a_r=\E\max_{1\le j\le r}g_j$ for independent standard
normals. Assign rows greedily to their largest remaining
entry. The available columns in a row are determined by
earlier rows and are independent of that row. Consequently
\begin{equation}\label{UB-eq:assignment-greedy}
 \sum_{r=1}^ma_r\le W_m\le ma_m.
\end{equation}
The upper bound follows from the unrestricted row maxima.
The exponential estimate
$a_m\le\log m/t+t/2$ gives $a_m\le\sqrt{2\log m}$.
For fixed $\eta>0$, take
$t=(1-\eta)\sqrt{2\log m}$.
The Gaussian tail lower bound gives
$m(1-\Phi(t))\to\infty$. Also
\[
 \E(\max_jg_j)_-
 =\int_0^\infty\Phi(-u)^m\,du
                 \le2^{1-m}\varphi(0).
\]
Thus
$a_m\ge t(1-\Phi(t)^m)-2^{1-m}\varphi(0)$, proving
$a_m\sim\sqrt{2\log m}$. In the lower sum in
\eqref{UB-eq:assignment-greedy}, drop the first
$\lfloor\eta m\rfloor$ terms and then let $\eta\downarrow0$.
It follows that $W_m\sim m\sqrt{2\log m}$.

For an explicit finite threshold, Mills' inequality gives
$1-\Phi(2)\ge(2/5)\varphi(2)>1/50$.
If $r\ge128$, then
$\Phi(2)^r<(49/50)^{128}<2/25$ and
$2^{1-r}\varphi(0)<1/150$, whence $a_r>11/6$.
For $m\ge1024$ this gives
\[
 \kappa_m^{\rm perm}
 \le\frac{12(m-1)}{11(m-127)}
 \le\frac{12276}{9867}<\frac54<\sqrt{\pi/2}.
\]
\end{proof}

\begin{corollary}[Affine-grid balance at sparse biased means]
\label{UB-cor:affine-grid-balance}
Let $u_i$ and $v_j$ be arbitrary vectors, and set
$a_{ij}=u_i+v_j$ for $1\le i,j\le m$. The law in
Theorem~\ref{UB-thm:permutation-gaussian}, with coordinate
sign mean $\theta_m=2/m-1$, satisfies
\begin{equation}\label{UB-eq:affine-grid-zero}
 \sum_{i,j}a_{ij}(S_{ij}-\theta_m)=0
                   \quad\text{almost surely}.
\end{equation}
For perturbed columns $a_{ij}=u_i+v_j+e_{ij}\in\R^n$,
let $E_\ell=((e_{ij})_\ell)$. The same law and Gaussian
comparison give
\begin{equation}\label{UB-eq:affine-grid-perturbation}
 \left|\sum_{ij}(a_{ij})_\ell(S_{ij}-\theta_m)\right|
 \le2\sqrt{m-1}\,\|P_mE_\ell P_m\|_F
 \qquad(1\le\ell\le n).
\end{equation}
\end{corollary}

\begin{proof}
The centered permutation matrix has zero row and column
sums, proving \eqref{UB-eq:affine-grid-zero}.
For the perturbation the error is
$2\langle P_mE_\ell P_m,P-J_m/m\rangle$.
Cauchy--Schwarz and
$\|P-J_m/m\|_F=\sqrt{m-1}$ prove the bound.
\end{proof}

These columns can all be distinct. The perturbation bound
charges only the interaction remaining after row and column
effects are removed, and gives every unconditional target
norm bound implied by that coordinate envelope.
For $m>2$ the prescribed signs are biased. Their Gaussian
scale tending to zero does not supply a centered sign law.
Sampling a uniform permutation generates the stated law;
the Gaussian assignment coupling proves its comparison.

\subsection{Transferring fixed-cardinality laws to partial matchings}
Let $C_{\rm sg}$ be the universal constant in the
subgaussian convex-order theorem~\cite{SongTalagrand}:
a centered moment generating bound with covariance proxy
$\Gamma$ implies comparison with $N(0,C_{\rm sg}^2\Gamma)$.

\begin{theorem}[A partial-matching transfer at product means]
\label{UB-thm:partial-matching-transfer}
Let $R\in\{0,1\}^r$ and $C\in\{0,1\}^s$ be independent
fixed-cardinality laws, each selecting exactly $k\ge1$
coordinates. Put $p=\E R$, $q=\E C$, and suppose their
centered moment generating functions have variance proxies
$u^2I_r$ and $v^2I_s$.
Conditional on the selected sets, choose a uniform bijection
between them, with partial permutation matrix $X$. Then
\begin{equation}\label{UB-eq:matching-means}
 \E X=pq^T/k,\qquad X\one=R,\qquad X^T\one=C.
\end{equation}
Set $\kappa_1^{\rm perm}=0$, let
$\mathcal Q_{r,s}(T)=P_rTP_s$, and define
\begin{equation}\label{UB-eq:matching-mean-proxy}
 \nu=\min\left\{
 \frac{v^2}{k}+\frac{u^2\|q\|_2^2}{k^2},
 \frac{u^2}{k}+\frac{v^2\|p\|_2^2}{k^2}
 \right\}\le\frac{u^2+v^2}{k}.
\end{equation}
One has
\begin{equation}\label{UB-eq:matching-gaussian}
 2(X-pq^T/k)\cx
 N\left(0,(\kappa_k^{\rm perm})^2\mathcal Q_{r,s}
                          +4C_{\rm sg}^2\nu I_{rs}\right).
\end{equation}
For arbitrary affine-grid columns $a_{ij}=a_i+b_j$,
the exact physical identity is
\begin{equation}\label{UB-eq:matching-hard-transfer}
 \sum_{ij}a_{ij}(X_{ij}-p_iq_j/k)
 =\sum_i a_i(R_i-p_i)+\sum_j b_j(C_j-q_j).
\end{equation}
In particular, hard error sets for the two base laws add.
\end{theorem}

\begin{proof}
Given $R,C$, the mean matrix is $M=RC^T/k$.
Theorem~\ref{UB-thm:permutation-gaussian}, on the selected
$k\times k$ submatrix, supplies a conditional Gaussian
reference for $X-M$. Its covariance is
$(\kappa_k^{\rm perm})^2/4$ times the embedded projection
onto zero row and column sums. This projection is below
the fixed projection $\mathcal Q_{r,s}$. Pad with an
independent Gaussian to covariance
$(\kappa_k^{\rm perm})^2\mathcal Q_{r,s}/4$.
The reference $W$ then has the same Gaussian conditional
marginal for every $R,C$, and
$\E[W\mid X,R,C]=X-M$. For $k=1$ this reference is zero.

For a matrix test $T$,
\[
 \langle T,M-\E M\rangle
 =k^{-1}(R-p)^TTq+k^{-1}R^TT(C-q).
\]
Conditioning first on $R$ and using $\|R\|_2^2=k$ gives
the bound $\exp(v^2\|T\|_F^2/(2k))$ for the second term.
The remaining expectation is at most
$\exp(u^2\|q\|_2^2\|T\|_F^2/(2k^2))$.
Reverse the roles of $R,C$ for the other bound. Thus
$M-\E M\cx C_{\rm sg}\sqrt\nu\,G_{rs}$.
Choose a martingale coupling with this reference $Z_0$.
The matrix $M$ determines $R,C$ through its row and column
sums. Generate the matching coupling independently of
$Z_0$ given $R,C$. The fixed conditional Gaussian marginal
makes $W$ independent of $Z_0$.
Since $X$ also determines $R,C$,
\[
 \E[W+Z_0\mid X]=X-M+M-\E M.
\]
Adding the Gaussian covariances and multiplying by two
proves \eqref{UB-eq:matching-gaussian}.
The row and column identities prove
\eqref{UB-eq:matching-means} and
\eqref{UB-eq:matching-hard-transfer}.
\end{proof}

If the base covariance proxies are $\Sigma_R,\Sigma_C$,
the same calculation, using $RR^T\preceq kI_r$, gives
the quadratic proxy
\begin{equation}\label{UB-eq:matching-anisotropic-proxy}
 \Gamma(T,T)=\frac1k\tr(T\Sigma_CT^T)
           +\frac1{k^2}(Tq)^T\Sigma_R(Tq).
\end{equation}
This proxy, its transposed counterpart, and every convex
combination of the two may replace $\nu I$ in
\eqref{UB-eq:matching-gaussian}.
The earlier prescribed-mean weighted-box theorem under
uniform-matroid constraints supplies base laws with sharp
coordinate hard bounds and universal $u,v$.
The resulting sign comparator has scale
\[
 \sqrt{(\kappa_k^{\rm perm})^2+4C_{\rm sg}^2\nu}
                       \sim\sqrt{2/\log k}.
\]
Its means are exactly $2p_iq_j/k-1$, with arbitrary
prescribed row and column selection profiles.
These remain sparse biased means as $k$ grows.

The earlier scalar information inequality and the Bernoulli
exponential bound already give the order
$1/\sqrt{\log k}$, up to a universal constant, at such
small marginals. The present construction specifies the
law, the optimal full-permutation constant, its projected
Gaussian component, exact affine cancellation and the
transfer of hard error sets. The existing arbitrary-column
weighted-box law retains its broader mean and column scope.

\subsection{Calibrating a random partition to heterogeneous means}
Fix a universal constant $b_{\rm h}\ge1$ such that every
prescribed mean on a fixed-cardinality sign slice admits
a law $Z$ with
\begin{equation}\label{UB-eq:hypersimplex-base-gaussian}
 Z-\E Z\cx b_{\rm h}P_mG_m.
\end{equation}
Corollary~\ref{UB-cor:weighted-box-integral-base}, applied
to a uniform matroid and the zero physical map, supplies
such a constant after passing from indicators to signs.
Projection to $P_m$ is valid because the centered signs
have zero total. Boundary means are included.

\begin{theorem}[Heterogeneous means on a fixed-count slice]
\label{UB-thm:heterogeneous-slice}
Let $m=2r$, $0\le k\le m$, $t=2k/m-1$, and suppose
$\theta\in[-1,1]^m$ satisfies
\begin{equation}\label{UB-eq:heterogeneous-slice-hypotheses}
 \sum_i\theta_i=mt,\qquad
 \delta=\max_i|\theta_i-t|\le1-|t|.
\end{equation}
There is a sign law with $\E S=\theta$, $\sum_iS_i=mt$
almost surely, and
\begin{equation}\label{UB-eq:heterogeneous-slice-gaussian}
 S-\theta\cx
 N\left(0,\left[
 \sigma_*^2(1+2/m)^2+b_{\rm h}^2(\delta+4/m)^2
 \right]P_m\right).
\end{equation}
For $\delta=0$, Theorem~\ref{UB-thm:slice-gaussian}
retains its stronger exact comparison. For $k=0,m$ the
law is deterministic.
\end{theorem}

\begin{proof}
Assume $\delta>0$. Choose the least admissible integer
$k_+$ for which
\begin{equation}\label{UB-eq:heterogeneous-slice-grid}
 a=\frac{2k_+-k}{r}\ge\delta,\qquad
 0\le k_+\le r,\quad0\le k-k_+\le r.
\end{equation}
The possible $a$ form a grid of spacing $2/r=4/m$ whose
largest element is $1-|t|$. Therefore
$\delta\le a<\delta+4/m$.
The two group means $t+a$ and $t-a$ correspond to
positive counts $k_+$ and $k-k_+$ on groups of size $r$.

Choose a balanced sign vector $Z$ with
\[
 \E Z_i=(\theta_i-t)/a,\qquad
 Z-\E Z\cx b_{\rm h}P_mG_m.
\]
The desired mean belongs to the balanced hypersimplex:
its entries lie in $[-1,1]$ and sum to zero.
Given $Z$, place independent uniform slices of the two
prescribed counts on its positive and negative groups.
Then
\[
 \E[S\mid Z]=t\one+aZ,\qquad \sum_iS_i=mt.
\]
Theorem~\ref{UB-thm:slice-gaussian} supplies a conditional
Gaussian reference for $S-t\one-aZ$.
Its covariance is below $s_m^2P_m$, where
$s_m=\sigma_*(1+1/r)=\sigma_*(1+2/m)$.
Adding an independent Gaussian gives a reference $W$
with the same conditional marginal $N(0,s_m^2P_m)$
for every $Z$.

Couple the base law with $Z_0\sim N(0,b_{\rm h}^2P_m)$
so that $\E[Z_0\mid Z]=Z-\E Z$, and generate the
conditional slice construction independently of $Z_0$
given $Z$. The fixed Gaussian conditional marginal makes
$W$ independent of $Z_0$. Thus
\[
 \E[W+aZ_0\mid S,Z]=S-\theta.
\]
Condition further on $S$ to obtain the required
martingale coupling. The hidden partition need not be
recoverable from the final signs. The reference covariance
is $(s_m^2+a^2b_{\rm h}^2)P_m$.
\end{proof}

\begin{proposition}[Entropy of the calibrated slice law]
\label{UB-prop:heterogeneous-slice-entropy}
For the two-group construction in
Theorem~\ref{UB-thm:heterogeneous-slice}, write
$h_{\rm s}(u)=h((1+u)/2)$ and let $\mu_i$ be its actual
coordinate marginals. Then
\begin{align}
 \HH(S)&\ge
 \log\binom r{k_+}+\log\binom r{k-k_+}
 \notag\\
 &\ge\frac m2\{h_{\rm s}(t+a)+h_{\rm s}(t-a)\}
                            -2\log(r+1),
 \label{UB-eq:heterogeneous-slice-entropy}\\
 \KL\left(\LL(S)\,\middle\Vert\,\bigotimes_i\mu_i\right)
 &\le m\left\{h_{\rm s}(t)
       -\frac{h_{\rm s}(t+a)+h_{\rm s}(t-a)}2\right\}
                            +2\log(r+1).
 \label{UB-eq:heterogeneous-slice-divergence}
\end{align}
At $t=0$ the latter is at most
$m(\log2)a^2+2\log(r+1)$.
If $|t|+a<1$, it is at most
\[
 \frac{ma^2}{2[1-(|t|+a)^2]}+2\log(r+1).
\]
\end{proposition}

\begin{proof}
Condition on the random partition $Z$.
Its two conditional slices are uniform, so their
conditional entropy is the first displayed lower bound.
For $0\le j\le r$, the binomial law of parameter $j/r$
has a mode at $j$ and gives that mode probability at
least $1/(r+1)$. Hence
$\log\binom rj\ge r h(j/r)-\log(r+1)$.
The relative entropy to the product of the actual
marginals is $\sum_i h_{\rm s}(\theta_i)-\HH(S)$.
Concavity gives $\sum_i h_{\rm s}(\theta_i)\le mh_{\rm s}(t)$.
At $t=0$, the binary entropy expansion gives
$\log2-h_{\rm s}(a)\le(\log2)a^2$.
The last bound follows from Taylor's formula and
$h_{\rm s}''(u)=-1/(1-u^2)$.
\end{proof}

\subsection{Heterogeneous replication at the original hard radius}
Suppose each column type $v_j$ occurs an even number
$m_j$ of times, and prescribe means $\theta_{j,i}$.
Put
\begin{equation}\label{UB-eq:heterogeneous-block-parameters}
 t_j=\frac1{m_j}\sum_i\theta_{j,i},\quad
 d_j=(\theta_{j,i}-t_j)_i,\quad
 \delta_j=\|d_j\|_\infty,\quad a_j=1-|t_j|.
\end{equation}
Assume $\delta_j\le a_j$.
Remove blocks with $a_j=0$, which are deterministic.
Choose the adjacent-parity base means $x_j$ for the
totals $m_jt_j$ as in
Theorem~\ref{UB-thm:replication-transfer}.
Let $s_j=\operatorname{sign}t_j$, with $s_j=0$ at zero,
and define
\begin{align}
 J_j^dz&=\frac z{m_j}
       \left(\one-\frac{s_jd_j}{a_j}\right),
 \qquad J^d=\bigoplus_jJ_j^d,
 \label{UB-eq:heterogeneous-base-lift}\\
 V_j&=\sigma_*^2(1+2/m_j)^2+
                 b_{\rm h}^2(\delta_j+6/m_j)^2.
 \label{UB-eq:heterogeneous-internal-variance}
\end{align}

\begin{theorem}[Replication with heterogeneous prescribed means]
\label{UB-thm:heterogeneous-replication}
Suppose a base law $\tau$ satisfies $\E\tau=x$,
$\sum_jv_j(\tau_j-x_j)\in K$ almost surely, and
$\tau-x\cx N(0,\Sigma_0)$. There is one law $S$ with
the prescribed means $\theta_{j,i}$, unchanged hard error
set $K$, and
\begin{equation}\label{UB-eq:heterogeneous-replication-covariance}
 S-\theta\cx N(0,\Lambda_d),\qquad
 \Lambda_d=\bigoplus_jV_jP_{m_j}+J^d\Sigma_0(J^d)^T.
\end{equation}
If $\Sigma_0=b_0^2I$, then
\begin{equation}\label{UB-eq:heterogeneous-replication-bound}
 \Lambda_d\preceq
 \max_j\{V_j+2b_0^2/m_j\}\,I.
\end{equation}
For $0<\varepsilon\le1$, sufficient conditions for
$S-\theta\cx(1+\varepsilon)\sigma_*G$ are
\begin{equation}\label{UB-eq:heterogeneous-near-endpoint}
 m_j\ge M/\varepsilon,\qquad
 \delta_j\le\min\left\{a_j,
                \frac{\sigma_*}{4b_{\rm h}}\sqrt\varepsilon\right\},
 \qquad
 M=\max\left\{16,\frac{24b_{\rm h}}{\sigma_*},
                        \frac{8b_0^2}{\sigma_*^2}\right\}.
\end{equation}
\end{theorem}

\begin{proof}
The base sign chooses a total $T_j=\ell_j+1+\tau_j$.
Since $m_j$ is even, zero is an admissible parity total.
The two adjacent totals bracketing $m_jt_j$ consequently
have the same sign or include zero. If $t_j=0$, the
chosen total is deterministically zero. Thus $u\mapsto1-|u|$
is affine on the conditional normalized totals.

For each conditional total put
\begin{equation}\label{UB-eq:heterogeneous-conditional-means}
 \lambda_j(T)=\frac{1-|T/m_j|}{a_j},\qquad
 \theta_j^T=(T/m_j)\one+\lambda_j(T)d_j.
\end{equation}
One has $\E\lambda_j(T_j)=1$, so these conditional means
average to $\theta_j$. Their sum is $T$, and
$\delta_j\le a_j$ puts them in the cube. Moreover,
\[
 \lambda_j(T)\delta_j
 \le\delta_j+\frac{2\delta_j}{m_ja_j}
 \le\delta_j+\frac2{m_j}.
\]
Apply Theorem~\ref{UB-thm:heterogeneous-slice} at each
conditional total, including the deterministic endpoint
slices, and pad the reference to the fixed covariance
$V_jP_{m_j}$.

Block totals give the exact physical identity
\[
 \sum_{j,i}v_j(S_{j,i}-\theta_{j,i})
 =\sum_jv_j(T_j-m_jt_j)
 =\sum_jv_j(\tau_j-x_j)\in K.
\]
Affineness of $1-|u|$ also gives, almost surely,
\begin{equation}\label{UB-eq:heterogeneous-mean-identity}
 \theta_j^{T_j}-\theta_j
 =\frac{\tau_j-x_j}{m_j}
        \left(\one-\frac{s_jd_j}{a_j}\right)
 =J_j^d(\tau_j-x_j).
\end{equation}
Couple $\tau$ with $Z_0\sim N(0,\Sigma_0)$ and
$\E[Z_0\mid\tau]=\tau-x$.
Given the base signs, make the conditional constructions
independently of $Z_0$. Their padded Gaussian marginal
$W$ is fixed, and hence independent of $Z_0$.
The final signs determine their block totals, so
\[
 \E[W+J^dZ_0\mid S]=S-\theta.
\]
This proves the stated covariance.

Since $\sum_i(d_j)_i=0$ and
$\|d_j\|_2^2\le m_ja_j^2$,
\[
 \|J_j^d\|^2
 =\frac1{m_j}
       +\frac{s_j^2\|d_j\|_2^2}{m_j^2a_j^2}
 \le\frac2{m_j},
\]
proving \eqref{UB-eq:heterogeneous-replication-bound}.
Under \eqref{UB-eq:heterogeneous-near-endpoint}, use
$(\delta+6/m)^2\le2\delta^2+72/m^2$.
The excess variance divided by $\sigma_*^2$ is at most
\[
 \frac{4\varepsilon}{M}
 +\frac{4\varepsilon^2}{M^2}
 +\frac{\varepsilon}{8}
 +\frac{72b_{\rm h}^2\varepsilon^2}{\sigma_*^2M^2}
 +\frac{2b_0^2\varepsilon}{\sigma_*^2M}
 \le\frac{49}{64}\varepsilon<2\varepsilon.
\]
This is below $(1+\varepsilon)^2-1$.
\end{proof}

For a block with $t_j\ne0$ and $d_j\ne0$, write
$\rho_j=\|d_j\|_2/(a_j\sqrt{m_j})\le1$ and
$\gamma_j=b_0^2/m_j$.
On the span of $e_0=\one/\sqrt{m_j}$ and
$e_1=d_j/\|d_j\|_2$, the covariance is
\begin{equation}\label{UB-eq:heterogeneous-two-dimensional}
 \begin{pmatrix}
 \gamma_j&-s_j\gamma_j\rho_j\\
 -s_j\gamma_j\rho_j&V_j+\gamma_j\rho_j^2
 \end{pmatrix}.
\end{equation}
The other zero-sum directions have variance $V_j$.
For constant means, use
Theorem~\ref{UB-thm:replication-transfer} directly:
its orthogonal covariance, sharper multiplicity bound and
exact count-entropy identity remain available.

\begin{remark}[The effective count of minority marginals]
\label{UB-rem:effective-minority-count}
Fix a block with $0<|t|<1$, and put
$p_i=(1-\operatorname{sign}(t)\theta_i)/2$.
The base embedding in
\eqref{UB-eq:heterogeneous-base-lift} satisfies
\begin{equation}\label{UB-eq:effective-minority-count}
 (J^d)_i=\frac{p_i}{\sum_\ell p_\ell},\qquad
 \|J^d\|^2=\frac1{m_{\rm eff}},\qquad
 m_{\rm eff}=\frac{(\sum_i p_i)^2}{\sum_i p_i^2}.
\end{equation}
Indeed, $\sum_i p_i=m(1-|t|)/2$, and substitution of
$\theta_i=t+d_i$ gives the first identity.
For an isotropic base proxy $b_0^2I$, the block's
base covariance term has operator norm $b_0^2/m_{\rm eff}$.
Under $\delta\le1-|t|$, each $p_i$ is at most twice its
block average $\bar p$, so
$\sum_i p_i^2\le2m\bar p^2$ and $m_{\rm eff}\ge m/2$.
Adding deterministic majority coordinates, whose mean
is $\operatorname{sign}(t)$, appends zeros to $(p_i)_i$
and leaves $m_{\rm eff}$ unchanged.
The width, parity and multiplicity hypotheses of
Theorem~\ref{UB-thm:heterogeneous-replication}
must be checked after such an extension.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \begin{scope}
  \node[font=\small\bfseries] at (1.5,2.05)
       {Constant means in a block};
  \draw[->,Ink!55] (-.3,0)--(3.7,0) node[right] {$e_0$};
  \draw[->,Ink!55] (0,-1.35)--(0,1.65)
       node[right] {$e_1$};
  \draw[<->,very thick,Teal] (0,-1.1)--(0,1.3);
  \draw[->,very thick,Blue] (0,0)--(2.8,0);
  \node[Blue,below] at (1.6,0) {$\sqrt\gamma\,e_0$};
  \node[Teal,anchor=east] at (-.15,.85) {$V P_m$};
  \node[align=center,text width=5.2cm] at (1.5,-1.85)
       {Orthogonal Gaussian components};
 \end{scope}
 \begin{scope}[xshift=7.2cm]
  \node[font=\small\bfseries] at (1.5,2.05)
       {Heterogeneous means in a block};
  \draw[->,Ink!55] (-.3,0)--(3.7,0) node[right] {$e_0$};
  \draw[->,Ink!55] (0,-1.35)--(0,1.65)
       node[right] {$e_1$};
  \draw[<->,very thick,Teal] (0,-1.1)--(0,1.3);
  \draw[dashed,Ink!40] (2.8,0)--(2.8,-1);
  \draw[->,very thick,Blue] (0,0)--(2.8,-1);
  \node[Blue,anchor=south,align=center] at (1.7,.15)
       {$\sqrt\gamma\,(e_0-s\rho e_1)$};
  \node[Teal,anchor=east] at (-.15,.85) {$V P_m$};
  \node[align=center] at (1.5,-1.85)
       {Base Gaussian with\\a zero-sum component};
 \end{scope}
\end{tikzpicture}
\caption{The covariance calculation in
\eqref{UB-eq:heterogeneous-two-dimensional}.
The blue arrow represents the direction of the base Gaussian;
the teal direction is a section of its zero-sum reference.
The heterogeneous panel illustrates $s=1$, $\rho>0$.
The exact covariance includes the overlap explicitly.
The original orthogonal comparison applies when the means
are constant.}
\label{UB-fig:heterogeneous-covariance}
\end{figure}

\begin{corollary}[Heterogeneous weighted-box means at the same hard scale]
\label{UB-cor:heterogeneous-weighted-box}
There are universal $C_0,C_1,c_0>0$ such that, for columns
in $C_a$ arranged in even repeated blocks, each prescribed mean admits a law whenever
\[
 m_j\ge C_0/\varepsilon,\qquad
 \max_i|\theta_{j,i}-t_j|
             \le\min\{1-|t_j|,c_0\sqrt\varepsilon\},
 \qquad0<\varepsilon\le1,
\]
and the law obeys
\begin{equation}\label{UB-eq:heterogeneous-weighted-box}
 |(A(S-\theta))_\ell|\le C_1\sqrt\ell\,a_\ell,\qquad
 S-\theta\cx(1+\varepsilon)\sigma_*G.
\end{equation}
The same law gives all unconditional target-norm bounds
from this envelope and has complete coordinate coefficients
$(1-\theta_i^2)/[\pi(1+\varepsilon)^2 K_2((1+\theta_i)/2)]$ at every
nondeterministic coordinate.
\end{corollary}

\begin{proof}
Use the prescribed-mean weighted-box law on the representative
columns for the base law in
Theorem~\ref{UB-thm:heterogeneous-replication}.
Its Gaussian constant $b_0$ and hard constants are universal.
Apply \eqref{UB-eq:heterogeneous-near-endpoint} and
Lemma~\ref{UB-lem:biased-gaussian-complete}.
\end{proof}

The sampler inherits the scope of its base laws and adds
a calibrated fixed-cardinality partition and two uniform
subsets at each block. Arbitrary restrictions must satisfy
the multiplicity, parity and mean conditions again.
The earlier weighted-box theorem retains its universal
complete coefficient for arbitrary coordinate means at
its earlier universal Gaussian scale.

\subsection{A deterministic-padding obstruction to all-means replication}

\begin{proposition}[Multiplicity alone does not control heterogeneous means]
\label{UB-prop:deterministic-padding}
In a repeated block of arbitrary length, give two coordinates
mean zero and all others deterministic mean one.
Exact balance of the block error forces Gaussian scale at
least $\sqrt\pi=\sqrt2\,\sigma_*$.
Thus the comparator $(1+\varepsilon)\sigma_*G$ is impossible
for $\varepsilon<\sqrt2-1$, regardless of the multiplicity.

More generally, let $R\ge0$ be a scalar hard radius, choose
an integer $h>R$, and put
\[
 T_{h,R}=\{s\in\{-1,1\}^h:|\sum_i s_i|\le R\},\qquad
 d_{h,R}=-\log U_h(T_{h,R}).
\]
Give these $h$ scalar columns mean zero and append any
number of identical mean-one columns.
If the hard set is nonempty, every feasible law with
centered-error comparator $(1+\varepsilon)\sigma_*G$
satisfies
\begin{equation}\label{UB-eq:padding-entropy-obstruction}
 \frac{\varepsilon}{1+\varepsilon}
 \ge\frac3\pi\left(\frac{d_{h,R}}h\right)^2>0.
\end{equation}
If the hard set is empty, no feasible law exists.
\end{proposition}

\begin{proof}
Deterministic coordinates contribute no centered error.
In the first assertion, the two active signs must be
opposite and fair. Their optimal Gaussian scale is
$\kappa_{2,1}=\sqrt\pi$ by
Theorem~\ref{UB-thm:slice-gaussian}.
For the second assertion, project to the $h$ active
coordinates. Support on $T_{h,R}$ implies
$\KL(\mu\Vert U_h)\ge d_{h,R}$, while the retained
entropy bound in Theorem~\ref{UB-thm:endpoint-stability}
gives
\[
 \KL(\mu\Vert U_h)
 \le h\sqrt{\pi/3}\sqrt{\varepsilon/(1+\varepsilon)}.
\]
Squaring proves the inequality.
Since $h>R$, the hard set excludes the all-positive
sign vector and has uniform probability strictly below one.
\end{proof}

For an arbitrary represented list, duplicate each column
many times, retain its original desired mean on one copy,
and make the remaining copies deterministic.
Projection and deletion of zero centered errors recover
the original rounding problem. Therefore an unrestricted
heterogeneous-mean replication theorem with unchanged hard
radius would already contain the arbitrary-list problem.
A radius independent of $\varepsilon$ is excluded by
Proposition~\ref{UB-prop:deterministic-padding}.
The positive theorem records both multiplicity and the
variation of the actual means.

\section{Full balancing for arbitrary pairs of bodies}
Theorem~A characterizes hereditary partial discrepancy for every
fixed list. By Theorem~\ref{UB-thm:dual-cubes} the relevant scale
is the largest product of margin and fat-shattering dimension on
the list. Theorem~\ref{UB-thm:fat-profile} gives sufficient integral
bounds for full rounding, and Proposition~\ref{UB-prop:exact-fat}
shows why the entire function of the margin can still miss a
logarithmic factor for hereditary full discrepancy. Theorems C and D additionally show
that a decomposition can retain information absent from every scalar
section-volume value, even for a fixed target. Theorem E characterizes
every aligned box against every symmetric sequence norm. Theorem F
characterizes every pair of symmetric sequence norms, and more
generally all sources with isotropic outer contact points, against
those same targets. The harmonic box and its permutation hull
demonstrate how coordinate preservation across scales affects the
answer. These results leave the following general problem.

Corollary~\ref{UB-cor:summable} identifies the geometric scale on
the summability classes. Corollary~\ref{UB-cor:decomposition} supplies
a second sufficient certificate, sharp throughout the continuous
family in Theorem D. Its unrestricted converse is false:
Theorem~\ref{UB-thm:full-decomposition-obstruction} forces this entire
optimized certificate to pay at least the Euclidean radius of every
unconditional source. The harmonic box has bounded full cube balancing,
while every such certificate costs at least $c\sqrt{\log(n+1)}$.
The obstruction permits every mass map, residual body, auxiliary norm
and martingale-type exponent in the stated class.

Theorem~\ref{UB-thm:universal-symmetric-law} determines the tail body's
scale for every symmetric sequence target on one common law, and
Theorem~\ref{UB-thm:lattice-classes} identifies that scale with lattice
covering throughout the established classes. The unrestricted reverse
comparison with $\alpha(C,K)$ is disproved in
\cite{LatticeSeparation}. A constant-factor geometric certificate
that retains the required section information remains open. Theorem F also
shows that permitting coordinate permutations can change full
balancing by an unbounded factor. A general characterization must
retain how different coordinate scales occur across the input vectors.

\begin{proposition}[Prescribed means and the hereditary hard radius]
\label{UB-prop:unbiased-radius}
For a represented matrix $A$ and target $K$, put
$H=\operatorname{herdisc}(A,K)$ and define
\[
 R_{\rm mean}(A,K)=
 \sup_{\varnothing\ne S\subseteq[N]}\ \sup_{y\in[-1,1]^S}
 \inf_{\substack{\mu\ \mathrm{on}\ \{-1,1\}^S\\
                  \mathbb E_\mu\sigma=y}}
 \max_{\sigma\in\supp\mu}\|A_S(\sigma-y)\|_K.
\]
Then
\begin{equation}\label{UB-eq:unbiased-radius}
 H\le R_{\rm mean}(A,K)\le2H.
\end{equation}
\end{proposition}
\begin{proof}
Fix a subtuple and a dyadic binary mean $x\in[0,1]^S$ with
denominator $2^m$. At the step with denominator $2^k$, let $J$ be
the coordinates with odd numerators. Choose signs on $J$ with
$\|A_J\varepsilon\|_K\le H$, and add either
$2^{-k}\varepsilon$ or its negative with equal probability,
leaving the other coordinates fixed. Every odd numerator lies
between $1$ and $2^k-1$, so this move stays in the cube and makes
all numerators even. It preserves the conditional mean and lowers
the denominator. The final binary vector $V$ therefore has
$\mathbb EV=x$ and, on every path,
\[
 \|A_S(V-x)\|_K\le H\sum_{k=1}^m2^{-k}\le H.
\]
Approximate an arbitrary real $x$ by dyadic points. Compactness of
the simplex of laws on the finite vertex set supplies a limiting
law; its mean and closed hard-support bound pass to the limit.
Taking $x=(\one+y)/2$ and $\sigma=2V-\one$ proves the upper bound
in \eqref{UB-eq:unbiased-radius}. For the lower bound, use mean
$y=0$ on each subtuple. Every supported signing has norm at least
that subtuple's minimum discrepancy, and taking the supremum gives
$H$.
\end{proof}

This standard dyadic argument supplies prescribed means at a
constant-factor hereditary hard cost. The remaining full-law
requirement is coefficient Gaussian control at that scale;
the centered extension below then also gives complete information.
The complete common-law theorems in this paper are existence
results. Proposition~\ref{UB-prop:mixed-point} and Theorem E
provide their stated constructive signing guarantees, and the
dyadic hard law of Theorem E has its stated finite-precision
sampler. Corollary~\ref{UB-cor:weighted-box-complete} supplies
the weighted-box Gaussian and complete-information strengthening.
Efficient exact sampling of that stronger law remains a separate
algorithmic question. Corollary~\ref{UB-cor:equal-hull}
and \eqref{UB-eq:unbiased-radius} also show that equal-size lists
with the same hull and every scalar profile equal can have
hereditary prescribed-mean hard radii differing by order $\log n$.

\subsection{Full body balancing, entropy, and prescribed means}

The full body quantifier yields a dimension-free entropy consequence
before any geometric characterization of the full radius is known.
Write $D=\operatorname{vb}(C,K)$ for symmetric convex bodies $C,K$.

\begin{proposition}[Prescribed relative signs in blocks]
\label{UB-prop:block-cosets}
Let $v_1,\ldots,v_N\in C$, and partition $[N]$ into blocks
$I_1,\ldots,I_B$ of size at most an integer $k\ge1$.
Choose a distinguished coordinate $i_b$ in every block. For every
choice $r_i\in\{-1,1\}$ with $r_{i_b}=1$, there is a signing
$\epsilon$ such that
\[
 \epsilon_i\epsilon_{i_b}=r_i\quad(i\in I_b),\qquad
 \left\|\sum_i\epsilon_iv_i\right\|_K\le kD.
\]
\end{proposition}
\begin{proof}
Symmetry, convexity, and $|I_b|\le k$ give
$w_b=k^{-1}\sum_{i\in I_b}r_iv_i\in C$.
Choose signs $\sigma_b$ with
$\|\sum_b\sigma_bw_b\|_K\le D$ and put
$\epsilon_i=\sigma_br_i$ on $I_b$.
\end{proof}

\begin{theorem}[Centered laws with high min-entropy]
\label{UB-thm:body-entropy}
For every integer $k\ge2$, every $N\ge1$, and every finite input
$v_1,\ldots,v_N\in C$, there is one centered signing law $X$ with
\begin{equation}\label{UB-eq:body-entropy}
 \left\|\sum_iX_iv_i\right\|_K\le kD\quad\text{almost surely},
 \qquad
 H_\infty(X)\ge
 \bigl(N-\lceil N/k\rceil+1\bigr)\log2,
\end{equation}
where $H_\infty(X)=-\log\max_\epsilon\Pr\{X=\epsilon\}$.
The Shannon entropy has the same lower bound. Given a deterministic
signing oracle attaining radius $D$ for arbitrary tuples in $C$,
the law is uniform on exactly
$2^{N-\lceil N/k\rceil+1}$ signings. Each sample uses one oracle
call on $\lceil N/k\rceil$ vectors and
$N-\lceil N/k\rceil+1$ independent fair bits, besides forming and
expanding the block sums.
\end{theorem}
\begin{proof}
Use $B=\lceil N/k\rceil$ blocks. Choose their $N-B$ relative signs
independently and uniformly, then apply
Proposition~\ref{UB-prop:block-cosets}, with a deterministic choice
of the block signing. Multiply the result by one additional
independent fair sign. This centers every coordinate and preserves
the hard bound. Each output reveals its relative-sign pattern.
For each pattern its selected output and its negative are distinct,
and different patterns give disjoint antipodal pairs. The asserted
uniform support and entropy follow. A randomized oracle returning
a correct signing retains the same min-entropy bound, since every
output atom has conditional probability at most $1/2$ given its
relative pattern; its internal random bits and running time are
additional.
\end{proof}

Thus $2D$ already permits centered min-entropy at least
$(\lfloor N/2\rfloor+1)\log2$. The block proposition quantifies
over every partition and every relative-sign pattern. These
statements do not assert a coefficient Gaussian or a complete
coordinate information inequality. For example, independent fair
signs $Z,B_1,\ldots,B_m$ give
$X_{2j-1}=Z$, $X_{2j}=ZB_j$ with independent fair pair products,
while the odd-coordinate sum is $mZ$. Its coefficient subgaussian
parameter is at least $\sqrt m$, and the channel recording $Z$
has total coordinate information at least $m\log2$ but total
information only $\log2$.

\begin{proposition}[One scalar coefficient constraint]
\label{UB-prop:scalar-coefficient}
For every $w\in\mathbb R^N$ and every input
$v_1,\ldots,v_N\in C$, there is a signing $\epsilon$ with
\begin{equation}\label{UB-eq:scalar-coefficient}
 \left\|\sum_i\epsilon_iv_i\right\|_K\le2D,
 \qquad |\langle w,\epsilon\rangle|\le\|w\|_\infty.
\end{equation}
An independent global sign gives a centered antipodal law with
both hard bounds. Its construction uses one body-balancing oracle
call on $\lceil N/2\rceil$ collapsed vectors, after sorting the
coefficient weights.
\end{proposition}
\begin{proof}
Absorb the signs of $w_i$ into the source columns, choosing either
sign when $w_i=0$, and reorder so that
$w_1\ge\cdots\ge w_N\ge0$. For every consecutive pair use
$(v_{2j-1}-v_{2j})/2\in C$ as a collapsed column. If $N$ is odd,
append the column $v_N/2\in C$. Balance the collapsed tuple at
radius $D$, and expand its signs to opposite signs in each pair
and the selected sign on the leftover coordinate. The physical
signed sum is twice the collapsed sum. Independently of the
chosen block signs, its scalar coefficient satisfies
\[
 |\langle w,\epsilon\rangle|
 \le\sum_{j=1}^{\lfloor N/2\rfloor}(w_{2j-1}-w_{2j})
            +\mathbf1_{\{N\text{ odd}\}}w_N
 \le w_1.
\]
The last inequality is the elementary alternating-sum bound for
a decreasing nonnegative sequence. Undo the ordering and absorbed
signs. Global antipodal symmetrization preserves both bounds and
centers every coordinate.
\end{proof}

The law in Proposition~\ref{UB-prop:scalar-coefficient} may depend
on $w$. Simultaneous Gaussian comparison requires one law for
all directions and their convex mixtures. The proposition therefore
isolates the simultaneous requirement in the unrestricted
coefficient-Gaussian upgrade; individual scalar constraints already
have the full body-balancing scale.

\begin{theorem}[From centered Gaussian laws to all prescribed means]
\label{UB-thm:center-law-extension}
Let $A:\mathbb R^N\to V$. Suppose that every coordinate subset
$J$ has a centered signing law $U^J$ satisfying
\[
 \|A_JU^J\|_K\le R\quad\text{almost surely},
 \qquad U^J\cx\sigma G_J.
\]
Then every $y\in[-1,1]^N$ has one signing law $X$ with
\begin{equation}\label{UB-eq:center-law-extension}
 \mathbb EX=y,\qquad \|A(X-y)\|_K\le2R,
 \qquad X-y\cx\frac{2\sigma}{\sqrt3}G_{J(y)},
\end{equation}
where $J(y)=\{i:|y_i|<1\}$. If $(1+y)/2$ has denominator $2^m$,
the sampler makes at most $m$ calls to centered samplers on
coordinate restrictions. The additional arithmetic is $O(mN)$,
apart from forming those subtuples.
\end{theorem}
\begin{proof}
Put $x=(1+y)/2$ and first assume that $x$ is dyadic with denominator
$2^m$. At denominator $2^j$, let $J$ be the coordinates with odd
numerators. Add $2^{-j}U^J$ on $J$. This stays in the cube, makes
all numerators even, and preserves the conditional mean. Integral
initial coordinates never move. The final binary vertex $V$ has
mean $x$ and satisfies
\[
 \|A(V-x)\|_K\le R\sum_{j=1}^m2^{-j}\le R.
\]
Embed every centered increment by zeros on the initial face.
Adding independent Gaussian coordinates and applying Jensen shows
that the conditional comparator for the step of size $2^{-j}$ is
$\sigma2^{-j}G_{J(y)}$, independent of the current state.
Convolution with a Gaussian preserves convexity. Backward induction
on an arbitrary convex terminal test consequently gives
\[
 V-x\cx
 \sigma\left(\sum_{j=1}^m4^{-j}\right)^{1/2}G_{J(y)}
 \cx\frac{\sigma}{\sqrt3}G_{J(y)}.
\]
This argument uses conditional comparisons and does not require
independence of the rounding increments. Approximate a real $x$
by dyadic points in its minimal face. Compactness of the simplex
of vertex laws gives a convergent subsequence. Means, the closed
hard bound, and continuous convex comparisons pass to the limit.
Finally $X=2V-\mathbf1$ gives
\eqref{UB-eq:center-law-extension}. The limiting existence argument
is not an efficient exact sampler for arbitrary real means.
\end{proof}

\begin{corollary}[Complete matrix comparisons under the same extension]
\label{UB-cor:center-matrix-extension}
In Theorem~\ref{UB-thm:center-law-extension}, suppose additionally
that the same centered laws satisfy, for a fixed $c>0$, every
matrix size, every self-adjoint $H$, and all positive definite
matrix pairs $F_i(-1),F_i(1)$,
\begin{equation}\label{UB-eq:center-matrix-hypothesis}
 \mathbb E\tr\exp\left(H+c\sum_{i\in J}\log F_i(U_i^J)\right)
 \le\tr\exp\left(H+c\sum_{i\in J}
       \log\frac{F_i(-1)+F_i(1)}2\right).
\end{equation}
All tests may be chosen after the law. Then the law in
\eqref{UB-eq:center-law-extension} also satisfies
\begin{equation}\label{UB-eq:all-start-matrix}
 \mathbb E\tr\exp\left(H+c\sum_i\log F_i(X_i)\right)
 \le\tr\exp\left(H+c\sum_i\log\left[
       \frac{1-y_i}{2}F_i(-1)+\frac{1+y_i}{2}F_i(1)
                       \right]\right).
\end{equation}
Its complete relative-entropy and quantum-information coefficient
is $c$, with no additive defect. In particular,
\[
 \HH(X)\ge c\sum_i h((1+y_i)/2),\qquad
 c\sum_i I(X_i:Q)\le I(X:Q)
\]
for every finite quantum register $Q$.
\end{corollary}
\begin{proof}
For fixed tests put
$M_i(t)=(1-t)F_i(-1)+tF_i(1)$ and
\[
 \Phi(z)=\tr\exp\left(H+c\sum_i\log M_i(z_i)\right).
\]
At a dyadic step of size $\delta$ on the odd-coordinate set $J$,
apply \eqref{UB-eq:center-matrix-hypothesis} to the pairs
$M_i(z_i-\delta),M_i(z_i+\delta)$, absorbing unchanged coordinate
logarithms into $H$. Their averages are $M_i(z_i)$, so $\Phi$ is
a supermartingale. Iteration proves
\eqref{UB-eq:all-start-matrix} at dyadic means; continuity and the
same compact limit prove it for all means. The complete entropy
and quantum comparisons follow from the matrix variational
implication in the proof of Lemma~\ref{UB-lem:gaussian-complete-binary}. Taking the
classical output itself as the information register gives the
Shannon-entropy bound. The construction never depends on a test,
so every conclusion holds on the same law.
\end{proof}

The local Gaussian-to-complete-information argument in
Lemma~\ref{UB-lem:gaussian-complete-binary} makes the separate
matrix hypothesis in Corollary~\ref{UB-cor:center-matrix-extension}
automatic for centered sign laws dominated by $\sigma G$ in convex
order, with coefficient $1/(2\sigma^2\log 2)$. Consequently the remaining probabilistic obligation is a
centered coefficient-Gaussian law at the full body-pair hard scale,
uniformly on coordinate restrictions. The dyadic construction then
gives all prescribed means and complete information without a defect.

\begin{question}\label{UB-question:full}
For symmetric convex bodies $C,K\subset\mathbb R^d$, is there a
geometric functional, computable in randomized polynomial time in the
well-guaranteed membership-oracle model, which approximates
\[
 \operatorname{vb}(C,K)=
 \sup_{N,\ a_i\in C}\min_{\sigma\in\{-1,1\}^N}
          \left\|\sum_i\sigma_i a_i\right\|_K
\]
within a universal factor? Can its witnesses be converted in randomized
polynomial time into a signing law at that scale with prescribed means,
a universal coefficient Gaussian in convex order, and a dimension-free
positive entropy coefficient?
\end{question}

\end{document}